\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\author{}
\date{}

\ifPDFTeX
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{03B3}{\ensuremath{\gamma}}
\DeclareUnicodeCharacter{03B5}{\ensuremath{\varepsilon}}
\DeclareUnicodeCharacter{03C9}{\ensuremath{\omega}}
\DeclareUnicodeCharacter{0393}{\ensuremath{\Gamma}}
\DeclareUnicodeCharacter{03A3}{\ensuremath{\Sigma}}
\DeclareUnicodeCharacter{2218}{\ensuremath{\circ}}
\DeclareUnicodeCharacter{2080}{\ensuremath{{}_0}}
\DeclareUnicodeCharacter{2081}{\ensuremath{{}_1}}
\fi
\usepackage{fvextra}
\DefineVerbatimEnvironment{verbatim}{Verbatim}{breaklines=true,breakanywhere=true,fontsize=\footnotesize}

\begin{document}

\section{\texorpdfstring{The 51-state beeper \(M_{51}\): every battle
ends, and what Peano Arithmetic can prove about
it}{The 51-state beeper M\_\{51\}: every battle ends, and what Peano Arithmetic can prove about it}}\label{the-51-state-beeper-m_51-every-battle-ends-and-what-peano-arithmetic-can-prove-about-it}

\emph{Self-contained proof document (Markdown with LaTeX). Apart from
the two items listed below under ``What lies outside this document'', it
depends on nothing else. Status: all results are proved in full. These
are Theorem 1 (every battle ends, so \(M_{51}\) does not quasihalt),
Theorem 2 (PA does not prove that the process beeps forever), Theorem 3
(quasihalting of \(M_{51}\) is independent of PA) and Corollary 8.1. The
growth lemma that the unprovability half needs (LEMMA G) is proved in
§6. §10 lists the dependencies.}

\textbf{What lies outside this document.} Two things, and nothing else:

\begin{itemize}
\tightlist
\item
  the classification theorem of Buchholz--Wainer 1987 (Theorem 5), cited
  as Theorem A.13 and checked against the source in §A.8;
\item
  the machine-checked simulation theorem (§2.3), which is a Rocq proof,
  distributed as \texttt{rocq51.tar.gz}. Its statements are quoted
  verbatim in §2.3, and every definition they depend on is listed and
  explained there. Only the truth of those statements is used.
\end{itemize}

The process \(R\) is given in full in §2.1, and the machine table of
\(M_{51}\) is printed in Appendix B. The numerical checks of §6.11 and
§9 are not part of any proof. Their scripts are distributed as
\texttt{checks51.tar.gz}; file names below refer to that archive (or,
for \texttt{.v} files, to \texttt{rocq51.tar.gz}).

Background facts about ordinals below \(\varepsilon_0\), the
Buchholz--Wainer fundamental sequences \(\alpha[n]\), the Hardy
functions \(H_\alpha\), the norm lemma and the classification theorem
are collected, with proofs, in \textbf{Appendix A}. They are cited as
``(F1)'', ``Lemma A.6'' and so on. The only result used without proof is
the classification theorem of Wainer and Buchholz--Wainer (Theorem
A.13); §A.8 checks it against the source. Sources are listed in the
References at the end.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{0. Results at a glance}\label{results-at-a-glance}

Let \(R\) be the dispatch-level process \texttt{step} of §2.1, started
at \([1,0]\), and \(M_{51}\) the 51-state, 2-symbol beeping machine of
Appendix B (start state 30, beep state 50).

\textbf{Theorem 1 (termination; proved).} Every battle of \(R\) ends.
Hence \(R\) beeps infinitely often, and so does \(M_{51}\), by the
machine-checked simulation theorem of §2.3 (Rocq, \texttt{M51\_run30} /
\texttt{M51\_run\_fun},
\texttt{Axioms:\ \textless{}none\textgreater{}}). So \textbf{\(M_{51}\)
does not quasihalt.} The proof assigns to each list \([1,0]+X\) a worm
ordinal \(\mathrm{ord}(X)<\varepsilon_0\) and shows that every step
lowers it (§4). The battle from \([1,0,k]\) starts at \(\tau_{k+1}\), a
tower of \(k\) omegas.

\textbf{Theorem 2 (unprovability for \(R\); proved).} The start letters
\(k_j\) of the battles, and the beep times of \(M_{51}\), eventually
dominate every function that is provably computable in PA. PA does not
prove the \(\Pi_2\) sentence ``\(R\) beeps infinitely often''.

\textbf{Theorem 3 (the machine; proved).} (1) \(M_{51}\) does not
quasihalt. (2) PA does not prove that \(M_{51}\) quasihalts. (3) PA does
not prove that \(M_{51}\) does not quasihalt. So \textbf{quasihalting of
\(M_{51}\) is independent of PA.} The only input about the machine is
the truth of the Rocq statements. The time bound
\(\tau(j+2)\ge2k_{j+1}+2\) is derived from the tape content at the
dispatch before the beep (Corollary 2.3).

\textbf{LEMMA G (proved, §6).} For every \(\beta<\varepsilon_0\),
\(\Psi(k)\ge H_\beta(k+1)\) for all large \(k\). Here \(\Psi(k)\) is the
counter returned by the battle from \([1,0,k]\). §6 proves more:

\begin{itemize}
\tightlist
\item
  \textbf{Theorem 6.20.}
  \(\Phi_{(k)}(z)\ge\frac12H_{\tau_{k+1}}\big(\lfloor(2z+k+1)/(8(k+1))\rfloor\big)\)
  whenever \(2z+k+1\ge8(k+1)^2+1000\). Here \(\Phi_{(k)}(z)\) is the
  counter returned by the battle of the one-letter worm \((k)\) with
  counter \(z\). So, at a large counter, this battle is at least the
  Hardy function of its own ordinal \(\tau_{k+1}\), at a linearly slowed
  argument.
\item
  \textbf{Corollary 6.22.}
  \(\Psi(k)\ge H_{\tau_{\lfloor k/2\rfloor}}(k)\) for all large \(k\).
\end{itemize}

\textbf{The method (§6).}

\begin{itemize}
\tightlist
\item
  Every list that \(R\) reaches is in a \emph{normal form} (Lemma 6.9).
  Each ordinal has exactly one normal-form worm, and no worm with that
  ordinal is smaller (Lemma 6.4).
\item
  On normal forms, each step of \(R\) removes the \(z\) trailing zeros
  of the list and then takes the largest ordinal below the ordinal of
  what remains whose normal-form worm fits into the new total size of
  the list (Proposition 6.12). The removed zeros are accounted for as
  \(z\) successor steps of the same descent (Theorem 6.14).
\item
  Hence a battle is the longest strictly decreasing sequence of ordinals
  in which the term at each time has a worm of size at most that time
  (Theorem 6.14).
\item
  Such sequences can be built along the Buchholz--Wainer fundamental
  sequences, regenerating time at each limit step (Theorem 6.19).
\end{itemize}

The exact structure laws of §§3--5 are used throughout. They are prefix
intactness, the composition law \(\Phi_{A0Y}(z)=\Phi_A(1+\Phi_Y(z))\),
lifts, and the counter lemmas.

\textbf{Verdict.} No flaw was found in the process or the machine. Every
battle ends (Theorem 1), and quasihalting of \(M_{51}\) is independent
of PA (Theorem 3).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{1. Plain-language overview}\label{plain-language-overview}

\textbf{The process.} The process \(R\) manipulates a finite list of
natural numbers that always starts with \(1,0\). The rest of the list,
call it the \emph{worm} \(X\), changes at every step. The number \(z\)
of zeros at the end of the list is a \emph{counter}. If the worm is all
zeros, the process \emph{beeps} and starts a new \emph{battle} from the
one-letter worm \((z)\), so the counter becomes the size of the next
opponent. Otherwise the zeros at the end are removed, the last letter
\(c\) is lowered by one, and a certain infinite periodic continuation
\(e\) of the list is formed. From the continuation one reads off an
infinite, ordered list of \emph{candidates} \(C_0,C_1,C_2,\dots\)
(initial pieces of \(e\) with their last letter possibly lowered), and
the process jumps to candidate number \(2z+1\). The counter is not
carried over: whatever zeros the new candidate happens to end with
become the new counter.

\textbf{What is proved here.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Every battle ends} (Theorem 1). Each worm gets an ordinal below
  \(\varepsilon_0\), a ``worm ordinal'' of the kind used in
  Beklemishev's worm calculus, and every step lowers it (§4). So \(R\)
  beeps infinitely often. A machine-checked Rocq theorem (§2.3) says
  that the 51-state Turing machine \(M_{51}\) carries out \(R\), so
  \(M_{51}\) enters its beep state infinitely often.
\item
  \emph{Counters never get lost} (§5). Although the counter is reset at
  every step, its value survives in the shape of the candidate. Three
  exact inequalities make this precise: a size bound, monotonicity in
  the counter, and a \emph{doubling lemma}: lowering the last letter of
  a worm by one at least doubles the counter that the rest of the battle
  receives. From these: the battle from the one-letter worm \((k)\)
  returns a counter \(\Psi(k)\ge 2^{k+1}-1\), and the \(j\)-th battle
  starts from a worm \((k_j)\) with \(k_{j+1}\ge 2^{k_j+1}\).
\item
  \emph{How fast \(\Psi\) grows} (§6). PA-unprovability needs \(\Psi\)
  to outgrow every function that PA proves total. That is LEMMA G,
  proved in §6.

  \begin{itemize}
  \tightlist
  \item
    The counter is reset at every step, but the \emph{total size} of the
    list is not; the size of an entry \(x\) is \(x+1\). A step with
    counter \(z\) adds exactly \(z+1\) to the total size.
  \item
    Every ordinal has exactly one worm in \emph{normal form}, and no
    worm with that ordinal is smaller. The run of \(R\) never leaves
    normal forms. On normal forms, the candidate chosen by \(R\) is the
    largest ordinal below the ordinal of the list without its trailing
    zeros whose normal form fits into the new total size.
  \item
    So a battle is a \emph{greedy} descent through the ordinals under a
    size budget that grows by one per unit of time. A greedy descent
    under such a budget is the longest possible one. To bound a battle
    from below, it is therefore enough to exhibit \emph{one} long
    descent that respects the budget.
  \item
    Such a descent is built along the Buchholz--Wainer fundamental
    sequences, slowed down so that the size budget is respected. At each
    limit step it first spends a cheap summand \(\omega^2\), which buys
    an exponential amount of time.
  \end{itemize}

  This gives Hardy-function lower bounds at every level below
  \(\varepsilon_0\).
\item
  \emph{Unprovability and independence} (§§7--8). PA does not prove that
  \(R\) beeps forever, and whether \(M_{51}\) quasihalts is independent
  of PA. These theorems follow from LEMMA G, the machine-checked
  simulation, and the classification theorem of Wainer and
  Buchholz--Wainer.
\end{enumerate}

\textbf{Why this is harder than the Kirby--Paris hydra.} In the
Kirby--Paris hydra battle under their recursive strategy ({[}KP{]}
p.~292), each step is exactly one fundamental-sequence step
\(\alpha\mapsto\alpha[c]\) (Definition A.1), and the stage counter \(c\)
grows by one at every step and is never reset. Here neither holds. The
candidate number \(2z+1\) is compared with the \emph{width} of the
periodic part, which grows as the worm grows, so one step can descend
much further than \(\alpha[z]\) would. And the counter is reset at every
step and rebuilt by the battles of sub-worms. A step-by-step comparison
with a Buchholz--Wainer descent therefore breaks down. §6 avoids it. It
never follows the battle step by step: it compares the battle with all
budgeted descents at once (Theorem 6.14), and then builds one good
descent by hand (Theorem 6.19).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{2. The process \(R\), the machine
\(M_{51}\), and the
sentences}{2. The process R, the machine M\_\{51\}, and the sentences}}\label{the-process-r-the-machine-m_51-and-the-sentences}

\subsubsection{2.1 The process}\label{the-process}

The process is the following Python function \texttt{step} (the
reference implementation \texttt{ref51.py}, verbatim):

\begin{verbatim}
def cand(S0, n):
    c = S0[-1]
    r = max(i for i in range(len(S0)) if S0[i] < c)
    Sp = S0[:-1] + [c - 1]
    B = Sp[r + 1:]
    def E(i):
        return Sp[i] if i < len(Sp) else B[(i - len(Sp)) % len(B)]
    idx = 0; L = len(S0) + 1
    while True:
        pre = [E(i) for i in range(L - 1)]
        for v in range(E(L - 1) + 1):
            if idx == n: return pre + [v]
            idx += 1
        L += 1
def step(S):
    z = 0
    while z < len(S) and S[len(S) - 1 - z] == 0: z += 1
    S0 = S[:len(S) - z]
    if S0 == [1]: return True, [1, 0, z]
    return False, cand(S0, 1 + 2 * z)
\end{verbatim}

The run starts at \(S_0=[1,0]\) and \(S_{j+1}\) is the second component
of \texttt{step}\((S_j)\). Step \(j\) \emph{beeps} if the first
component is \texttt{True}. The Rocq file \texttt{Proc.v} transcribes
these two functions line by line (§2.3), so the process of this section
is literally the one in the machine-checked theorem.

\textbf{Worm notation.} Every \(S_j\) has the form \([1,0]\) followed by
a finite sequence of naturals (by induction on \(j\): see the
description of a step below). A \textbf{worm} is a finite sequence
\(X=(x_1,\dots,x_p)\) of naturals; \(\varnothing\) is the empty worm,
juxtaposition is concatenation, \(0^m\) is a block of \(m\) zeros, and
\(|X|=p\). Write \[\langle X,z\rangle:=[1,0]+X+[0]^z .\] Different pairs
can denote the same list: \(\langle X0,z\rangle=\langle X,z+1\rangle\).
A worm is \textbf{stripped} if it is nonempty and its last letter is
\(\ge1\). Every list \([1,0]+X\) is either
\(\langle\varnothing,m\rangle\) (all zeros after \([1,0]\)) or
\(\langle Y,z\rangle\) for a unique stripped \(Y\) and \(z\ge0\).

\textbf{One step, in worm notation.} Let \(S=[1,0]+X\).

\begin{itemize}
\tightlist
\item
  \emph{Beep.} If \(X=0^m\), the loop counts \(z=m+1\) zeros (the \(0\)
  of \([1,0]\) counts too), \(S_0=[1]\), and the step beeps and returns
  \([1,0,m+1]=\langle(m+1),0\rangle\).
\item
  \emph{Non-beep.} Otherwise \(S=\langle Y,z\rangle\) with
  \(Y=(y_1,\dots,y_p)\) stripped, and the loop counts exactly the \(z\)
  final zeros (it stops at \(y_p\ge1\)). Then \(S_0=[1,0]+Y\) and
  \(c=y_p\). Put \(y_0:=0\), the \(0\) of \([1,0]\), which plays the
  role of a \emph{base letter}. In \texttt{cand}, \(S_0[0]=1\),
  \(S_0[1]=y_0=0<c\) and \(S_0[i+1]=y_i\), so \texttt{r} \(=r(Y)+1\)
  with
  \[r(Y):=\max\{\,i\in\{0,\dots,p-1\}:y_i<c\,\}\qquad(\text{well defined, since }y_0=0<c).\]
  Write \(Y^-:=(y_1,\dots,y_{p-1},c-1)\) (the last letter lowered),
  \[B(Y):=(y_{r+1},\dots,y_{p-1},c-1)\quad(r=r(Y);\ |B(Y)|=p-r\ge1),\]
  and let \(e=e(Y)=(e_1,e_2,\dots)\) be the infinite sequence
  \(Y^-B(Y)B(Y)B(Y)\cdots\). Then \texttt{Sp} \(=[1,0]+Y^-\), \texttt{B}
  \(=B(Y)\), and \texttt{E(i)} is the \(i\)-th entry of \([1,0]+e\). In
  the loop, \texttt{L} \(=i+3\) with \(i\ge p\), \texttt{pre}
  \(=[1,0]+(e_1,\dots,e_i)\) and \texttt{E(L-1)} \(=e_{i+1}\). So the
  \textbf{candidates of \(Y\)}, in the order of the loop, are
  \[C(i,v):=(e_1,\dots,e_i,v)\qquad\text{for }i=p,p+1,p+2,\dots\text{ and, within each }i,\ v=0,1,\dots,e_{i+1}.\]
  Number them \(C_0(Y),C_1(Y),\dots\) in this order. The step returns
  \([1,0]+C_{2z+1}(Y)\), without a beep. Call the candidates with the
  same \(i\) the \textbf{group \(i\)}. It has \(e_{i+1}+1\) members, and
  its last member is \((e_1,\dots,e_{i+1})\).
\end{itemize}

So, in short: \([1,0]+0^m=\langle\varnothing,m\rangle\) beeps and is
followed by \(\langle(m+1),0\rangle\); and
\(\langle Y,z\rangle\mapsto[1,0]+C_{2z+1}(Y)\) for stripped \(Y\).

\textbf{Battles.} A \textbf{battle} is the part of the run from a list
\([1,0,k]=\langle(k),0\rangle\) up to the next beep. By the first case,
after every beep the run is at some \(\langle(k),0\rangle\) with
\(k\ge1\). The run starts with a beep: \(S_0=[1,0]\) beeps and
\(S_1=[1,0,1]\). If the battle from \(\langle(k),0\rangle\) ends
(Theorem 1 shows that every battle does), it ends at a list
\([1,0]+0^{m}\), which beeps, and the next battle starts from
\(\langle(m+1),0\rangle\). Here \(m\ge2\), because every candidate has
at least two letters (\(i\ge p\ge1\)). Write
\[\Psi(k):=m\quad\text{(the number of zeros at the end of the battle from }\langle(k),0\rangle),\qquad k_1:=1,\quad k_{j+1}:=1+\Psi(k_j).\]
Battle \(j\) (\(j\ge1\)) starts from \(\langle(k_j),0\rangle\). For
example \(C_1((1))=(0,0,0)\), so the first battle is
\([1,0,1]\to[1,0,0,0,0]\), which beeps: \(\Psi(1)=3\) and \(k_2=4\).
This matches the Rocq check \texttt{Sseq\_check}
(\(S_0,\dots,S_6=[1,0],[1,0,1],[1,0,0,0,0],[1,0,4],[1,0,3,1],[1,0,3,0,1],[1,0,3,0,0,0,0]\)).

\textbf{Beep indices.} Let \(b_1<b_2<\cdots\) be the indices \(j\) at
which step \(j\) beeps. Then \(b_1=0\), and for \(j\ge1\),
\(S_{b_{j+1}}=[1,0]+0^{\Psi(k_j)}\) is the last list of battle \(j\). In
particular
\[S_{b_{j+1}}=\langle\varnothing,\,k_{j+1}-1\rangle .\tag{2.1}\]

\subsubsection{2.2 The machine}\label{the-machine}

\(M_{51}\) is the machine of Appendix B (file \texttt{beeper51.txt}): 51
states, 2 symbols, start state 30, beep state 50. It is Racheline's
51-state machine with one change: the original halting transition (state
50 reading 1) is replaced by \texttt{0L48}, the same as state 50 reading
0. All 102 transitions of \texttt{beeper51.txt} are defined (checked:
every row has two entries of the form write--move--next), so
\textbf{\(M_{51}\) never halts}. The table and the start states are used
only through the Rocq development of §2.3, whose machine file
\texttt{Machine51.v} is generated from \texttt{beeper51.txt}.
Regenerating it (in \texttt{rocq51.tar.gz}:
\texttt{python3\ -I\ gen/gen\_machine.py\ sources/beeper51.txt\ \textless{}out\ dir\textgreater{}})
gives a file byte-identical to \texttt{Machine51.v}. An independent
parse of \texttt{Machine51.v} agrees with \texttt{beeper51.txt} entry by
entry, all 102 entries.

\textbf{Beeps of the machine.} \(M_{51}\) \emph{beeps at time \(t\)} if
its configuration after \(t\) steps is in state 50. Since the start
state is not 50, this means an \emph{entry} into state 50 at step \(t\).
Let \(\tau_{30}(1)<\tau_{30}(2)<\cdots\) be the beep times of the run
from the blank tape in state 30, and \(\tau_{31}(\cdot)\) those of the
run started in state 31 on the blank tape (used as an intermediate
object in the Rocq development).

\subsubsection{2.3 The machine-checked simulation
theorem}\label{the-machine-checked-simulation-theorem}

The connection between \(M_{51}\) and \(R\) is a theorem of the Rocq
development \texttt{rocq51.tar.gz}. Its README states: complete, nothing
admitted. The independent kernel checker, re-run separately for this
document and by a referee,
\texttt{rocqchk\ -o\ -Q\ .\ M51\ M51.Main\ M51.ProcCheck} reports
\texttt{Modules\ were\ successfully\ checked} and
\texttt{Axioms:\ \textless{}none\textgreater{}} (no type-in-type, no
unsafe fixpoints, no assumed positivity). \texttt{grep} finds no
\texttt{Admitted}, \texttt{admit}, \texttt{Axiom}, \texttt{Abort} or
\texttt{Parameter} in the \texttt{.v} files.

\textbf{Statements used (from \texttt{Main.v}, verbatim).}

\begin{verbatim}
Corollary M51_run_fun (j : nat) :
  exists t, run delta t C31 = Some (Dconf (Sseq j)) /\ nbeeps_run delta t C31 = 1 + nbeep_before j.

Theorem M51_run30 (j : nat) :
  exists t, Steps delta isbeep t (1 + nbeep_before j) C30 (DconfJ (Sseq j) (tail30 (nbeep_before j))).
\end{verbatim}

\textbf{The definitions these statements rest on} (the trusted base,
besides the Rocq kernel). Each was read against its source.

\begin{itemize}
\item
  \emph{Turing machines} (\texttt{TM.v}). A configuration is
  \texttt{(q,\ L,\ x,\ R)}: state, the cells left of the head as an
  infinite stream listed outward, the symbol under the head, and the
  cells to the right likewise. One step is

\begin{verbatim}
Definition step (C : Conf) : option Conf :=
  match C with
  | (q, L, x, R) =>
    match delta q x with
    | None => None
    | Some (w, Lft, q') => Some (q', stl L, shd L, w >> R)
    | Some (w, Rgt, q') => Some (q', w >> L, shd R, stl R)
    end
  end.
\end{verbatim}

  so a step writes \texttt{w} in the head cell, moves the head one cell,
  and changes no other cell. \texttt{run\ n\ C} iterates \texttt{step}
  \(n\) times (\texttt{None} if a step is undefined).
  \texttt{Steps\ n\ b\ C\ C\textquotesingle{}} holds iff \(C\) reaches
  \(C'\) in exactly \(n\) defined steps and exactly \(b\) of the \(n\)
  configurations from which a step is taken are in a beep state
  (constructors \texttt{steps0\ C\ :\ Steps\ 0\ 0\ C\ C} and
  \texttt{stepsS\ :\ step\ C\ =\ Some\ C\textquotesingle{}\ -\textgreater{}\ Steps\ n\ b\ C\textquotesingle{}\ C\textquotesingle{}\textquotesingle{}\ -\textgreater{}\ Steps\ (S\ n)\ (bp\ C\ +\ b)\ C\ C\textquotesingle{}\textquotesingle{}},
  with \texttt{bp\ C} \(=1\) iff the state of \(C\) is a beep state).
  \texttt{Steps\ n\ b\ C\ C\textquotesingle{}} implies
  \texttt{run\ n\ C\ =\ Some\ C\textquotesingle{}}
  (\texttt{Steps\_run}).
\item
  \emph{The machine} (\texttt{Machine51.v}, generated from
  \texttt{beeper51.txt}; see §2.2). \texttt{Sym\ =\ s0\ \textbar{}\ s1}
  (\texttt{s0} blank), states \texttt{Q0}\ldots{}\texttt{Q50},
  \texttt{delta} the 102 transitions, \texttt{isbeep\ q} true only for
  \texttt{Q50}.
\item
  \emph{The process} (\texttt{Proc.v}). \texttt{tz}, \texttt{cand},
  \texttt{step}, \texttt{Sseq}, \texttt{nbeep\_before}, \texttt{pw},
  \texttt{cells}, \texttt{enc}, \texttt{Dconf}, \texttt{C31}. Compared
  \texttt{tz}, \texttt{maxlt}, \texttt{Efun}, \texttt{candloop},
  \texttt{cand} and \texttt{step} with \texttt{ref51.py} line by line:
  \texttt{tz\ S} is the number of trailing zeros; \texttt{step\ S}
  returns \texttt{(true,\ {[}1;0;z{]})} if the stripped list is
  \texttt{{[}1{]}}, else \texttt{(false,\ cand\ S0\ (1+2z))};
  \texttt{cand} computes \texttt{c}, \texttt{r} \(=\max\{i:S_0[i]<c\}\),
  \texttt{Sp}, \texttt{B\ =\ skipn\ (S\ r)\ Sp} and runs the candidate
  loop from \texttt{L\ =\ \textbar{}S0\textbar{}+1}, returning candidate
  number \(n\). (The fuel \(n+1\) of \texttt{candloop} is proved
  sufficient: \texttt{candloop\_returns}, \texttt{candloop\_fuel}.)
  \texttt{ProcCheck.v} also checks \texttt{step}, \texttt{enc} and
  \texttt{Sseq} against \texttt{ref51.py} by \texttt{vm\_compute} on 500
  random lists. \texttt{Sseq\ 0\ =\ {[}1;0{]}},
  \texttt{Sseq\ (S\ j)\ =\ snd\ (step\ (Sseq\ j))}, so \texttt{Sseq\ j}
  \(=S_j\) of §2.1. \texttt{nbeep\_before\ j} is the number of \(i<j\)
  such that step \(i\) beeps.
\item
  \emph{The encoding.} \texttt{enc\ S\ =\ cells\ (pw\ (rev\ S))}, where
  \texttt{pw} writes \(S=[s_0,\dots,s_m]\) as the pair word
  \(X^{s_m}UX^{s_{m-1}}U\cdots UX^{s_0}\) and \texttt{cells} maps
  \(X\mapsto\) \texttt{s1;s0}, \(U\mapsto\) \texttt{s1;s1}.
  \texttt{Dconf\ S\ =\ (Q22,\ blank,\ s0,\ enc\ S\ *\textgreater{}\ blank)}:
  state 22, head on a blank cell, blank to the left, \texttt{enc\ S} to
  the right, then blank. \texttt{C31\ =\ (Q31,\ blank,\ s0,\ blank)} and
  \texttt{C30\ =\ (Q30,\ blank,\ s0,\ blank)} (\texttt{Main.v}): the
  blank tape in state 31, resp. 30.
  \texttt{DconfJ\ S\ J\ =\ (Q22,\ blank,\ s0,\ enc\ S\ *\textgreater{}\ J)}
  (\texttt{Cycle.v}), and \texttt{tail30\ k} is the stream of \(11-k\)
  blanks, then one \texttt{s1} (the end marker written by the start-30
  run), then blanks, if \(k\le10\), and all blank if \(k\ge11\).
\item
  \emph{Beep counts} (\texttt{Main.v}). \texttt{nbeeps\_run\ d\ n\ C} is
  the number of the first \(n\) steps of the run from \(C\) that are
  taken from state 50. For a run that starts outside state 50 this is
  the number of times \(t\in\{1,\dots,n-1\}\) at which the configuration
  is in state 50.
\end{itemize}

\textbf{Facts derived from the statements.} The step function of
\texttt{TM.v} is a function, so the configuration after \(t\) steps is
unique; we write \(\mathrm{Conf}_{q}(t)\) for it (start state
\(q\in\{30,31\}\), blank tape).

\textbf{(Sim1)} For every \(j\) there is \(t\) such that
\(\mathrm{Conf}_{31}(t)=\) \texttt{Dconf\ (Sseq\ j)} and exactly
\(1+\)\texttt{nbeep\_before\ j} beeps of the start-31 run occur at times
\(<t\) (\texttt{M51\_run\_fun}). For every \(j\) there is \(t\) such
that \(\mathrm{Conf}_{30}(t)=\)
\texttt{DconfJ\ (Sseq\ j)\ (tail30\ (nbeep\_before\ j))} and exactly
\(1+\)\texttt{nbeep\_before\ j} beeps of the start-30 run occur at times
\(<t\) (\texttt{M51\_run30} and \texttt{Steps\_run}). In both cases the
configuration at time \(t\) is in state 22, so it is not a beep.

\textbf{(Sim2)} \emph{If \(R\) beeps infinitely often, so does
\(M_{51}\), from either start state.} By (Sim1) the number of beeps
before the time at which \texttt{Sseq\ j} is displayed is
\(1+\)\texttt{nbeep\_before\ j}, which is unbounded in \(j\).

\textbf{Lemma 2.1 (ones).} Let \texttt{ones(C)} be the number of cells
containing \texttt{s1} in a configuration \(C\) with finitely many such
cells. Then for both start states,
\texttt{ones}\((\mathrm{Conf}_q(t))\le t\).

\emph{Proof.} \texttt{ones(C30)\ =\ ones(C31)\ =\ 0}. By the definition
of \texttt{step} quoted above, a step changes only the content of one
cell (the old head cell, from \texttt{x} to \texttt{w}); every other
cell keeps its content, and the head moves. So \texttt{ones} grows by at
most \(1\) per step. \(\square\)

\textbf{Lemma 2.2 (ones of an encoding).} \texttt{enc\ S} contains
exactly \(\sum_i s_i+2(|S|-1)\) cells \texttt{s1}. In particular
\texttt{enc} \(([1,0]+0^m)\) contains \(2m+3\) of them.

\emph{Proof.} The pair word has \(|S|-1\) letters \(U\) (two \texttt{s1}
each) and \(\sum_i s_i\) letters \(X\) (one \texttt{s1} each). For
\([1,0]+0^m\): \(\sum s_i=1\) and \(|S|=m+2\). \(\square\)

\textbf{Corollary 2.3 (beep times).} Assume \(R\) beeps infinitely often
(Theorem 1). For \(q\in\{30,31\}\) and every \(j\ge1\),
\[\tau_q(j+2)\ \ge\ 2k_{j+1}+2\ >\ k_{j+1}.\]

\emph{Proof.} Let \(i=b_{j+1}\), the index of the beep that ends battle
\(j\). The beeps of \(R\) before step \(i\) are those at
\(b_1,\dots,b_j\), so \texttt{nbeep\_before\ i} \(=j\). By (Sim1) there
is a time \(t\) at which the start-\(q\) run shows \texttt{Sseq\ i}
\(=\langle\varnothing,k_{j+1}-1\rangle\) (by (2.1)), with exactly
\(j+1\) beeps at times \(<t\) and none at time \(t\). By Lemma 2.2 the
tape then contains at least \(2(k_{j+1}-1)+3=2k_{j+1}+1\) cells
\texttt{s1} (for \(q=30\) the marker in \texttt{tail30} can only add
one), so \(t\ge 2k_{j+1}+1\) by Lemma 2.1. The \((j+2)\)-th beep exists
by (Sim2) and comes after time \(t\). So \(\tau_q(j+2)\ge t+1\).
\(\square\)

\emph{Remarks.} (a) The development also proves
\texttt{M51\_beeps\_forever\_iff} (\(M_{51}\) from state 31 beeps
infinitely often iff \(R\) beeps infinitely often),
\texttt{M51\_run\_times} (the display times of \(S_0,S_1,\dots\)
increase strictly), and two facts about Racheline's unmodified table
(\texttt{orig\_never\_halts}, \texttt{M51\_state50\_reads\_0}). None of
them is needed below. (b) Only the \emph{truth} of the Rocq statements
is used, never their provability in PA. (c) The Rocq statements say
nothing about the growth of \(\Psi\); all growth facts below are about
\(R\) alone.

\subsubsection{2.4 The sentences}\label{the-sentences}

The language of PA is \(\{0,S,+,\times\}\). Fix the Cantor pairing
\(\langle x,y\rangle=\tfrac12(x+y)(x+y+1)+x\) (so
\(\langle x,y\rangle\ge x,y\)) and Gödel's
\(\beta(a,b,i)=a\bmod(1+(i+1)b)\) (so \(\beta(a,b,i)\le a\)), as is
standard. A finite list \(L=(l_0,\dots,l_{s})\) is coded by any
\(\langle s,\langle a,b\rangle\rangle\) with \(\beta(a,b,i)=l_i\) for
\(i\le s\); every code of \(L\) is \(\ge\) every entry of \(L\) and
\(\ge s\).

\textbf{Runs of \(R\).} \(\mathrm{Run}_R(j,w)\) is the \(\Delta_0\)
formula expressing: \(w\) codes a list \((D_0,\dots,D_s)\) of records;
each record \(D_i\) codes the list \(S_i\), a \emph{running beep count}
\(n_i\), and the auxiliary data of step \(i\) (its \(z\), \(r\), the
first \(|C|\) entries of \(e\), and the partial sums of the group sizes
up to the chosen candidate); \(S_0=[1,0]\); for \(i<s\) the data of step
\(i\) are correct and \(S_{i+1}\) is the result; \(n_0=1\) and
\(n_{i+1}=n_i+[\text{step }i+1\text{ beeps}]\); \(n_s=j\) and step \(s\)
beeps. Every condition is a check of finitely many entries against each
other with all quantifiers bounded by \(w\). Storing the count and the
intermediate sums in the witness keeps the formula \(\Delta_0\) without
any \(\Delta_0\) counting or summation (counting the beeps inside a
\(\Delta_0\) formula would otherwise need a separate argument). By
determinism of \texttt{step}:

\begin{itemize}
\tightlist
\item
  \textbf{(R1)} For \(j\ge1\), \(\exists w\,\mathrm{Run}_R(j,w)\) holds
  iff \(R\) has a \(j\)-th beep, and then every witness codes
  \(S_0,\dots,S_{b_j}\). For \(j\ge2\) it contains a code
  \(\langle s,\langle a,b\rangle\rangle\) of
  \(S_{b_j}=\langle\varnothing,k_j-1\rangle\), a list of length
  \(k_j+1\) (by (2.1)), so \(s=k_j\). This list contains the entry
  \(1\), so \(a\ge1\) and \(\langle a,b\rangle\ge1\); hence the code is
  \(\langle k_j,\langle a,b\rangle\rangle\ge k_j+1\), since
  \(\langle x,y\rangle\ge x+1\) when \(y\ge1\). A witness is \(\ge\)
  every code it contains, so \textbf{every witness is \(\ge k_j+1\).}
\end{itemize}

Put \(\theta_R(j,w):\equiv(j=0\wedge w=0)\vee\mathrm{Run}_R(j,w)\) and
\(\mathsf{Inf}_R:\equiv\forall j\,\exists w\,\theta_R(j,w)\), ``\(R\)
beeps infinitely often'', a \(\Pi_2\) sentence.

\textbf{Runs of \(M_{51}\).} \(\mathrm{Run}_M(k,w)\) is the \(\Delta_0\)
formula expressing: \(w\) codes records \(D_0,\dots,D_s\), where \(D_t\)
codes the configuration of \(M_{51}\) at time \(t\) (state, head
position, and the tape on the window \([-t,t]\) around the start cell)
and a running count \(m_t\) of the times \(\le t\) in state 50; \(D_0\)
is the blank tape in state 30 with \(m_0=0\); each \(D_{t+1}\) follows
from \(D_t\) by the table;
\(m_{t+1}=m_t+[\text{state at }t+1\text{ is }50]\); \(m_s=k\); the state
at time \(s\) is 50. Then:

\begin{itemize}
\tightlist
\item
  \textbf{(R2)} For \(k\ge1\), \(\exists w\,\mathrm{Run}_M(k,w)\) holds
  iff \(M_{51}\) has a \(k\)-th beep, and then every witness has
  \(s=\tau_{30}(k)\), so \textbf{every witness is \(\ge\tau_{30}(k)\).}
\end{itemize}

A \emph{run code of length \(t\)} is a code of records \(D_0,\dots,D_t\)
exactly as in \(\mathrm{Run}_M\) (configurations and running state-50
counts, \(D_0\) the start, each record following from the previous one),
without the two final conditions. Let \(B(t)\) be the \(\Sigma_1\)
formula ``there is a run code of length \(t\) whose state at time \(t\)
is 50'', and
\(\mathsf{QH}:\equiv\exists t_0\,\forall t\ge t_0\,\neg B(t)\),
``\(M_{51}\) quasihalts'' (from state 30), a \(\Sigma_2\) sentence.

\textbf{Lemma 2.4.} PA
\(\vdash\neg\mathsf{QH}\to\forall k\,\big(k=0\vee\exists w\,\mathrm{Run}_M(k,w)\big)\).

\emph{Proof (in PA).} First, any two run codes agree at every time where
both are defined: induction on the time, since the table is a function.
Also every run code of length \(t\) can be truncated to a run code of
any length \(t'\le t\) (the \(\beta\)-function lemma, provable in PA,
gives a code of the first \(t'+1\) records). Now assume
\(\neg\mathsf{QH}\) and prove the claim by induction on \(k\); the
formula is \(\Sigma_1\). For \(k=0\) it is trivial. For the step, put
\(t^*=0\) if \(k=0\); otherwise let \(w\) witness
\(\mathrm{Run}_M(k,w)\), with end time \(s\), and put \(t^*=s+1\). By
\(\neg\mathsf{QH}\) there is \(t\ge t^*\) with \(B(t)\); let \(w'\) be a
run code of length \(t\) ending in state 50. By the bounded least-number
principle let \(t'\) be the least time in \([t^*,t]\) at which \(w'\) is
in state 50. Truncate \(w'\) at \(t'\). If \(k\ge1\), then by agreement
with \(w\) the running count of \(w'\) at \(s\) is \(k\); if \(k=0\),
there is no state-50 time before \(t'\) at all (time \(0\) is in state
30). There are no state-50 times in \([t^*,t')\), so the count at \(t'\)
is \(k+1\), and the truncation witnesses \(\mathrm{Run}_M(k+1,\cdot)\).
\(\square\)

This is the only direction used. It needs neither the existence of long
runs nor non-halting inside PA. (Non-halting is true and easy anyway:
all 102 transitions are defined.)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{3. The structure of one
step}\label{the-structure-of-one-step}

Throughout this section \(Y=(y_1,\dots,y_p)\) is stripped, \(c=y_p\),
\(r=r(Y)\), \(B=B(Y)\), \(e=e(Y)\), as in §2.1. The \textbf{size} of a
worm is \(\mathrm{size}(X)=\sum_i(x_i+1)=|X|+\sum_ix_i\).

\textbf{Lemma 3.1 (the candidate list).}

\begin{itemize}
\tightlist
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    Every candidate of \(Y\) has \(Y^-=(e_1,\dots,e_p)\) as a prefix and
    has at least \(p+1\ge2\) letters.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \emph{Consecutive candidates.} Let \(C_n=(e_1,\dots,e_i,v)\). If
    \(v<e_{i+1}\) then \(C_{n+1}=(e_1,\dots,e_i,v+1)\); if \(v=e_{i+1}\)
    then \(C_{n+1}=(e_1,\dots,e_{i+1},0)=C_n0\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    \emph{Size.} \(\mathrm{size}(C_n(Y))=\mathrm{size}(Y)+n\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    \emph{The first group.} \(C_v(Y)=Y^-v\) for
    \(0\le v\le e_{p+1}=B_1\) (the first letter of \(B\)).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{4}
  \tightlist
  \item
    \emph{Expansions.} For \(j\ge0\) let
    \(Y[j]:=(e_1,\dots,e_{r+(j+1)|B|})\), that is, \(Y^-\) followed by
    \(j\) more copies of \(B\) (note \(Y^-=(y_1,\dots,y_r)B\), so
    \(Y[0]=Y^-\)). Put \(W(Y):=\mathrm{size}(B)\). For \(j\ge1\),
    \(Y[j]\) is the candidate \(C_{jW(Y)-1}(Y)\).
  \end{enumerate}
\end{itemize}

\emph{Proof.} (a) \(i\ge p\) and \((e_1,\dots,e_p)=Y^-\) by definition
of \(e\). (b) Within group \(i\), \(v\) runs through
\(0,\dots,e_{i+1}\); after its last member \((e_1,\dots,e_{i+1})\) comes
the first member \((e_1,\dots,e_{i+1},0)\) of group \(i+1\). (c) If
\(C_n=(e_1,\dots,e_i,v)\), the candidates before it are the \(e_{t}+1\)
members of each group \(t-1\) for \(t=p+1,\dots,i\), and \(v\) members
of group \(i\). So \(n=\sum_{t=p+1}^{i}(e_t+1)+v\), and
\(\mathrm{size}(C_n)=\sum_{t=1}^{i}(e_t+1)+(v+1)=\mathrm{size}(Y^-)+n+1=\mathrm{size}(Y)+n\).
(d) Group \(p\) is \(Y^-0,\dots,Y^-e_{p+1}\), and \(e_{p+1}\) is the
first entry after \(Y^-\), which is \(B_1\). (e) \(Y[j]\) is the last
member of group \(i=r+(j+1)|B|-1\ge p\) (as \(j\ge1\)). By (c), its
index is
\(\mathrm{size}(Y[j])-\mathrm{size}(Y)=\mathrm{size}(Y^-)+j\,\mathrm{size}(B)-\mathrm{size}(Y)=jW(Y)-1\).
\(\square\)

(\(Y[j]\) is the expansion of \(Y\) with \(j+1\) copies of \(B\) in
Beklemishev's worm calculus. By (e) it is one of the candidates; \(R\)
usually takes a candidate \emph{between} two such expansions.)

\textbf{Lemma 3.2 (prefix intactness).} Let \(A\) be any worm and \(Y\)
stripped. Then \(r(A0Y)=|A|+1+r(Y)\), \(B(A0Y)=B(Y)\), \((A0Y)^-=A0Y^-\)
and \(e(A0Y)=A\,0\,e(Y)\). Hence \(C_n(A0Y)=A\,0\,C_n(Y)\) for every
\(n\), and \((A0Y)[k]=A\,0\,(Y[k])\) for every \(k\ge0\) (Lemma 3.1(e)).
Hence for every \(z\), the step from \(\langle A0Y,z\rangle\) goes to
\([1,0]+A+[0]+C_{2z+1}(Y)\), and the step from \(\langle Y,z\rangle\)
goes to \([1,0]+C_{2z+1}(Y)\).

\emph{Proof.} Write \(X=A0Y=(x_1,\dots,x_q)\) with \(q=|A|+1+p\) and
\(x_0:=0\). The last letter is \(c\), and \(x_{|A|+1}=0<c\). So
\(r(X)\ge|A|+1\), and for \(i>|A|+1\) we have \(x_i<c\) iff
\(y_{i-|A|-1}<c\), where position \(|A|+1\) of \(X\) corresponds to the
base \(y_0=0\) of \(Y\). Hence \(r(X)=|A|+1+r(Y)\) and \(B(X)=B(Y)\).
Also \(X^-=A0Y^-\), so \(e(X)=A\,0\,e(Y)\). The candidates of \(X\) are
\((e(X)_1,\dots,e(X)_i,v)\) for \(i\ge q\) and \(v\le e(X)_{i+1}\), that
is, \(A0(e_1,\dots,e_{i'},v)\) with \(i'=i-|A|-1\ge p\) and
\(v\le e_{i'+1}\), in the same order. Finally
\((A0Y)[k]=(A0Y)^-B(A0Y)^k=A0Y^-B(Y)^k=A\,0\,(Y[k])\). \(\square\)

\textbf{Lemma 3.3 (last letter 1).} Let \(P\) be zero-free (possibly
empty) and \(f=(P0)(P0)(P0)\cdots\). List the \textbf{tails}
\(T_0(P),T_1(P),\dots\) as \((f_1,\dots,f_i,v)\) for \(i=0,1,2,\dots\)
and, within each \(i\), \(v=0,\dots,f_{i+1}\). Then
\(C_n(P1)=P\,0\,T_n(P)\) for every \(n\), and
\(\mathrm{size}(T_n(P))=n+1\).

\emph{Proof.} All letters of \(P\) are \(\ge1=c\), so \(r(P1)=0\) and
\(B(P1)=(P,0)=(P1)^-\). Hence \(e(P1)=(P0)(P0)\cdots\), whose first
\(|P|+1=|P1|\) entries are \(P0\) and the rest is \(f\) again. The
candidates are \((e_1,\dots,e_i,v)\) with \(i\ge|P|+1\), that is, \(P0\)
followed by \((f_1,\dots,f_{i'},v)\) with \(i'=i-|P|-1\ge0\),
\(v\le f_{i'+1}\), in the same order. For the size:
\(\mathrm{size}(P1)+n=\mathrm{size}(P0T_n)=\mathrm{size}(P)+1+\mathrm{size}(T_n)\)
by Lemma 3.1(c), and \(\mathrm{size}(P1)=\mathrm{size}(P)+2\).
\(\square\)

For example \(T_v(P)=(v)\) for \(v\le p_1\) (the first letter of \(P\)),
and \(T_n(\varnothing)=0^{n+1}\), so \(C_n((1))=0^{n+2}\).

\textbf{Lemma 3.4 (lifts).} For a worm \(X\) let \(X+1\) (\(X-1\)) add
(subtract) \(1\) to (from) every letter. Let \(Y\) be zero-free with
\(c\ge2\). Then \(Y-1\) is stripped, \(r(Y-1)=r(Y)\), \(B(Y-1)=B(Y)-1\)
and \(e(Y-1)=e(Y)-1\). Each group \(i\) of \(Y\) consists of its
\textbf{extra} \((e_1,\dots,e_i,0)\), followed by \(C'+1\) for the
members \(C'\) of group \(i\) of \(Y-1\), in order.

\emph{Proof.} The last letter of \(Y-1\) is \(c-1\ge1\). For
\(1\le i<p\): \(y_i-1<c-1\) iff \(y_i<c\); and the base \(0<c-1\). So
\(r(Y-1)=r(Y)\), and the rest follows from the definitions. Group \(i\)
of \(Y\) is \((e_1,\dots,e_i,v)\) for \(v=0,\dots,e_{i+1}\); for
\(v\ge1\) this is \((e_1-1,\dots,e_i-1,v-1)+1\), and \(v-1\) runs
through \(0,\dots,e_{i+1}-1\), which are the values allowed in group
\(i\) of \(Y-1\). \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{4. Worm ordinals, and Theorem 1
(termination)}\label{worm-ordinals-and-theorem-1-termination}

Ordinals below \(\varepsilon_0\) are written in Cantor normal form,
compared by (F2), and added by ordinary ordinal addition; \(\tau_0=0\),
\(\tau_{s+1}=\omega^{\tau_s}\) ((F6)).

\subsubsection{4.1 Definition}\label{definition}

Every worm \(W\) is uniquely \(W=A_0\,0\,A_1\,0\cdots0\,A_m\) with
zero-free (possibly empty) worms \(A_i\); \(m\) is the number of zeros
of \(W\). The \(A_i\) are the \textbf{blocks} of \(W\), and \(A_0\) is
its \textbf{first block}. By recursion on the largest letter define, for
zero-free \(A\),
\[\theta(A):=o(A-1)\qquad(\theta(\varnothing)=o(\varnothing)=0),\] and
for every worm \(W=A_0\,0\cdots0\,A_m\)
\[o(W):=[A_0\neq\varnothing]\cdot\omega^{\theta(A_0)}\;+\;\omega^{\theta(A_1)}+\dots+\omega^{\theta(A_m)}\]
(left-to-right ordinal sum; the first block is \textbf{counted} only if
it is nonempty, the others always). Finally the \textbf{ordinal of a
worm} is
\[\mathrm{ord}(X):=o(0X)=\omega^{\theta(A_0)}+\omega^{\theta(A_1)}+\dots+\omega^{\theta(A_m)}\qquad(X=A_0\,0\cdots0\,A_m),\]
all blocks counted. (The recursion terminates because \(A-1\) has a
smaller largest letter than \(A\). The leading \(0\) in \(0X\) is the
base letter of the list \([1,0]+X\).)

\textbf{Lemma 4.0 (basic facts).} For all worms \(A,W,X,Y\):

\begin{itemize}
\tightlist
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    \(o(W0)=o(W)+1\) and \(\mathrm{ord}(X0)=\mathrm{ord}(X)+1\); hence
    \(\mathrm{ord}(X0^z)=\mathrm{ord}(X)+z\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \(\mathrm{ord}(A0Y)=\mathrm{ord}(A)+\mathrm{ord}(Y)\), and
    \(o(A0Y)=o(A)+\mathrm{ord}(Y)\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    \(o(W)\le\mathrm{ord}(W)\), with equality if \(W\) starts with a
    nonzero letter.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    If \(Y\) is zero-free and nonempty, then
    \(\mathrm{ord}(Y)=o(Y)=\omega^{\theta(Y)}\) with \(\theta(Y)\ge1\);
    in particular \(\mathrm{ord}(Y)\ge\omega\) is a limit and is closed
    under addition (a sum of finitely many ordinals
    \(<\omega^{\theta(Y)}\) is \(<\omega^{\theta(Y)}\)).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{21}
  \tightlist
  \item
    \(o((k))=\tau_{k+1}\) and \(\mathrm{ord}((k))=\tau_{k+1}\) for
    \(k\ge1\). If the largest letter of \(W\) is \(\le h\), then
    \(o(W)<\tau_{h+2}\) and \(\mathrm{ord}(W)<\tau_{h+2}\). So all these
    ordinals are \(<\varepsilon_0\).
  \end{enumerate}
\end{itemize}

\emph{Proof.} (i) Appending \(0\) adds one block, the empty block after
the new zero, which is counted and contributes \(\omega^0=1\). (ii) The
blocks of \(A0Y\) are those of \(A\) followed by those of \(Y\); the
first block of \(Y\) now follows a zero and is counted. (iii)
\(\mathrm{ord}(W)\) also counts an empty first block, contributing a
leading \(1\). (iv) \(Y\) is a single block. \(Y-1\) is nonempty, and
the value \(o\) of a nonempty worm is \(\ge1\) (it has a counted block:
the block after a zero, or a nonempty first block). Every ordinal
\(\omega^\beta\) is closed under finite sums of smaller ordinals ((F2)).
(v) \(o((0))=\omega^{\theta(\varnothing)}=1=\tau_1\) (one empty block
after the zero), and
\(o((k))=\omega^{\theta((k))}=\omega^{o((k-1))}=\omega^{\tau_k}=\tau_{k+1}\)
by induction; \(\mathrm{ord}((k))=o((0,k))=\omega^{\theta((k))}\)
likewise. For the bound, induct on \(h\): if all letters are \(0\),
\(o(W)\) and \(\mathrm{ord}(W)\) are finite, \(<\tau_2=\omega\). For
\(h\ge1\), every block \(A\) has \(\theta(A)=o(A-1)<\tau_{h+1}\) by
induction, so every term is \(<\omega^{\tau_{h+1}}=\tau_{h+2}\), and
\(\tau_{h+2}\) is closed under finite sums. \(\square\)

\subsubsection{4.2 Three monotonicity
facts}\label{three-monotonicity-facts}

\textbf{Lemma 4.1 (appending raises \(o\)).} For every worm \(W\) and
letter \(a\ge0\): \(o(W)<o(Wa)\) and
\(\mathrm{ord}(W)<\mathrm{ord}(Wa)\). Hence \(o\) and \(\mathrm{ord}\)
strictly increase along prefixes, and \(\theta(A')<\theta(A)\) if \(A'\)
is a proper prefix of a zero-free \(A\).

\emph{Proof.} Induction on \(a\). For \(a=0\) use Lemma 4.0(i). Let
\(a\ge1\). If \(W=\varnothing\): \(o(\varnothing)=0<o((a))\). Otherwise
let \(D\) be the last block of \(W\); it is counted (it follows a zero,
or it is a nonempty first block). Write
\(o(W)=\sigma+\omega^{\theta(D)}\); then
\(o(Wa)=\sigma+\omega^{\theta(Da)}\), and
\(\theta(Da)=o((D-1)(a-1))>o(D-1)=\theta(D)\) by the induction
hypothesis for the letter \(a-1\) (applied to the worm \(D-1\)). Left
addition is strictly increasing. For \(\mathrm{ord}\) apply this to
\(0W\). The statement about \(\theta\) is the same computation.
\(\square\)

\textbf{Lemma 4.2 (lowering the last letter lowers \(o\)).} For every
worm \(W\) and letter \(a\ge1\): \(o(W(a-1))<o(Wa)\) and
\(\mathrm{ord}(W(a-1))<\mathrm{ord}(Wa)\). Hence \(o(Wu)<o(Wa)\) for all
\(u<a\); in particular \(o(Y^-)<o(Y)\) and
\(\mathrm{ord}(Y^-)<\mathrm{ord}(Y)\) for stripped \(Y\).

\emph{Proof.} Induction on \(a\). If \(W=\varnothing\):
\(o((a-1))<o((a))\), since \(o((0))=1<\omega=o((1))\) and, for
\(a\ge2\), \(\theta((a-1))=o((a-2))<o((a-1))=\theta((a))\) by induction.
Otherwise let \(D\) be the last (counted) block of \(W\) and
\(o(W)=\sigma+\omega^{\theta(D)}\). For \(a=1\):
\(o(W0)=\sigma+\omega^{\theta(D)}+1\), while
\(o(W1)=\sigma+\omega^{\theta(D1)}\) with
\(\theta(D1)=o((D-1)0)=\theta(D)+1\) by Lemma 4.0(i). Since
\(\omega^{\theta(D)}+1<\omega^{\theta(D)}\cdot2\le\omega^{\theta(D)+1}\),
we get \(o(W0)<o(W1)\). For \(a\ge2\):
\(\theta(D(a-1))=o((D-1)(a-2))<o((D-1)(a-1))=\theta(Da)\) by induction.
For \(\mathrm{ord}\) apply this to \(0W\). \(\square\)

\textbf{Lemma 4.3.} Let \(A'\) be zero-free, and let \(A''\) be a prefix
of \(A'\), possibly with its last letter lowered (but still \(\ge1\)).
Then \(\theta(A'')\le\theta(A')\).

\emph{Proof.} \(A''-1\) is a prefix of \(A'-1\), possibly with its last
letter lowered. Apply Lemmas 4.2 and 4.1 to \(o(A''-1)\le o(A'-1)\).
\(\square\)

\subsubsection{4.3 Every step lowers the
ordinal}\label{every-step-lowers-the-ordinal}

\textbf{Lemma 4.4.} For every stripped \(Y\) and every \(n\):
\(\mathrm{ord}(C_n(Y))<\mathrm{ord}(Y)\) and \(o(C_n(Y))<o(Y)\).

\emph{Proof.} Induction on the largest letter \(h\) of \(Y\), for all
stripped \(Y\) at once.

\emph{Reduction to the last block.} If \(Y\) contains a zero, write
\(Y=P0A\) with \(A\) its last block. \(A\) is zero-free and nonempty,
since \(Y\) is stripped. By Lemma 3.2, \(C_n(Y)=P0C_n(A)\). By Lemma
4.0(ii), \(\mathrm{ord}(C_n(Y))=\mathrm{ord}(P)+\mathrm{ord}(C_n(A))\)
and \(\mathrm{ord}(Y)=\mathrm{ord}(P)+\mathrm{ord}(A)\), and the same
with \(o(P)\) in place of \(\mathrm{ord}(P)\). Left addition is strictly
increasing, so it suffices to prove
\(\mathrm{ord}(C_n(A))<\mathrm{ord}(A)\) for zero-free \(A\) (whose
largest letter is \(\le h\)).

\emph{Zero-free \(A=(a_1,\dots,a_p)\), \(c=a_p\).} By Lemma
4.0(iii),(iv) it suffices to show \(\mathrm{ord}(C)<\omega^{\theta(A)}\)
for \(C=C_n(A)\). Since \(\mathrm{ord}(C)\) is the sum of
\(\omega^{\theta(D)}\) over all blocks \(D\) of \(C\), and
\(\omega^{\theta(A)}\) is closed under finite sums, it suffices that
\textbf{every block \(D\) of \(C\) has \(\theta(D)<\theta(A)\).}

\emph{Case \(c\ge2\).} All letters of \(e(A)\) are \(\ge1\) (those of
\(A^-\), and those of \(B\), which are letters of \(A\) or \(c-1\)). Let
\(C=(e_1,\dots,e_i,v)\). If \(v\ge1\), \(C\) is a single block and, by
Lemma 3.4, \(C-1\) is a candidate of \(A-1\), a stripped worm with
largest letter \(\le h-1\). By the induction hypothesis
\(\theta(C)=o(C-1)<o(A-1)=\theta(A)\). If \(v=0\) (an extra), the blocks
are \((e_1,\dots,e_i)\) and \(\varnothing\). First,
\(\theta(\varnothing)=0<\theta(A)\). Next,
\(\theta((e_1,\dots,e_i))=o((e_1-1,\dots,e_i-1))\). For \(i=p\) this is
\(o((A-1)^-)<o(A-1)\), by Lemma 4.2. For \(i>p\),
\((e_1-1,\dots,e_i-1)\) is the last member of group \(i-1\) of \(A-1\)
(Lemma 3.4: \(e(A-1)=e(A)-1\)), so the induction hypothesis applies.

\emph{Case \(c=1\).} Write \(A=A'1\) with \(A'\) zero-free. By Lemma
3.3, \(C=A'0T\) with \(T=T_n(A')\), a prefix of \((A'0)(A'0)\cdots\)
with its last letter possibly lowered. So every block of \(C\) is a
prefix of \(A'\), possibly with its last letter lowered: the first block
\(A'\), full copies of \(A'\), a truncated copy, possibly an empty
block. By Lemma 4.3 each has \(\theta\le\theta(A')\). And
\(\theta(A)=\theta(A'1)=o((A'-1)0)=\theta(A')+1>\theta(A')\) by Lemma
4.0(i). \(\square\)

\subsubsection{\texorpdfstring{4.4 Theorem 1, and the battle function
\(\Phi\)}{4.4 Theorem 1, and the battle function \textbackslash Phi}}\label{theorem-1-and-the-battle-function-phi}

\textbf{Theorem 1.} From every list \([1,0]+X\), the run of \(R\)
reaches a beep after finitely many steps. Hence every battle ends, \(R\)
beeps infinitely often, and by (Sim2) of §2.3 \(M_{51}\) enters state 50
infinitely often from either start state: \textbf{\(M_{51}\) does not
quasihalt.}

\emph{Proof.} Assign to the list \([1,0]+X\) the ordinal
\(\mathrm{ord}(X)<\varepsilon_0\). A non-beep step goes from
\([1,0]+Y0^z\) (\(Y\) stripped) to \([1,0]+C\) with \(C=C_{2z+1}(Y)\),
and
\(\mathrm{ord}(C)<\mathrm{ord}(Y)\le\mathrm{ord}(Y)+z=\mathrm{ord}(Y0^z)\)
by Lemmas 4.4 and 4.0(i). Every strictly decreasing sequence of ordinals
is finite. So a run without beeps is finite, that is, every run reaches
a list \([1,0]+0^m\), which beeps. \(\square\)

\textbf{Definition 4.5.} For a worm \(X\) and \(z\ge0\), let
\(\Phi_X(z)\) be the number \(m\) of zeros of the first list of the form
\([1,0]+0^m\) in the run from \(\langle X,z\rangle\) (it exists by
Theorem 1; if \(X0^z\) is all zeros, \(\Phi_X(z)=|X|+z\)). Thus
\(\Psi(k)=\Phi_{(k)}(0)\).

\textbf{Corollary 4.6 (composition law).} For all worms \(A,X,Y\), all
stripped \(Y'\), and all \(z\):
\[\Phi_\varnothing(z)=z,\qquad \Phi_{X0}(z)=\Phi_X(z+1),\qquad \Phi_{Y'}(z)=\Phi_{C_{2z+1}(Y')}(0),\qquad
\Phi_{A0Y}(z)=\Phi_A\big(1+\Phi_Y(z)\big).\]

\emph{Proof.} The first two hold by definition, since
\(\langle X0,z\rangle=\langle X,z+1\rangle\). The third holds because
the run from \(\langle Y',z\rangle\) goes to
\([1,0]+C_{2z+1}(Y')=\langle C_{2z+1}(Y'),0\rangle\) in one non-beep
step. For the fourth: if \(Y0^z\) is all zeros, both sides are
\(\Phi_A(|Y|+z+1)\). Otherwise let \([1,0]+W_0,\dots,[1,0]+W_T\) be the
run from \(\langle Y,z\rangle\) up to the first all-zero list
\([1,0]+W_T=[1,0]+0^m\), \(m=\Phi_Y(z)\). By Lemma 3.2 and induction on
\(t\), the run from \(\langle A0Y,z\rangle\) is \([1,0]+A+[0]+W_t\) for
\(t\le T\). None of these lists is all zero for \(t<T\) (each contains
the nonzero letters of \(W_t\)), and the last one is
\(\langle A,m+1\rangle\). \(\square\)

So the first steps of every battle are:
\(\langle(k),0\rangle\to\langle(k-1,1),0\rangle\to\langle(k-1,0,1),0\rangle\)
for \(k\ge2\) (by Lemma 3.1(d) and Lemma 3.3), and \(\Phi_{(1)}(0)=3\)
(Lemma 3.3: \(C_1((1))=0^3\)). Hence
\[\Psi(k)=\Phi_{(k-1)}(4)\qquad(k\ge2),\tag{4.1}\] and more generally
\(\Phi_{Pc}(0)=\Phi_{P(c-1)}(4)\) for zero-free \(P\) and \(c\ge2\), and
\(\Phi_{P1}(0)=\Phi_P(4)\) for zero-free nonempty \(P\). (For \(Pc\):
\(C_1(Pc)=(P,c-1,1)\) by Lemma 3.1(d), since \(e_{p+1}=B_1\ge1\); then
\(C_1(P(c-1)1)=(P,c-1,0,1)\) by Lemma 3.3; then apply Corollary 4.6.)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{5. Counters are never lost}\label{counters-are-never-lost}

The counter is reset at every step, but it is rebuilt from the shape of
the candidate. This section makes that exact.

\textbf{Lemma 5.1 (size bound).} For every stripped \(Y\) and every
\(z\): \(\Phi_Y(z)\ge\mathrm{size}(Y)+2z+1\). For every worm \(X\):
\(\Phi_X(z)\ge\mathrm{size}(X)+z\).

\emph{Proof.} Induction on the length of the run from
\(\langle Y,z\rangle\) to its first all-zero list (finite by Theorem 1).
The first step goes to \([1,0]+C\) with \(C=C_{2z+1}(Y)\), and
\(\mathrm{size}(C)=\mathrm{size}(Y)+2z+1\) by Lemma 3.1(c). If \(C\) is
all zeros, \(\Phi_Y(z)=|C|=\mathrm{size}(C)\). Otherwise \(C=Y'0^{z'}\)
with \(Y'\) stripped, the run from \(\langle Y',z'\rangle\) is one step
shorter, and
\(\Phi_Y(z)=\Phi_{Y'}(z')\ge\mathrm{size}(Y')+2z'+1>\mathrm{size}(C)\).
For a general \(X\) write \(X=Y0^j\) (\(Y\) stripped) and use
\(\Phi_X(z)=\Phi_Y(z+j)\), or \(X=0^j\) and \(\Phi_X(z)=j+z\).
\(\square\)

\textbf{Lemma 5.2 (counter lemma).} For all worms \(X,P\), every
stripped \(Y\), every letter \(v\ge0\) and all \(n,y,z\ge0\):

\begin{itemize}
\tightlist
\item
  \textbf{(M)} \(\Phi_X(z)<\Phi_X(z+1)\);
\item
  \textbf{(D) (doubling)} \(\Phi_{P(v+1)}(y)\ge\Phi_{Pv}(2y+2)\);
\item
  \textbf{(I) (index for counter)}
  \(\Phi_{C_{n+1}(Y)}(y)\ge\Phi_{C_n(Y)}(y+1)\).
\end{itemize}

\emph{Proof.} To an instance attach the worm \(U\) and the number \(u\)
given by: \(U=X\), \(u=z+1\) for (M); \(U=P(v+1)\), \(u=y\) for (D);
\(U=C_{n+1}(Y)\), \(u=y\) for (I). Its \textbf{key} is the pair
\((\mathrm{ord}(U)+u,\ |U|)\), ordered lexicographically. This is a
well-order. We prove all instances by induction on the key. As the
proofs below show, an instance of (M) or (D) uses only instances with
smaller keys, and an instance of (I) uses one instance of (D) with the
same key and instances of (M) with smaller keys. So at each key, first
(M) and (D) are proved, then (I). Two facts are used repeatedly: if
\(\lambda\) is a limit and \(\beta<\lambda\), then \(\beta+x<\lambda\)
for every finite \(x\); and \(\mathrm{ord}(Q)\ge\omega\) is a limit for
zero-free nonempty \(Q\) (Lemma 4.0(iv)).

\emph{(I) from (D).} By Lemma 3.1(b), either \(C_{n+1}=C_n0\), and then
\(\Phi_{C_{n+1}}(y)=\Phi_{C_n}(y+1)\); or \(C_n=Qv\) and
\(C_{n+1}=Q(v+1)\). In the second case (D) for \((Q,v,y)\) has the same
key and gives \(\Phi_{C_{n+1}}(y)\ge\Phi_{C_n}(2y+2)\). Then (M) for
\(C_n\) at the counters \(y+1,\dots,2y+1\) gives \(\ge\Phi_{C_n}(y+1)\).
These keys have first component
\(\mathrm{ord}(Qv)+x<\mathrm{ord}(Q(v+1))\): by Lemma 4.2,
\(\mathrm{ord}(Qv)<\mathrm{ord}(Q(v+1))\), and the latter is a limit
(its last block is nonempty).

\emph{(M) for \((X,z)\).} If \(X=\varnothing\): \(z<z+1\). If \(X=X'0\):
this is (M) for \((X',z+1)\), whose key has the same first component
(\(\mathrm{ord}(X'0)=\mathrm{ord}(X')+1\)) and a shorter worm. If \(X\)
is stripped and contains a zero, write \(X=A0Q\) with \(Q\) its last
block. By Corollary 4.6, \(\Phi_X(z)=\Phi_A(1+\Phi_Q(z))\) and
\(\Phi_X(z+1)=\Phi_A(1+\Phi_Q(z+1))\). Apply (M) for \((Q,z)\): its key
has first component \(\mathrm{ord}(Q)+z+1\le\mathrm{ord}(X)+z+1\) and a
shorter worm. Then apply (M) for \(A\) at the counters in between: their
keys have first component
\(\mathrm{ord}(A)+x<\mathrm{ord}(A)+\mathrm{ord}(Q)=\mathrm{ord}(X)\).
If \(X\) is zero-free and nonempty, write \(C_m=C_m(X)\). Then
\[\Phi_X(z+1)=\Phi_{C_{2z+3}}(0)\ \ge\ \Phi_{C_{2z+2}}(1)\ \ge\ \Phi_{C_{2z+1}}(2)\ >\ \Phi_{C_{2z+1}}(0)=\Phi_X(z),\]
by (I) twice and (M) twice. All these keys have first component
\(\mathrm{ord}(C_m)+x<\mathrm{ord}(X)\), by Lemma 4.4.

\emph{(D) for \((P,v,y)\).} If \(P\) contains a zero, write \(P=A0P'\)
with \(P'\) zero-free (possibly empty). By Corollary 4.6,
\(\Phi_{P(v+1)}(y)=\Phi_A(1+\Phi_{P'(v+1)}(y))\) and
\(\Phi_{Pv}(2y+2)=\Phi_A(1+\Phi_{P'v}(2y+2))\). Apply (D) for
\((P',v,y)\), whose key has first component
\(\le\mathrm{ord}(P(v+1))+y\) and a shorter worm. Then apply (M) for
\(A\), at keys
\(<\mathrm{ord}(A)+\mathrm{ord}(P'(v+1))=\mathrm{ord}(P(v+1))\). Now let
\(P\) be zero-free.

\begin{itemize}
\tightlist
\item
  \(v=0\), \(P=\varnothing\): \(\Phi_{(1)}(y)=2y+3=\Phi_{(0)}(2y+2)\),
  since \(C_{2y+1}((1))=0^{2y+3}\).
\item
  \(v=0\), \(P\ne\varnothing\): by Lemma 3.3, \(C_{2y+1}(P1)=P0T\) with
  \(T=T_{2y+1}(P)\) and \(\mathrm{size}(T)=2y+2\). By Corollary 4.6 and
  Lemma 5.1, \(\Phi_{P1}(y)=\Phi_P(1+\Phi_T(0))\) with
  \(\Phi_T(0)\ge2y+2\). By (M) for \(P\), this is
  \(\ge\Phi_P(2y+3)=\Phi_{P0}(2y+2)\). The keys used have first
  component
  \(\mathrm{ord}(P)+x<\omega^{\theta(P)}\cdot2\le\omega^{\theta(P)+1}=\mathrm{ord}(P1)\).
\item
  \(v\ge1\): \(P(v+1)\) is zero-free with last letter \(\ge2\). By
  Corollary 4.6 and (I) applied \(2y+1\) times (keys
  \(<\mathrm{ord}(P(v+1))\) by Lemma 4.4),
  \[\Phi_{P(v+1)}(y)=\Phi_{C_{2y+1}}(0)\ge\Phi_{C_{2y}}(1)\ge\dots\ge\Phi_{C_0}(2y+1),\]
  and \(C_0=C_0(P(v+1))=(P,v,0)\) by Lemma 3.1(d). So this is
  \(\Phi_{Pv}(2y+2)\). \(\square\)
\end{itemize}

\textbf{Corollary 5.3.}

\begin{itemize}
\tightlist
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    \emph{(Choosing a candidate.)} For stripped \(Y\) and
    \(0\le n\le 2z+1\): \(\Phi_Y(z)\ge\Phi_{C_n(Y)}(2z+1-n)\). In
    particular, with \(Y[j]\) and \(W(Y)\) as in Lemma 3.1(e),
    \(\Phi_Y(z)\ge\Phi_{Y[j]}(2z+2-jW(Y))\) whenever \(1\le j\) and
    \(jW(Y)\le2z+2\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \emph{(Appending.)} \(\Phi_{Xa}(z)\ge\Phi_X(z+1)>\Phi_X(z)\) for
    every worm \(X\) and letter \(a\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    \emph{(Iterated doubling.)}
    \(\Phi_{P(v+m)}(y)\ge\Phi_{Pv}(2^m(y+2)-2)\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    \(\Psi\) is strictly increasing, \(\Psi(k)\ge2^{k+1}-1\),
    \(k_{j+1}\ge2^{k_j+1}\), and \(k_j\ge j\) for all \(j\ge1\).
  \end{enumerate}
\end{itemize}

\emph{Proof.} (a) Corollary 4.6 and (I), \(2z+1-n\) times; for the
second form take \(n=jW(Y)-1\) (Lemma 3.1(e)). (b)
\(\Phi_{X0}(z)=\Phi_X(z+1)\), and for \(a\ge1\) use (D) repeatedly and
(M). (c) \(m\) applications of (D), with \(y\mapsto2y+2\) iterated \(m\)
times. (d)
\(\Psi(k+1)=\Phi_{(k+1)}(0)\ge\Phi_{(k)}(2)>\Phi_{(k)}(0)=\Psi(k)\) by
(D) and (M). By (c) with \(P=\varnothing\), \(v=0\), \(y=0\):
\(\Psi(k)\ge\Phi_{(0)}(2^{k+1}-2)=2^{k+1}-1\). Then
\(k_{j+1}=1+\Psi(k_j)\ge2^{k_j+1}>k_j\), and \(k_1=1\). \(\square\)

These bounds are exact facts about \(R\), with complete proofs. They are
far too weak for PA-unprovability: \(2^{k+1}\) is elementary. The next
section proves the growth that PA-unprovability needs.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{6. Growth: LEMMA G}\label{growth-lemma-g}

\emph{Conventions are those of §§1--5 and of Appendix A: \(\alpha[n]\)
is the Buchholz--Wainer fundamental sequence (Definition A.1),
\(H_\alpha\) and \(F_\alpha\) are the Hardy and fast-growing functions
(§A.3), \(N(\cdot)\) is the norm of (F5), and \(\tau_0=0\),
\(\tau_{s+1}=\omega^{\tau_s}\). This section proves LEMMA G, the growth
lemma used in §§7--8.}

\textbf{Main results.}

\begin{itemize}
\tightlist
\item
  \textbf{Theorem 6.20.} For all \(k\ge1\) and \(z\ge0\) with
  \(2z+k+1\ge8(k+1)^2+1000\):
  \[\Phi_{(k)}(z)\ \ge\ \tfrac12\,H_{\tau_{k+1}}\Big(\Big\lfloor\frac{2z+k+1}{8(k+1)}\Big\rfloor\Big).\]
  So the battle of a single letter \(k\) with a large counter is at
  least the Hardy function of its own ordinal
  \(\mathrm{ord}((k))=\tau_{k+1}\), with the argument divided by
  \(4(k+1)\). No tower level is lost.
\item
  \textbf{Corollary 6.21 (LEMMA G*).} For every \(m\ge1\), with
  \(j=\max(m,3)\): \(\Phi_{(j)}(z)\ge H_{\tau_m}(z)\) for all large
  \(z\).
\item
  \textbf{Corollary 6.22 (LEMMA G).} For every \(\beta<\varepsilon_0\):
  \(\Psi(k)\ge H_\beta(k+1)\) for all large \(k\). Moreover
  \(\Psi(k)\ge H_{\tau_{\lfloor k/2\rfloor}}(k)\) for all large \(k\).
\end{itemize}

\textbf{How the proof goes.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Normal forms (§§6.2--6.5).} A worm is in normal form (NF) if no
  term of its ordinal is absorbed, at any level. Every ordinal below
  \(\varepsilon_0\) has exactly one NF worm, and no worm with that
  ordinal is smaller (Lemma 6.4). On NF worms the ordinal order is the
  lexicographic order (Lemma 6.7). Every battle stays inside NF (Lemma
  6.9). On NF worms, the candidate \(C_n(Y)\) is the \textbf{size-greedy
  predecessor} of \(Y\): among all ordinals below \(o(Y)\) that have a
  worm of size at most \(\mathrm{size}(Y)+n\), it has the largest one
  (Proposition 6.12).
\item
  \emph{Battles are optimal plays (§6.6).} Call a strictly decreasing
  sequence of ordinals a \emph{play} if its \(i\)-th term has a worm of
  size at most (start size)\(+i\). The total size of the list of \(R\)
  grows by at least one per step, and by Proposition 6.12 the battle
  always takes the largest ordinal allowed. So no play outlasts the
  battle (Theorem 6.14). This is a comparison principle between the
  battle and arbitrary descents: to bound \(\Phi\) from below, it is
  enough to exhibit \textbf{one} long play, and plays may use
  Buchholz--Wainer fundamental sequences freely.
\item
  \emph{A Hardy bound for plays (§§6.7--6.8).} From \((\alpha,t)\) with
  \(t\ge 8\|\alpha\|^2+1000\), where \(\|\alpha\|\) is the size of the
  NF worm of \(\alpha\), some play from \((\alpha,t)\) ends at a time
  \(\ge H_\alpha(\lfloor t/(8\|\alpha\|)\rfloor)\) (Theorem 6.19). The
  proof is a transfinite induction. At a limit \(\lambda\) the play
  moves to \(\lambda[y]+\omega^2\) with
  \(y=\lfloor t/(8\|\lambda\|)\rfloor\). It burns the summand
  \(\omega^2\) first, which raises the available time exponentially, and
  then continues from \(\lambda[y]\) with ample time.
\end{enumerate}

\textbf{The key new idea, in brief.} The counter of \(R\) is reset at
every step, but the \emph{total size} of the list is never reset: it
grows by \(z+1\) at a step with counter \(z\), and the next candidate is
the largest ordinal that fits in that size. So a battle is a
``budgeted'' ordinal descent, with budget equal to elapsed time, that is
greedy. The greedy descent is the longest descent under that budget. A
slowed-down Hardy descent fits under the same budget once a cheap
summand \(\omega^2\) is spent at each limit step to regenerate time.

\subsubsection{6.1 The statement, and two
reductions}\label{the-statement-and-two-reductions}

\textbf{LEMMA G.} For every \(\beta<\varepsilon_0\) there is \(K\) such
that \(\Psi(k)\ge H_\beta(k+1)\) for all \(k\ge K\).

(Here \(H_\beta\) is the Buchholz--Wainer Hardy function, §A.3.) This is
the only ingredient of Theorems 2 and 3 (§§7--8) beyond §§2--5. It
reduces to a statement about the battle functions
\(z\mapsto\Phi_{(j)}(z)\) of the one-letter worms \((j)\) with a
\emph{large} counter \(z\):

\textbf{LEMMA G*.} For every \(m\ge1\) there is \(j\ge1\) such that
\(\Phi_{(j)}(z)\ge H_{\tau_m}(z)\) for all sufficiently large \(z\).

\textbf{Proposition 6.1.} LEMMA G* implies LEMMA G.

\emph{Proof.} Let \(\beta<\varepsilon_0\). By (F6) there is \(m\) with
\(\beta<\tau_m\). Let \(j\) be given by LEMMA G* for \(m+1\), and
\(z_0\) such that \(\Phi_{(j)}(z)\ge H_{\tau_{m+1}}(z)\) for
\(z\ge z_0\). For \(k>j\), Corollary 5.3(c) with \(P=\varnothing\),
\(v=j\), \(y=0\) and \(k-j\) doublings (the parameter called \(m\)
there) gives
\[\Psi(k)=\Phi_{(k)}(0)\ \ge\ \Phi_{(j)}(Z_k),\qquad Z_k:=2^{k-j+1}-2 .\]
Take \(K\) so large that for \(k\ge K\): \(Z_k\ge z_0\), \(Z_k\ge k+1\)
and \(Z_k\ge N(\beta)\). Then for \(k\ge K\):
\(\Phi_{(j)}(Z_k)\ge H_{\tau_{m+1}}(Z_k)\); next
\(H_{\tau_{m+1}}(Z_k)\ge H_\beta(Z_k)\) by Corollary A.11, since
\(\beta<\tau_m<\tau_{m+1}\) and \(N(\beta)\le Z_k\); and
\(H_\beta(Z_k)\ge H_\beta(k+1)\) by Lemma A.6. \(\square\)

\textbf{Proposition 6.2.} Let \(2\uparrow\uparrow0=1\),
\(2\uparrow\uparrow(i+1)=2^{2\uparrow\uparrow i}\) and
\(\log^*x=\min\{i:2\uparrow\uparrow i\ge x\}\). Suppose
\(\Psi(k)\ge H_{\tau_{f(k)}}(2)\) for all large \(k\), where
\(f(k)\ge\log^*(k+1)+3\). Then LEMMA G holds.

\emph{Proof.} Put \(a_s=H_{\tau_s}(2)\). For \(s\ge2\),
\(\tau_s\cdot2=\tau_s+\tau_s\) is a normal sum of norm \(2\) and
\(\tau_s\cdot2<\tau_{s+1}\). So Corollary A.11 and Lemma A.8(a) give
\(a_{s+1}\ge H_{\tau_s\cdot2}(2)=H_{\tau_s}(a_s)\). Next,
\(a_2=H_\omega(2)=5\) and \(a_3\ge H_\omega(5)=11\). For \(s\ge3\) we
have \(\omega^2<\tau_s\) and \(N(\omega^2)=2\le a_s\), so
\(a_{s+1}\ge H_{\tau_s}(a_s)\ge H_{\omega^2}(a_s)=2^{a_s+1}(a_s+1)-1\ge2^{a_s}\)
(Corollary A.11 again, and Lemma A.8(b) with \(F_2(x)=2^{x+1}(x+1)-1\)).
Hence \(a_s\ge2\uparrow\uparrow(s-1)\) for \(s\ge3\). Let
\(\beta<\tau_m\). For \(k\) so large that \(f(k)-1\ge\max(m,3)\) and
\(N(\beta)\le k+1\):
\[\Psi(k)\ge a_{f(k)}\ge H_{\tau_{f(k)-1}}(a_{f(k)-1})\ge H_{\tau_{f(k)-1}}(k+1)\ge H_\beta(k+1).\]
The third inequality uses
\(a_{f(k)-1}\ge2\uparrow\uparrow(f(k)-2)\ge k+1\) and Lemma A.6. The
last uses Corollary A.11 with \(\beta<\tau_m\le\tau_{f(k)-1}\).
\(\square\)

LEMMA G* is proved in Corollary 6.21, and the hypothesis of Proposition
6.2 (with \(f(k)=\lfloor k/2\rfloor\)) in Corollary 6.22. Either route
gives LEMMA G.

\subsubsection{6.2 Normal-form worms}\label{normal-form-worms}

Throughout, worms, blocks, \(\theta\), \(o\) and \(\mathrm{ord}\) are as
in §4.1. Every worm is uniquely \(W=A_0\,0\,A_1\,0\cdots0\,A_m\) with
zero-free (possibly empty) blocks \(A_i\);
\(o(W)=[A_0\neq\varnothing]\,\omega^{\theta(A_0)}+\omega^{\theta(A_1)}+\dots+\omega^{\theta(A_m)}\)
(left-to-right ordinal sum), and \(\theta(A)=o(A-1)\) for nonempty
zero-free \(A\), \(\theta(\varnothing)=0\). From Lemma 4.0 we use: (i)
\(o(W0)=o(W)+1\); (ii) \(o(A0Y)=o(A)+\mathrm{ord}(Y)\); (iv) for
zero-free nonempty \(A\), \(o(A)=\mathrm{ord}(A)=\omega^{\theta(A)}\)
with \(\theta(A)\ge1\). Recall
\(\mathrm{ord}(U)=\sum_{\text{blocks }B\text{ of }U}\omega^{\theta(B)}\),
all blocks counted. From Lemmas 4.1, 4.2 and 4.4 we use: appending a
letter strictly raises \(o\); lowering the last letter strictly lowers
\(o\); \(o(C_n(Y))<o(Y)\) for stripped \(Y\).

In an ordinal sum \(\omega^{e_1}+\dots+\omega^{e_s}\) a term
\(\omega^{e_i}\) is \textbf{absorbed} if \(e_i<e_l\) for some \(l>i\).
The non-absorbed terms, in order, form the Cantor normal form (CNF) of
the sum. (Proof: if some term is absorbed, let \(i\) be the largest
absorbed index. The terms after \(i\) are not absorbed, so their
exponents are non-increasing, and \(e_i<e_l\le e_{i+1}\) for the \(l>i\)
that absorbs \(i\). The standard identity \(\omega^a+\omega^b=\omega^b\)
for \(a<b\) removes term \(i\) without changing the sum. A term \(j<i\)
that was absorbed stays absorbed, because if \(i\) absorbed \(j\) then
so does \(l\). Repeat until no term is absorbed. The exponents are then
non-increasing, which is the CNF by (F1).)

\textbf{Norms.} For \(j\ge0\) and a worm \(X=(x_1,\dots,x_p)\) put
\(\nu_j(X):=\sum_{i=1}^p(x_i+1+j)\). So \(\nu_0=\mathrm{size}\), a zero
costs \(1+j\), and for zero-free \(X\)
\[\nu_j(X)=\nu_{j+1}(X-1).\tag{6.1}\]

\textbf{Definition 6.3 (normal form).} By recursion on the largest
letter, a worm \(W\) is in \textbf{normal form (NF)} if either \(W=0^r\)
for some \(r\ge0\), or
\[W=A_0\,0\,A_1\,0\cdots0\,A_q\,0^r\qquad(q,r\ge0)\] with
\(A_0,\dots,A_q\) nonempty and zero-free,
\(\theta(A_0)\ge\theta(A_1)\ge\dots\ge\theta(A_q)\), and every \(A_i-1\)
in NF.

So the blocks of an NF worm are nonempty, except for a final run of
empty blocks. They are non-increasing in \(\theta\), and the same holds
one level down inside every block. An NF worm begins with \(0\) only if
it is \(0^r\). For \(W\) as displayed,
\[o(W)=\omega^{\theta(A_0)}+\dots+\omega^{\theta(A_q)}+r,\qquad\theta(A_0)\ge\dots\ge\theta(A_q)\ge1,\tag{6.2}\]
and this \emph{is} the CNF of \(o(W)\): no term is absorbed.

\textbf{Lemma 6.4 (canonical worms).}

\begin{itemize}
\tightlist
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    For every \(\beta<\varepsilon_0\) there is exactly one NF worm
    \([\![\beta]\!]\) with \(o([\![\beta]\!])=\beta\). Explicitly,
    \([\![r]\!]=0^r\) for finite \(r\), and if
    \(\beta=\omega^{\beta_0}+\dots+\omega^{\beta_q}+r\) is in CNF with
    \(q\ge0\) and \(\beta_q\ge1\),
    \[[\![\beta]\!]=\big([\![\beta_0]\!]+1\big)\,0\,\big([\![\beta_1]\!]+1\big)\,0\cdots0\,\big([\![\beta_q]\!]+1\big)\,0^r .\]
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    Put \(m_j(\beta):=\nu_j([\![\beta]\!])\). Then \(m_j(r)=r(1+j)\) for
    finite \(r\), and for \(\beta\) as in (a) with \(q\ge0\)
    \[m_j(\beta)=\sum_{i=0}^{q}m_{j+1}(\beta_i)+(q+r)(1+j).\tag{6.3}\]
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    (\emph{Minimality}) For every worm \(W\) and every \(j\ge0\):
    \(\nu_j(W)\ge m_j(o(W))\).
  \end{enumerate}
\end{itemize}

\emph{Proof.} (a) \emph{Existence}, by recursion on \(\beta\). Each
\(\beta_i<\beta\), because \(\beta_i<\omega^{\beta_i}\le\beta\) below
\(\varepsilon_0\). Each \([\![\beta_i]\!]\) is nonempty
(\(\beta_i\ge1\)), so \([\![\beta_i]\!]+1\) is a nonempty zero-free
block with \(\theta([\![\beta_i]\!]+1)=o([\![\beta_i]\!])=\beta_i\), and
\(([\![\beta_i]\!]+1)-1=[\![\beta_i]\!]\) is NF. The \(\theta\)'s are
the non-increasing \(\beta_i\), so the displayed worm is NF, and by
(6.2) its \(o\) is \(\beta\). \emph{Uniqueness}, by induction on the
largest letter. If \(W\) is NF with \(o(W)=\beta\), then (6.2) is the
CNF of \(\beta\), so \(q\), \(r\) and \(\theta(A_i)=\beta_i\) are
determined by \(\beta\). Each \(A_i-1\) is NF with \(o(A_i-1)=\beta_i\)
and has a smaller largest letter, so \(A_i-1=[\![\beta_i]\!]\) by
induction, and \(W=[\![\beta]\!]\). If \(\beta=r\) is finite, \(W\) has
no nonempty block, because by (6.2) a nonempty block would contribute a
CNF term \(\omega^\theta\) with \(\theta\ge1\). So \(W=0^r=[\![r]\!]\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\item
  \([\![\beta]\!]\) consists of the blocks \([\![\beta_i]\!]+1\), with
  \(\nu_j([\![\beta_i]\!]+1)=\nu_{j+1}([\![\beta_i]\!])=m_{j+1}(\beta_i)\)
  by (6.1), and of \(q+r\) zeros, each costing \(1+j\).
\item
  Induction on the largest letter of \(W\), for all \(j\) at once. If
  \(W=0^m\) then \(o(W)=m\) and \(\nu_j(W)=m(1+j)=m_j(m)\). Otherwise
  write \(W=A_0\,0\cdots0\,A_m\) (\(m\) zeros, at least one nonempty
  block), so \(\nu_j(W)=\sum_i\nu_j(A_i)+m(1+j)\). For a nonempty block,
  (6.1) and the induction hypothesis for \(A_i-1\) (smaller largest
  letter) give
  \(\nu_j(A_i)=\nu_{j+1}(A_i-1)\ge m_{j+1}(o(A_i-1))=m_{j+1}(\theta(A_i))\).
  Let \(\beta:=o(W)\). It is the sum of the terms
  \(\omega^{\theta(A_i)}\) of the counted blocks (\(i\ge1\), and \(i=0\)
  if \(A_0\neq\varnothing\)). A nonempty block has \(\theta\ge1\) (Lemma
  4.0(iv)), and the last nonempty block is counted and its term is not
  absorbed, so \(\beta\ge\omega\). Write its CNF as
  \(\omega^{\beta_0}+\dots+\omega^{\beta_q}+r\) with \(q\ge0\) and
  \(\beta_q\ge1\). It consists of the non-absorbed terms. The terms
  \(\omega^{\beta_l}\) (\(\beta_l\ge1\)) are the terms of a set \(I\) of
  \(q+1\) nonempty counted blocks. The final \(r\) ones are the terms of
  the \(r\) blocks after the last nonempty block; these blocks are
  empty, have index \(\ge1\), and lie outside \(I\). If \(0\in I\), the
  other \(q+r\) of these \(q+1+r\) blocks have indices in
  \(\{1,\dots,m\}\); if \(0\notin I\), all \(q+1+r\) do. Either way
  \(m\ge q+r\). Dropping the blocks outside \(I\) (each has
  \(\nu_j\ge0\)),
  \(\nu_j(W)\ge\sum_{i\in I}m_{j+1}(\theta(A_i))+(q+r)(1+j)=m_j(\beta)\)
  by (6.3). \(\square\)
\end{enumerate}

\textbf{The worm norm.} For \(\beta<\varepsilon_0\) put
\[\|\beta\|:=m_0(\beta)=\mathrm{size}([\![\beta]\!])=\min\{\mathrm{size}(X):X\text{ a worm with }o(X)=\beta\}\]
(the minimum by Lemma 6.4(c)). For an NF worm \(X\), \(X=[\![o(X)]\!]\)
by uniqueness, so \(\mathrm{size}(X)=\|o(X)\|\). There are finitely many
ordinals of worm norm \(\le s\), since there are finitely many worms of
size \(\le s\).

\textbf{Lemma 6.5 (norm facts).}

\begin{itemize}
\tightlist
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    \(\|\beta+r\|=\|\beta\|+r\) for every \(\beta<\varepsilon_0\) and
    finite \(r\); in particular \(\|r\|=r\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    Let \(\rho\ge\omega\) have no finite part, and let \(\zeta\ge1\)
    have all CNF exponents \(\le\) the last exponent of \(\rho\) (so the
    CNF of \(\rho+\zeta\) is that of \(\rho\) followed by that of
    \(\zeta\)). Then \(\|\rho+\zeta\|=\|\rho\|+1+\|\zeta\|\) if
    \(\zeta\ge\omega\), and \(\|\rho+\zeta\|=\|\rho\|+\zeta\) if
    \(\zeta<\omega\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    \(\|\omega^\gamma\|=m_1(\gamma)\) for \(\gamma\ge1\), and
    \(m_1(k)=2k\) for finite \(k\); so \(\|\omega\|=2\),
    \(\|\omega^2\|=4\), \(\|\omega\cdot k\|=3k-1\) (\(k\ge1\)). For
    \(\rho\) as in (ii): \(\|\rho+\omega\cdot k\|=\|\rho\|+3k\), and
    \(\|\rho+\omega^2\|=\|\rho\|+5\) if the last exponent of \(\rho\) is
    \(\ge2\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    \([\![\tau_{k+1}]\!]=(k)\), so \(\|\tau_{k+1}\|=k+1\) (\(k\ge0\)).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{21}
  \tightlist
  \item
    For every limit \(\mu<\varepsilon_0\), every \(y\ge0\) and every
    \(j\ge0\): \(m_j(\mu[y])\le(y+1)\,m_j(\mu)\). In particular
    \(\|\lambda[y]\|\le(y+1)\|\lambda\|\) for every limit \(\lambda\).
  \end{enumerate}
\end{itemize}

\emph{Proof.} (i)--(iii) are read off from (6.3). For (i): if \(\beta\)
is finite, \(\|\beta+r\|=m_0(\beta+r)=\beta+r\); otherwise \(\beta+r\)
has the infinite CNF terms of \(\beta\) and \(r\) more finite units, and
each finite unit costs \(1\) in (6.3) at \(j=0\). For (ii), if \(\rho\)
has \(q_\rho+1\) terms and
\(\zeta=\omega^{\zeta_0}+\dots+\omega^{\zeta_p}+r'\) with \(p\ge0\),
(6.3) gives
\(\|\rho+\zeta\|=\sum m_1(\rho_i)+\sum m_1(\zeta_i)+(q_\rho+p+1+r')=\|\rho\|+1+\|\zeta\|\);
if \(\zeta=r'\) is finite,
\(\|\rho+r'\|=\sum m_1(\rho_i)+q_\rho+r'=\|\rho\|+r'\). For (iii),
\(\|\omega^\gamma\|=m_1(\gamma)\) is (6.3) with \(q=r=0\), and
\(m_1(k)=2k\), \(m_1(1)=2\), \(m_1(2)=4\); then
\(\|\omega\cdot k\|=2k+(k-1)\), and the two sums follow from (ii). For
(iv): \([\![\tau_1]\!]=[\![1]\!]=(0)\), and
\([\![\tau_{k+1}]\!]=[\![\omega^{\tau_k}]\!]=[\![\tau_k]\!]+1=(k-1)+1=(k)\)
by induction.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{21}
\tightlist
\item
  Induction on \(\mu\), for all \(j\) at once. Write
  \(\mu=\sigma+\omega^\eta\) (last CNF term, \(\eta\ge1\)), where
  \(\sigma\) has \(s\ge0\) terms, all with exponents \(\ge\eta\), and no
  finite part. By (6.3), \(m_j(\mu)=\Sigma+m_{j+1}(\eta)+s(1+j)\) with
  \(\Sigma:=\sum_{\text{terms }\omega^{\sigma_i}\text{ of }\sigma}m_{j+1}(\sigma_i)\).
\end{enumerate}

\begin{itemize}
\tightlist
\item
  \(\eta=\theta+1\) with \(\theta\ge1\):
  \(\mu[y]=\sigma+\omega^\theta\cdot(y+1)\) (Definition A.1). Its CNF is
  that of \(\sigma\) followed by \(y+1\) copies of \(\omega^\theta\),
  because \(\theta<\eta\) and every exponent of \(\sigma\) is
  \(\ge\eta\). So
  \(m_j(\mu[y])=\Sigma+(y+1)m_{j+1}(\theta)+(s+y)(1+j)\). Since
  \(\theta+1\) has the infinite terms of \(\theta\) and one more finite
  unit, \(m_{j+1}(\eta)=m_{j+1}(\theta)+(j+2)\). Hence
  \((y+1)m_j(\mu)\ge\Sigma+s(1+j)+(y+1)m_{j+1}(\theta)+(y+1)(j+2)\ge m_j(\mu[y])\),
  the last step because \((y+1)(j+2)\ge y(1+j)\).
\item
  \(\eta=1\): \(\mu[y]=\sigma+(y+1)\). If \(s\ge1\), (6.3) with
  \(q=s-1\) and \(r=y+1\) gives \(m_j(\mu[y])=\Sigma+(s+y)(1+j)\), while
  \(m_j(\mu)=\Sigma+(j+2)+s(1+j)\) (as \(m_{j+1}(1)=j+2\)). So
  \((y+1)m_j(\mu)\ge\Sigma+s(1+j)+(y+1)(j+2)\ge\Sigma+(s+y)(1+j)=m_j(\mu[y])\).
  If \(s=0\), then \(\mu=\omega\) and
  \(m_j(y+1)=(y+1)(1+j)\le(y+1)(j+2)=(y+1)m_j(\omega)\).
\item
  \(\eta\) a limit: \(\mu[y]=\sigma+\omega^{\eta[y]}\). Here
  \(1\le\eta[y]<\eta\): \(\eta[y]\) has a CNF term by Definition A.1,
  and \(\eta[y]<\eta\) by Lemma A.2(a). So the CNF of \(\mu[y]\) is that
  of \(\sigma\) followed by the single term \(\omega^{\eta[y]}\), with a
  positive exponent, and (6.3) applies. Since
  \(\eta<\omega^\eta\le\mu\), the induction hypothesis for \(\eta\) (at
  level \(j+1\)) gives
  \(m_j(\mu[y])=\Sigma+m_{j+1}(\eta[y])+s(1+j)\le\Sigma+(y+1)m_{j+1}(\eta)+s(1+j)\le(y+1)m_j(\mu)\).
  \(\square\)
\end{itemize}

\subsubsection{6.3 On normal forms, the ordinal order is
lexicographic}\label{on-normal-forms-the-ordinal-order-is-lexicographic}

For worms \(U\neq V\) write \(U<_{\rm lex}V\) if \(U\) is a proper
prefix of \(V\), or if \(u_k<v_k\) at the first index \(k\) with
\(u_k\neq v_k\). This is a total order on worms.

\textbf{Lemma 6.6.} Let \(V=W\,a\,U\) be an NF worm, where \(W,U\) are
worms and \(a\) is a letter. Then \(o(V)<o(W(a+1))\).

\emph{Proof.} Induction on the largest letter of \(V\). Write
\(W=W_{\rm pre}D\), where \(D\) is the longest zero-free suffix of \(W\)
(possibly empty) and \(W_{\rm pre}\) is empty or ends with \(0\). Put
\(\sigma:=0\) if \(W_{\rm pre}=\varnothing\), and \(\sigma:=o(W')\) if
\(W_{\rm pre}=W'0\).

\emph{Case \(a=0\).} If \(W=\varnothing\), then \(V=0U\) is NF and
begins with \(0\), so \(V=0^r\) and \(o(V)=r<\omega=o((1))\). Suppose
\(W\neq\varnothing\). By Lemma 4.0(ii),
\(o(V)=o(W0U)=o(W)+\mathrm{ord}(U)\). If \(D\neq\varnothing\): \(D\) is
the last block of \(W\), so \(o(W)=\sigma+\omega^{\theta(D)}\) (Lemma
4.0(ii),(iv)). The blocks of \(U\) are the blocks of \(V\) after \(D\),
so by NF each of them has \(\theta\le\theta(D)\), and
\(\mathrm{ord}(U)\le\omega^{\theta(D)}\cdot\ell\), where \(\ell\) is the
number of blocks of \(U\). Hence
\(o(V)\le\sigma+\omega^{\theta(D)}(\ell+1)<\sigma+\omega^{\theta(D)+1}=\sigma+\omega^{\theta(D1)}=o(W1)\),
using \(\theta(D1)=o((D-1)0)=\theta(D)+1\) (Lemma 4.0(i)). If
\(D=\varnothing\), then \(W=W'0\) ends with an empty block. By NF all
later blocks are empty, so \(U=0^s\), \(V=W'0^{s+2}\) and
\(o(V)=o(W')+s+2<o(W')+\omega=o(W'0\,1)=o(W1)\).

\emph{Case \(a\ge1\).} Write \(U=E\,U_{\rm post}\), where \(E\) is the
longest zero-free prefix of \(U\) and \(U_{\rm post}\) is empty or
equals \(0U'\). Then \(DaE\) is a block of \(V\), and
\(V=W_{\rm pre}\,(DaE)\,U_{\rm post}\). By Lemma 4.0(ii),(iv),
\[o(V)=\sigma+\omega^{\theta(DaE)}+\mathrm{ord}(U')\quad(\text{or }\sigma+\omega^{\theta(DaE)}\text{ if }U_{\rm post}=\varnothing),\qquad
o(W(a+1))=\sigma+\omega^{\theta(D(a+1))}.\] The blocks of \(U'\) are the
blocks of \(V\) after \(DaE\), so by NF
\(\mathrm{ord}(U')<\omega^{\theta(DaE)+1}\), and
\(o(V)<\sigma+\omega^{\theta(DaE)+1}\). So it suffices that
\(\theta(DaE)<\theta(D(a+1))\), i.e.
\[o\big((D-1)(a-1)(E-1)\big)<o\big((D-1)\,a\big).\] The worm
\((DaE)-1=(D-1)(a-1)(E-1)\) is NF, since \(DaE\) is a block of the NF
worm \(V\), and it has a smaller largest letter than \(V\). The
displayed inequality is the lemma for this worm, with \(D-1\), \(a-1\),
\(E-1\) in the roles of \(W\), \(a\), \(U\). It holds by the induction
hypothesis. The base of the induction (all letters \(0\)) is contained
in the case \(a=0\). \(\square\)

\textbf{Lemma 6.7 (lexicographic order).} For NF worms \(U\neq V\):
\(U<_{\rm lex}V\) if and only if \(o(U)<o(V)\).

\emph{Proof.} Let \(U<_{\rm lex}V\). If \(U\) is a proper prefix of
\(V\), then \(o(U)<o(V)\) by Lemma 4.1 (appending strictly raises
\(o\)). Otherwise \(U=W\,a\,U'\) and \(V=W\,b\,V'\) with \(a<b\). Then
\[o(U)<o(W(a+1))\le o(Wb)\le o(WbV')=o(V),\] by Lemma 6.6, by Lemma 4.2
(\(o(Wv)\) is increasing in the last letter \(v\)), and by Lemma 4.1.
Conversely, if \(o(U)<o(V)\), then \(U\neq V\) and not \(V<_{\rm lex}U\)
(which would give \(o(V)<o(U)\)), so \(U<_{\rm lex}V\) because the
lexicographic order is total. \(\square\)

\subsubsection{6.4 Closure properties, and cofinality of the
candidates}\label{closure-properties-and-cofinality-of-the-candidates}

Recall (§2.1, Lemma 3.1(e)) that for stripped \(Y=(y_1,\dots,y_p)\) with
last letter \(c\), \(r=r(Y)\), \(B=B(Y)\), the worm \(Y[k]\) (\(k\ge0\))
is \(Y^-\) followed by \(k\) copies of \(B\). So \(Y[0]=Y^-\), and
\(Y[k]=C_{kW(Y)-1}(Y)\) for \(k\ge1\). A \textbf{truncation} of a worm
\(U=(u_1,\dots,u_p)\) is a worm \((u_1,\dots,u_{i-1},v)\) with
\(1\le i\le p\) and \(0\le v\le u_i\), or \(\varnothing\).

\textbf{Lemma 6.8 (truncations).} Every prefix of an NF worm is NF. If
\(U\) is NF with last letter \(c\ge1\), then \(U^-\) is NF. Hence every
truncation of an NF worm is NF.

\emph{Proof.} Induction on the largest letter. Let \(U\) be NF and \(P\)
a prefix of \(U\). If \(P\) ends with \(0\) (or \(P=\varnothing\)), then
the blocks of \(P\) are complete nonempty blocks of \(U\) followed by
empty blocks, so \(P\) is NF. Otherwise
\(P=A_0\,0\cdots0\,A_{k-1}\,0\,A'\), where \(A'\) is a nonempty prefix
of the block \(A_k\) of \(U\), and \(A_0,\dots,A_{k-1}\) are nonempty
because they precede the nonempty block \(A_k\). Here \(A'-1\) is a
prefix of the NF worm \(A_k-1\), so it is NF by induction, and
\(\theta(A')=o(A'-1)\le o(A_k-1)=\theta(A_k)\le\theta(A_{k-1})\) by
Lemma 4.1. So \(P\) is NF.

Now let \(U\) be NF with last letter \(c\ge1\). Then \(U\) has no
trailing zeros, and its last block is \(A_q=A'c\). If \(c\ge2\), then
\(A_q^--1=(A_q-1)^-\) is NF by induction (its last letter is
\(c-1\ge1\)), and \(\theta(A_q^-)<\theta(A_q)\) by Lemma 4.2, so \(U^-\)
is NF. If \(c=1\), then \(U^-=A_0\,0\cdots0\,A_{q-1}\,0\,A'\,0\). If
\(A'\neq\varnothing\), its blocks are those of \(U\) with \(A_q\)
replaced by \(A'\), followed by one empty block. Here \(A'-1\) is a
prefix of \(A_q-1=(A'-1)0\), hence NF, and \(\theta(A')<\theta(A_q)\).
If \(A'=\varnothing\), the last two blocks of \(U^-\) are empty. In both
cases \(U^-\) is NF. A truncation \((u_1,\dots,u_{i-1},v)\) is obtained
from the prefix \((u_1,\dots,u_i)\) by lowering the last letter
\(u_i-v\) times. \(\square\)

\textbf{Lemma 6.9 (expansions, candidates, runs).}

\begin{itemize}
\tightlist
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    If \(Y\) is NF and stripped, then \(Y[k]\) is NF for every
    \(k\ge0\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    If \(Y\) is NF and stripped, then every candidate \(C_n(Y)\) is NF.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    If \(X\) is NF, then every list \([1,0]+X'\) of the run of \(R\)
    from \([1,0]+X\), up to and including the first all-zero list, has
    \(X'\) NF.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    Every list of the run of \(R\) from \(S_0=[1,0]\), before and after
    every beep, is \([1,0]+X\) with \(X\) NF. Also, for all \(k\ge1\)
    and \(z\ge0\), the worm of \(\langle(k),z\rangle\) is
    \((k)0^z=[\![\tau_{k+1}+z]\!]\), which is NF. So every battle, and
    every run from a list \(\langle(k),z\rangle\), passes through NF
    worms only.
  \end{enumerate}
\end{itemize}

\emph{Proof.} (a) Induction on the largest letter of \(Y\). Write
\(Y=Y_0\,0\,(Dc)\) or \(Y=Dc\), where \(Dc\) is the last block of \(Y\)
(zero-free and nonempty, with last letter \(c\ge1\); \(D\) possibly
empty). Since \(Y\) is NF, the blocks of \(Y_0\) are nonempty (they
precede the nonempty block \(Dc\)), their \(\theta\)'s are
non-increasing and \(\ge\theta(Dc)\), and each of them minus \(1\) is
NF, as is \((Dc)-1\). By Lemma 3.2 (with \(A=Y_0\)), \(B(Y)=B(Dc)\) and
\(Y^-=Y_0\,0\,(Dc)^-\), so \(Y[k]=Y^-B(Y)^k=Y_0\,0\,(Dc)[k]\) (resp.
\(Y[k]=(Dc)[k]\)), where \((Dc)[k]\) is the expansion of the stripped
worm \(Dc\). So it suffices to check that the blocks contributed by
\((Dc)[k]\) fit behind those of \(Y_0\).

\emph{Case \(c=1\).} Every letter of \(D\) is \(\ge1=c\), so
\(r(D1)=0\), \(B(D1)=D0=(D1)^-\) and \((D1)[k]=(D0)^{k+1}\). If
\(D\neq\varnothing\), the blocks of \(Y[k]\) are those of \(Y_0\), then
\(k+1\) copies of \(D\), then one empty block. Here
\(\theta(D)<\theta(D)+1=\theta(D1)\) (Lemma 4.0(i)), which is \(\le\)
the \(\theta\) of the last block of \(Y_0\) if \(Y_0\) is present. Also
\(D-1\) is NF as a prefix of the NF worm \((D1)-1=(D-1)0\) (Lemma 6.8).
If \(D=\varnothing\), then \(Y[k]=Y_0\,0\,0^{k+1}\) (resp. \(0^{k+1}\)):
the blocks of \(Y_0\) followed by empty blocks. Either way \(Y[k]\) is
NF.

\emph{Case \(c\ge2\).} By Lemma 3.4 applied to the zero-free worm
\(Dc\), \((Dc)-1\) is stripped, \(r((Dc)-1)=r(Dc)\) and
\(B((Dc)-1)=B(Dc)-1\); also \((Dc)^--1=((Dc)-1)^-\). Every letter of
\(B(Dc)\) is \(\ge1\) (a letter of \(D\) or \(c-1\)), so \((Dc)[k]\) is
zero-free and nonempty, and
\((Dc)[k]-1=((Dc)-1)^-\,(B(Dc)-1)^k=((Dc)-1)[k]\). The worm \((Dc)-1\)
is NF and stripped, and has a smaller largest letter than \(Y\), so
\(((Dc)-1)[k]\) is NF by the induction hypothesis. Moreover
\(\theta((Dc)[k])=o(((Dc)-1)[k])<o((Dc)-1)=\theta(Dc)\), by Lemma 4.2
for \(k=0\), and by Lemmas 3.1(e) and 4.4 for \(k\ge1\) (then
\(((Dc)-1)[k]\) is a candidate of \((Dc)-1\)). So \(Y[k]\) consists of
the blocks of \(Y_0\) followed by the single block \((Dc)[k]\), whose
\(\theta\) is below \(\theta(Dc)\) and whose decrement is NF. Hence
\(Y[k]\) is NF.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  By §2.1, \(C_n(Y)=(e_1,\dots,e_i,v)\) with \(i\ge p=|Y|\) and
  \(v\le e_{i+1}\), where \(e=e(Y)=Y^-BBB\cdots\). For \(k\) with
  \(|Y[k]|\ge i+1\), the worm \((e_1,\dots,e_{i+1})\) is a prefix of
  \(Y[k]\), and \(C_n(Y)\) is obtained from it by lowering the last
  letter to \(v\). So \(C_n(Y)\) is a truncation of the NF worm
  \(Y[k]\), hence NF by Lemma 6.8.
\end{enumerate}

\emph{(c) Runs.} Let \([1,0]+X'\) be a list of the run with \(X'\) NF
and not all zero. Then \(X'=Y'0^{z}\) with \(Y'\) stripped, and by §2.1
the next list is \([1,0]+C_{2z+1}(Y')\), without a beep. Here \(Y'\) is
NF as a prefix of \(X'\) (Lemma 6.8), so \(C_{2z+1}(Y')\) is NF by (b).
Induction along the run gives (c).

\emph{(d)} \(S_0=[1,0]+\varnothing\), and \(\varnothing=0^0\) is NF. Let
\(S_j=[1,0]+X\) with \(X\) NF. If \(X=0^m\), step \(j\) beeps and
\(S_{j+1}=[1,0,m+1]=[1,0]+(m+1)\) (§2.1). The one-letter worm \((m+1)\)
is \([\![\tau_{m+2}]\!]\) (Lemma 6.5(iv)), hence NF. If \(X\) is not all
zero, \(S_{j+1}\) is NF by the argument of (c). Induction on \(j\) gives
the first claim. For the second: the CNF of \(\tau_{k+1}+z\) is
\(\omega^{\tau_k}+z\) with \(\tau_k\ge1\), so Lemma 6.4(a) and
\([\![\tau_k]\!]=(k-1)\) (Lemma 6.5(iv)) give
\([\![\tau_{k+1}+z]\!]=\big((k-1)+1\big)\,0^z=(k)0^z\). The last claim
follows from (c). \(\square\)

\textbf{Lemma 6.10 (cofinality).} For every stripped worm \(Y\) and
every ordinal \(\gamma<o(Y)\) there is \(k\) with \(o(Y[k])>\gamma\).
Also \(o(Y[k])<o(Y)\) for all \(k\) (Lemmas 4.2, 3.1(e), 4.4). So
\(\sup_k o(Y[k])=o(Y)\).

\emph{Proof.} Induction on the largest letter. Let \(A\) be the last
block of \(Y\). If \(Y=Y_0\,0\,A\), then by Lemma 3.2
\(Y[k]=Y_0\,0\,A[k]\), and by Lemma 4.0(ii)
\(o(Y[k])=o(Y_0)+\mathrm{ord}(A[k])\) and
\(o(Y)=o(Y_0)+\mathrm{ord}(A)\). If \(Y=A=(1)\), then \(Y[k]=0^{k+1}\)
and \(o(Y[k])=k+1\), which is cofinal in \(o(Y)=\omega\). If
\(Y=A\neq(1)\), then \(o(Y[k])=\mathrm{ord}(A[k])\) and
\(o(Y)=\mathrm{ord}(A)\) by Lemma 4.0(iii), since both worms begin with
a nonzero letter. (If \(|A|\ge2\), \(A[k]\) begins with the first letter
of \(A\). If \(A=(c)\) with \(c\ge2\), then \(r(A)=0\), \(B(A)=(c-1)\)
and \(A[k]=(c-1)^{k+1}\).) Given \(\gamma<o(Y)\): if \(\gamma<o(Y_0)\),
then already \(o(Y[0])>\gamma\). Otherwise \(\gamma=o(Y_0)+\gamma''\)
with \(\gamma''<\mathrm{ord}(A)\) (resp. \(\gamma''=\gamma\)), and it
suffices to find \(k\) with \(\mathrm{ord}(A[k])>\gamma''\).

\emph{Case \(A=D1\).} \(A[k]=(D0)^{k+1}\), so
\(\mathrm{ord}(A[k])=\omega^{\theta(D)}\cdot(k+1)+1\). This is \(k+2\)
if \(D=\varnothing\). Also \(\mathrm{ord}(A)=\omega^{\theta(D)+1}\).
Every \(\gamma''<\omega^{\theta(D)+1}\) is
\(<\omega^{\theta(D)}\cdot(k+1)\) for some \(k\).

\emph{Case \(A=Dc\), \(c\ge2\).} By Lemma 3.4, as in the proof of Lemma
6.9(a), \(A[k]\) is zero-free and nonempty with \(A[k]-1=(A-1)[k]\), so
\(\mathrm{ord}(A[k])=\omega^{o((A-1)[k])}\), and
\(\mathrm{ord}(A)=\omega^{\theta(A)}\) with \(\theta(A)=o(A-1)\). Since
\(A-1\) is stripped, its last CNF term has a positive exponent, so
\(\theta(A)\) is a limit. Let \(\gamma''<\omega^{\theta(A)}\) have
leading exponent \(g\) (or \(\gamma''=0\)). Then \(g<\theta(A)\), so
\(g+1<\theta(A)\). By the induction hypothesis for \(A-1\) (smaller
largest letter) there is \(k\) with \(o((A-1)[k])>g+1\), and then
\(\mathrm{ord}(A[k])\ge\omega^{g+1}>\gamma''\). \(\square\)

\subsubsection{6.5 The greedy property of the
candidates}\label{the-greedy-property-of-the-candidates}

\textbf{Lemma 6.11 (the expansion is the largest normal continuation).}
Let \(Y\) be NF and stripped, \(B=B(Y)\), and let \(Z\) be a worm such
that \(Y^-Z\) is NF. Then \(Z\le_{\rm lex}B^\infty\). That is, either
\(Z\) is a prefix of the infinite word \(B^\infty=BBB\cdots\), or at the
first index \(l\) with \(z_l\neq(B^\infty)_l\) we have
\(z_l<(B^\infty)_l\).

\emph{Proof.} Suppose not. Then there is \(i\le|Z|\) with
\(z_l=(B^\infty)_l\) for \(l<i\) and \(z_i>(B^\infty)_i\). Put
\(V:=Y^-z_1\cdots z_i\), a prefix of the NF worm \(Y^-Z\), hence NF
(Lemma 6.8). For every \(k\) with \(k|B|\ge i\), the NF worm
\(Y[k]=Y^-B^k\) (Lemma 6.9(a)) agrees with \(V\) before position
\(|Y^-|+i\) and has the smaller letter \((B^\infty)_i\) there. So
\(Y[k]<_{\rm lex}V\), and \(o(Y[k])<o(V)\) by Lemma 6.7. Also
\(V<_{\rm lex}Y\), since \(V\) agrees with \(Y\) on the first \(p-1\)
positions and has \(c-1<c\) at position \(p=|Y|\). So \(o(V)<o(Y)\).
Thus \(o(V)<o(Y)\) bounds \(o(Y[k])\) for all large \(k\), and since
\(o(Y[k])\) increases with \(k\), for all \(k\). This contradicts Lemma
6.10. \(\square\)

\textbf{Proposition 6.12 (the candidates are size-greedy).} Let \(Y\) be
NF and stripped, and \(n\ge0\). If \(X\) is any worm with \(o(X)<o(Y)\)
and \(\mathrm{size}(X)\le\mathrm{size}(C_n(Y))=\mathrm{size}(Y)+n\),
then \(o(X)\le o(C_n(Y))\). Equivalently,
\[o(C_n(Y))=\max\{\beta<o(Y):\|\beta\|\le\mathrm{size}(Y)+n\}.\]

\emph{Proof.} Replacing \(X\) by \([\![o(X)]\!]\) does not change
\(o(X)\) and does not increase the size (Lemma 6.4(c)), so we may assume
\(X\) is NF. Put \(C:=C_n(Y)\), which is NF (Lemma 6.9(b)). By Lemma
6.7, \(X<_{\rm lex}Y\), and it suffices to show \(X\le_{\rm lex}C\). Let
\(p=|Y|\) and \(c=y_p\).

\begin{itemize}
\tightlist
\item
  If \(X\) is a proper prefix of \(Y\), then \(|X|\le p-1\). So \(X\) is
  a prefix of \(Y^-\), hence a proper prefix of \(C\) (Lemma 3.1(a):
  \(C\) extends \(Y^-\) and \(|C|\ge p+1\)). Then \(X<_{\rm lex}C\).
\item
  If \(X\) first differs from \(Y\) at a position \(k<p\), or at \(k=p\)
  with \(x_p<c-1\), then \(X<_{\rm lex}Y^-\). Since \(C\) extends
  \(Y^-\), \(X<_{\rm lex}C\).
\item
  Otherwise \(X\) agrees with \(Y^-\) on positions \(1,\dots,p\), so
  \(X=Y^-Z\) for a worm \(Z\). By Lemma 6.11,
  \(Z\le_{\rm lex}B^\infty\). Moreover
  \(\mathrm{size}(Z)=\mathrm{size}(X)-\mathrm{size}(Y^-)\le n+1\). Write
  \(b=B^\infty\) and \(C=Y^-T\). By §2.1, \(T=(b_1,\dots,b_i,v)\) with
  \(v\le b_{i+1}\) and \(\mathrm{size}(T)=n+1\). We show
  \(Z\le_{\rm lex}T\).

  \begin{itemize}
  \tightlist
  \item
    If \(Z\) is a prefix of \(b\) with \(|Z|\le i\), then \(Z\) is a
    prefix of \(T\).
  \item
    If \(Z\) agrees with \(b\) on the positions \(1,\dots,i+1\), then
    \(\mathrm{size}(Z)\ge\mathrm{size}(b_1,\dots,b_{i+1})=\mathrm{size}(T)+b_{i+1}-v\ge\mathrm{size}(T)\).
    With \(\mathrm{size}(Z)\le\mathrm{size}(T)\) this forces
    \(v=b_{i+1}\) and \(Z=(b_1,\dots,b_{i+1})=T\).
  \item
    Otherwise \(Z\) first differs from \(b\) at some \(l\le i+1\) with
    \(z_l<b_l\). If \(l\le i\), then \(Z<_{\rm lex}T\). If \(l=i+1\),
    then
    \(\mathrm{size}(b_1,\dots,b_i)+z_{i+1}+1\le\mathrm{size}(Z)\le\mathrm{size}(T)=\mathrm{size}(b_1,\dots,b_i)+v+1\),
    so \(z_{i+1}\le v\). Either \(z_{i+1}<v\) and \(Z<_{\rm lex}T\), or
    \(z_{i+1}=v\) and \(Z\) extends \(T\) with
    \(\mathrm{size}(Z)\le\mathrm{size}(T)\), so \(Z=T\).
  \end{itemize}

  Hence \(X=Y^-Z\le_{\rm lex}Y^-T=C\).
\end{itemize}

For the displayed form: \(C\) itself is admissible (\(o(C)<o(Y)\) by
Lemma 4.4, and \(\|o(C)\|\le\mathrm{size}(C)\)). An ordinal
\(\beta<o(Y)\) with \(\|\beta\|\le\mathrm{size}(Y)+n\) is \(o(X)\) for
\(X=[\![\beta]\!]\). \(\square\)

\emph{Remark.} Lemmas 6.7 and 6.11 describe the candidate list
combinatorially. On NF worms, \(C_0(Y),C_1(Y),\dots\) are the
lexicographically largest NF worms below \(Y\) of sizes
\(\mathrm{size}(Y),\mathrm{size}(Y)+1,\dots\). They are the size
truncations of the ``largest normal continuation'' \(Y^-BBB\cdots\) of
\(Y^-\).

\subsubsection{6.6 Battles are optimal budgeted
descents}\label{battles-are-optimal-budgeted-descents}

\textbf{Definition 6.13 (plays).} Let \(\alpha<\varepsilon_0\) and
\(t\in\mathbb N\) with \(\|\alpha\|\le t\). A \textbf{play from
\((\alpha,t)\)} is a finite sequence of ordinals
\[\alpha=\delta_0>\delta_1>\dots>\delta_L=0\qquad\text{with}\qquad\|\delta_i\|\le t+i\ \ (0\le i\le L).\]
Think of \(t+i\) as the time at which \(\delta_i\) is reached. The play
ends at time \(t+L\). Let \(E(\alpha,t)\) be the largest end time of a
play from \((\alpha,t)\). Plays exist: for example
\(\alpha=\delta_0>\delta_1=0\) if \(\alpha>0\), and \((\delta_0)=(0)\)
if \(\alpha=0\). The plays from \((\alpha,t)\) form a tree under
extension. It is finitely branching, since \(\delta_i\) is one of the
finitely many ordinals of worm norm \(\le t+i\), and it has no infinite
branch, since a strictly decreasing sequence of ordinals is finite. So
by König's lemma there are finitely many plays, and \(E(\alpha,t)\) is
well defined. For a real number \(s\ge\|\alpha\|\) we put
\(E(\alpha,s):=E(\alpha,\lfloor s\rfloor)\); this is defined, since
\(\|\alpha\|\) is an integer.

\textbf{Theorem 6.14 (no play outlasts the battle).} Let \(Y\) be NF and
either empty or stripped, let \(z\ge0\), and put
\(S:=\mathrm{size}(Y)+z\) (so \(\|o(Y)+z\|=S\), since \(Y0^z\) is NF).
Then every play from \((o(Y)+z,\,S)\) ends at a time \(\le2\Phi_Y(z)\),
and some play ends exactly at \(2\Phi_Y(z)\). That is,
\[E\big(o(Y)+z,\ \mathrm{size}(Y)+z\big)=2\,\Phi_Y(z).\]

\emph{Proof.} \emph{The run.} Let \([1,0]+W_0,\dots,[1,0]+W_T\) be the
run from \(\langle Y,z\rangle\) up to its first all-zero list (finite by
Theorem 1). So \(W_0=Y0^z\), \(W_T=0^m\) with \(m=\Phi_Y(z)\)
(Definition 4.5), and \(W_i\) is not all zero for \(i<T\). (If
\(Y=\varnothing\), then \(T=0\) and \(m=z\).) For \(i<T\) write
\(W_i=Y_i0^{z_i}\) with \(Y_i\) stripped. Then
\(W_{i+1}=C_{2z_i+1}(Y_i)\) (§2.1). By Lemma 6.9(c) every \(W_i\) is NF,
and so is every \(Y_i\), as a prefix of \(W_i\) (Lemma 6.8).

\emph{Times.} Put \(S_i:=\mathrm{size}(W_i)\). Then \(S_0=S\),
\(S_T=m\), and for \(i<T\), by Lemma 3.1(c),
\(S_{i+1}=\mathrm{size}(Y_i)+2z_i+1=(S_i-z_i)+2z_i+1=S_i+z_i+1\). So the
intervals \(I_i:=[S_i,S_i+z_i]=[S_i,S_{i+1}-1]\) (\(i<T\)) are
consecutive and partition the integer interval \([S,m-1]\).

\emph{The virtual descent.} For \(\tau\in I_i\) put
\(\rho_\tau:=o(Y_i)+(S_i+z_i-\tau)\), and for \(\tau\in[m,2m]\) put
\(\rho_\tau:=2m-\tau\). Then \(\rho_{S_i}=o(Y_i)+z_i=o(W_i)\) for
\(i<T\) (Lemma 4.0(i)), and \(\rho_m=m=o(0^m)=o(W_T)\).

\emph{Norms.} \(\|\rho_\tau\|\le\tau\) for every \(\tau\in[S,2m]\). For
\(\tau=S_i+j\in I_i\) (\(0\le j\le z_i\)): \(Y_i\) is NF, so
\(\|o(Y_i)\|=\mathrm{size}(Y_i)=S_i-z_i\), and Lemma 6.5(i) gives
\(\|\rho_\tau\|=S_i-z_i+(z_i-j)=S_i-j\le\tau\). For \(\tau\in[m,2m]\):
\(\|2m-\tau\|=2m-\tau\le m\le\tau\).

\emph{The greedy identity.} For every \(\tau\in[S,2m)\):
\[\rho_{\tau+1}=\max\{\beta<\rho_\tau:\ \|\beta\|\le\tau+1\}.\tag{6.4}\]
There are three cases. (i) \(\tau\in I_i\) with \(\tau<S_i+z_i\), or
\(\tau\in[m,2m)\). Then \(\tau+1\) lies in the same interval and
\(\rho_\tau=\rho_{\tau+1}+1\). The ordinals below \(\rho_\tau\) are
those \(\le\rho_{\tau+1}\), and \(\|\rho_{\tau+1}\|\le\tau+1\) by
\emph{Norms}. So the maximum is \(\rho_{\tau+1}\). (ii) \(\tau=S_i+z_i\)
for some \(i<T\). Then \(\rho_\tau=o(Y_i)\) and \(\tau+1=S_{i+1}\), so
\(\rho_{\tau+1}=o(W_{i+1})=o(C_{2z_i+1}(Y_i))\) (for \(i+1=T\) as well,
since \(\rho_m=o(W_T)\)). Since \(Y_i\) is NF and stripped, Proposition
6.12 with \(n=2z_i+1\) says that this is the maximum of
\(\{\beta<o(Y_i):\|\beta\|\le\mathrm{size}(Y_i)+2z_i+1\}\), and
\(\mathrm{size}(Y_i)+2z_i+1=S_i+z_i+1=\tau+1\). These cases cover
\([S,2m)\). In particular \(\rho\) is strictly decreasing on \([S,2m]\),
and \(\rho_{2m}=0\).

\emph{Domination.} Let \(\delta_0>\dots>\delta_L=0\) be a play from
\((o(Y)+z,S)\), and put \(\delta'_\tau:=\delta_{\tau-S}\) for
\(S\le\tau\le S+L\). So \(\|\delta'_\tau\|\le\tau\), and
\(\delta'_S=o(Y)+z=\rho_S\). We show \(\delta'_\tau\le\rho_\tau\) for
\(S\le\tau\le\min(S+L,2m)\), by induction on \(\tau\). If
\(\delta'_\tau\le\rho_\tau\) and \(\tau<\min(S+L,2m)\), then
\(\delta'_{\tau+1}<\delta'_\tau\le\rho_\tau\) and
\(\|\delta'_{\tau+1}\|\le\tau+1\), so
\(\delta'_{\tau+1}\le\rho_{\tau+1}\) by (6.4). Now suppose \(S+L>2m\).
Then \(\delta'_{2m}\le\rho_{2m}=0\), but
\(\delta'_{2m}>\delta'_{S+L}=0\) because the play is strictly decreasing
and \(2m<S+L\). This is a contradiction. So every play ends at a time
\(S+L\le2m\).

\emph{Attainment.} The sequence \((\rho_S,\rho_{S+1},\dots,\rho_{2m})\)
is a play from \((o(Y)+z,S)\): it starts at \(\rho_S=o(Y)+z\), it is
strictly decreasing with last term \(\rho_{2m}=0\), and its \(i\)-th
term \(\rho_{S+i}\) has norm \(\le S+i\) by \emph{Norms}. It ends at
time \(2m\). Hence \(E(o(Y)+z,S)=2m=2\Phi_Y(z)\). \(\square\)

So a battle is the longest strictly decreasing sequence of ordinals that
starts at \(o(Y)+z\) at time \(\mathrm{size}(Y)+z\) and whose term at
time \(\tau\) has a worm of size \(\le\tau\). The battle realizes it
greedily: by (6.4), its next ordinal is always the largest one allowed.

\emph{Remark (all NF worms).} The identity holds for every NF worm \(X\)
and every \(z\ge0\):
\[\Phi_X(z)=\tfrac12\,E\big(o(X)+z,\ \mathrm{size}(X)+z\big).\] Indeed,
write \(X=Y0^j\) with \(Y\) empty or stripped. Then \(Y\) is NF (Lemma
6.8), \(\Phi_X(z)=\Phi_Y(z+j)\) (Corollary 4.6), \(o(X)+z=o(Y)+(z+j)\)
(Lemma 4.0(i)) and \(\mathrm{size}(X)+z=\mathrm{size}(Y)+(z+j)\), so
Theorem 6.14 for \((Y,z+j)\) applies.

Two consequences of Theorem 6.14:

\textbf{Corollary 6.15.} For all \(k\ge1\) and \(z\ge0\):
\(\Phi_{(k)}(z)=\tfrac12E(\tau_{k+1}+z,\,k+1+z)\).

\emph{Proof.} Theorem 6.14 with \(Y=(k)=[\![\tau_{k+1}]\!]\) (Lemma
6.5(iv)). \(\square\)

\textbf{Corollary 6.16 (monotonicity of battles).} Let \(X,X'\) be NF
worms, each empty or stripped, and \(z,z'\ge0\). If
\(o(X)+z\le o(X')+z'\) and
\(\mathrm{size}(X)+z\le\mathrm{size}(X')+z'\), then
\(\Phi_X(z)\le\Phi_{X'}(z')\).

\emph{Proof.} Let \(\alpha=o(X)+z\), \(S=\mathrm{size}(X)+z\),
\(\alpha'=o(X')+z'\), \(S'=\mathrm{size}(X')+z'\), and let
\(\rho_S,\dots,\rho_{2\Phi_X(z)}\) be the play of Theorem 6.14 for
\(X\). If \(\alpha=\alpha'\), then \((\rho_S,\rho_{S+1},\dots)\) is also
a play from \((\alpha',S')\), because \(\|\rho_{S+i}\|\le S+i\le S'+i\).
Its end time is \(S'+2\Phi_X(z)-S\ge2\Phi_X(z)\). If \(\alpha<\alpha'\),
then \((\alpha',\rho_S,\rho_{S+1},\dots)\) is a play from
\((\alpha',S')\), because \(\|\rho_{S+i}\|\le S+i\le S'+1+i\), and it
ends at time \(\ge2\Phi_X(z)+1\). In both cases Theorem 6.14 for \(X'\)
gives \(2\Phi_{X'}(z')\ge2\Phi_X(z)\). \(\square\)

Corollary 6.16 compares the battles of different worms: on NF worms,
\(\Phi\) depends only on the ordinal and the total size, monotonically.
It is not used below, since the lower bounds go through plays directly.

\subsubsection{6.7 Building plays}\label{building-plays}

\textbf{Lemma 6.17 (moves).} Let \(\|\alpha\|\le t\).

\begin{itemize}
\tightlist
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    \emph{(Move.)} If \(\beta<\alpha\) and \(\|\beta\|\le t+1\), then
    \(E(\alpha,t)\ge E(\beta,t+1)\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \emph{(More time.)} If \(t\le t'\), then
    \(E(\alpha,t)\le E(\alpha,t')\). This also holds for real
    \(t\le t'\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    \emph{(Tail.)} \(E(\gamma+K,t)\ge E(\gamma,t+K)\) for all \(\gamma\)
    and finite \(K\) with \(\|\gamma+K\|\le t\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    \emph{(Finite.)} \(E(m,t)\ge t+m\) for finite \(m\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{4}
  \tightlist
  \item
    \emph{(Sum.)} Let \(\rho\ge\omega\) have no finite part, let
    \(\zeta\ge\omega\) have all exponents \(\le\) the last exponent of
    \(\rho\), and let \(\|\rho+\zeta\|\le t\). Then
    \[E(\rho+\zeta,t)\ \ge\ E\big(\rho,\ E(\zeta,\,t-\|\rho\|-1)+\|\rho\|+1\big).\]
  \end{enumerate}
\end{itemize}

\emph{Proof.} (a) Put \(\alpha\) (at time \(t\)) in front of a play from
\((\beta,t+1)\) that ends at time \(E(\beta,t+1)\). (b) A play from
\((\alpha,t)\) is a play from \((\alpha,t')\), and it ends \(t'-t\)
later. For real times, use that \(\lfloor\cdot\rfloor\) is monotone. (c)
The sequence \(\gamma+K,\gamma+K-1,\dots,\gamma\), with \(\gamma+K-i\)
at time \(t+i\), has norms \(\|\gamma+K-i\|=\|\gamma+K\|-i\le t+i\)
(Lemma 6.5(i)). Its last term \(\gamma\) is reached at time \(t+K\);
continue with a play from \((\gamma,t+K)\) that ends at time
\(E(\gamma,t+K)\). (d) Walk down \(m,m-1,\dots,0\), with \(m-i\) at time
\(t+i\): the norms are \(m-i\le t+i\), since \(\|m\|=m\le t\). This play
ends at time \(t+m\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{4}
\tightlist
\item
  By Lemma 6.5(ii), \(\|\rho+\zeta\|=\|\rho\|+1+\|\zeta\|\), so
  \(t_\zeta:=t-\|\rho\|-1\ge\|\zeta\|\). Take a play
  \(\zeta=\zeta_0>\dots>\zeta_L=0\) from \((\zeta,t_\zeta)\) with
  \(t_\zeta+L=E(\zeta,t_\zeta)\). Consider
  \(\rho+\zeta_0>\rho+\zeta_1>\dots>\rho+\zeta_L=\rho\), with
  \(\rho+\zeta_i\) at time \(t+i\). For \(i<L\) we have
  \(1\le\zeta_i\le\zeta\), so every exponent of \(\zeta_i\) is \(\le\)
  its leading exponent \(\le\) the leading exponent of \(\zeta\) ((F2))
  \(\le\) the last exponent of \(\rho\), and Lemma 6.5(ii) applies to
  \(\rho+\zeta_i\). It gives \(\|\rho+\zeta_i\|=\|\rho\|+1+\|\zeta_i\|\)
  if \(\zeta_i\ge\omega\), and \(\|\rho+\zeta_i\|=\|\rho\|+\zeta_i\) if
  \(\zeta_i<\omega\). In both cases
  \(\|\rho+\zeta_i\|\le\|\rho\|+1+\|\zeta_i\|\le\|\rho\|+1+t_\zeta+i=t+i\).
  The last term \(\rho\) is reached at time
  \(t+L=E(\zeta,t_\zeta)+\|\rho\|+1\), and \(\|\rho\|\le t+L\). Continue
  with a play from \((\rho,t+L)\) that ends at time \(E(\rho,t+L)\).
  \(\square\)
\end{enumerate}

\textbf{Lemma 6.18 (finite exponents).} Let \(\rho=0\), or
\(\rho\ge\omega\) without finite part.

\begin{itemize}
\tightlist
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    \(E(\omega,t)\ge2t+2\) for \(t\ge2\). If \(\rho\neq0\) and
    \(t\ge\|\rho\|+3\), then
    \(E(\rho+\omega,t)\ge E(\rho,\,2t+2-\|\rho\|)\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    If \(\rho\neq0\), \(k\ge0\), and
    \(\sigma:=t-\|\rho+\omega\cdot k\|\ge0\), then
    \(E(\rho+\omega\cdot k,t)\ge E\big(\rho,\ \|\rho\|+2^k(\sigma+8)-8\big)\).
    If \(k\ge1\) and \(\sigma:=t-\|\omega\cdot k\|\ge0\), then
    \(E(\omega\cdot k,t)\ge2^k(\sigma+8)-10\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    \(E(\omega^2,t)\ge2^{(t-3)/6}(t+2)\) for \(t\ge4\). If \(\rho\neq0\)
    has last exponent \(\ge2\) and
    \(\sigma:=t-\|\rho+\omega^2\|=t-\|\rho\|-5\ge0\), then
    \(E(\rho+\omega^2,t)\ge E\big(\rho,\ \|\rho\|+2^{(\sigma+1)/6}(\sigma+6)\big)\).
  \end{enumerate}
\end{itemize}

\emph{Proof.} (a) \(t+1<\omega\) and \(\|t+1\|=t+1\), so by Lemma
6.17(a),(d), \(E(\omega,t)\ge E(t+1,t+1)\ge2t+2\). For \(\rho\neq0\) put
\(K:=t+1-\|\rho\|\ge4\). Then \(\rho+K<\rho+\omega\) and
\(\|\rho+K\|=\|\rho\|+K=t+1\), so by Lemma 6.17(a),(c),
\(E(\rho+\omega,t)\ge E(\rho+K,t+1)\ge E(\rho,t+1+K)=E(\rho,2t+2-\|\rho\|)\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\item
  First claim, by induction on \(k\). For \(k=0\) it is trivial. For
  \(k\ge1\), let \(\rho':=\rho+\omega\cdot(k-1)\), which is
  \(\ge\omega\) and has no finite part. By Lemma 6.5(iii),
  \(\|\rho+\omega k\|=\|\rho'\|+3\), so (a) applies:
  \(E(\rho+\omega k,t)\ge E(\rho',t')\) with \(t'=2t+2-\|\rho'\|\). The
  new slack is
  \(t'-\|\rho'\|=2(t-\|\rho'\|)+2=2(\sigma+3)+2=2\sigma+8\). By
  induction,
  \(E(\rho',t')\ge E(\rho,\|\rho\|+2^{k-1}(2\sigma+16)-8)=E(\rho,\|\rho\|+2^k(\sigma+8)-8)\).
  Second claim: for \(k=1\), (a) gives
  \(E(\omega,t)\ge2t+2=2(\sigma+2)+2\ge2(\sigma+8)-10\). For \(k\ge2\),
  the first claim with \(\rho=\omega\) and \(k-1\) copies
  (\(\|\omega+\omega(k-1)\|=\|\omega k\|\)) gives
  \(E(\omega k,t)\ge E(\omega,2+2^{k-1}(\sigma+8)-8)\ge2^k(\sigma+8)-10\)
  by (a).
\item
  First claim. Let \(k:=\lfloor(t+2)/6\rfloor\ge1\) and
  \(K:=t+2-3k\ge(t+2)/2\). Then \(\beta:=\omega\cdot k+K<\omega^2\) and
  \(\|\beta\|=3k-1+K=t+1\). By Lemma 6.17(a),(c),
  \(E(\omega^2,t)\ge E(\beta,t+1)\ge E(\omega k,t+1+K)\). Here the slack
  is \(t+1+K-(3k-1)=2K\), so by (b)
  \(E(\omega^2,t)\ge2^k(2K+8)-10\ge2^k(t+2)\). Finally
  \(k\ge(t+2)/6-5/6=(t-3)/6\). Second claim. Let
  \(k:=\lfloor(\sigma+6)/6\rfloor\ge1\) and
  \(K:=\sigma+6-3k\ge(\sigma+6)/2\). Then
  \(\beta:=\rho+\omega\cdot k+K<\rho+\omega^2\) and
  \(\|\beta\|=\|\rho\|+3k+K=\|\rho\|+\sigma+6=t+1\). So, by Lemma
  6.17(a),(c),
  \(E(\rho+\omega^2,t)\ge E(\beta,t+1)\ge E(\rho+\omega k,t+1+K)\),
  whose slack is \(t+1+K-\|\rho\|-3k=2K\ge\sigma+6\). By (b) and Lemma
  6.17(b),
  \(E(\rho+\omega^2,t)\ge E(\rho,\|\rho\|+2^k(\sigma+14)-8)\ge E(\rho,\|\rho\|+2^{(\sigma+1)/6}(\sigma+6))\),
  since \(k\ge(\sigma+1)/6\). \(\square\)
\end{enumerate}

\subsubsection{6.8 A Hardy bound for
plays}\label{a-hardy-bound-for-plays}

\textbf{Theorem 6.19.} For every ordinal \(1\le\alpha<\varepsilon_0\)
and every integer \(t\ge8\|\alpha\|^2+1000\):
\[E(\alpha,t)\ \ge\ H_\alpha\big(\lfloor t/(8\|\alpha\|)\rfloor\big).\]

\emph{Proof.} Transfinite induction on \(\alpha\). Put
\(n:=\|\alpha\|\ge1\) and \(y:=\lfloor t/(8n)\rfloor\). Since
\(t\ge8n^2+1000\), we have \(y\ge n\ge1\) and \(n\le t/(8n)\le t/8\).
Lemma A.6 (\(H_\gamma\) is increasing) is used tacitly throughout.

\emph{Case 1: \(\alpha=m\) finite.} By Lemma 6.17(d),
\(E(m,t)\ge t+m\ge y+m=H_m(y)\).

\emph{Case 2: \(\alpha=\gamma+1\) with \(\gamma\ge\omega\).} Then
\(\|\gamma\|=n-1\) (Lemma 6.5(i)). By Lemma 6.17(a), and by the
induction hypothesis at time \(t+1\ge8(n-1)^2+1000\),
\[E(\alpha,t)\ge E(\gamma,t+1)\ge H_\gamma\big(\lfloor(t+1)/(8(n-1))\rfloor\big).\]
Now \(\frac{t+1}{8(n-1)}-\frac{t}{8n}=\frac{t+n}{8n(n-1)}\ge1\) because
\(t\ge8n^2\). Hence \(\lfloor(t+1)/(8(n-1))\rfloor\ge y+1\), and
\(E(\alpha,t)\ge H_\gamma(y+1)=H_{\gamma+1}(y)\).

\emph{Case 3: \(\alpha=\lambda\) a limit.} Write
\(\lambda=\rho+\omega^\delta\) in CNF, with \(\delta\ge1\) the last
exponent. Here \(\rho=0\), or \(\rho\ge\omega\) has no finite part and
all its exponents are \(\ge\delta\). Since \(\lambda\) is a limit,
\(H_\lambda(y)=H_{\lambda[y]}(y)\).

\emph{3a: \(\delta=1\).} If \(\rho=0\), then
\(E(\omega,t)\ge2t+2\ge2y+1=H_\omega(y)\) by Lemma 6.18(a)
(\(H_\omega(y)=H_{y+1}(y)=2y+1\), as \(\omega[y]=y+1\)). If
\(\rho\neq0\), let \(m:=\|\rho\|=n-3\) (Lemma 6.5(iii)) and
\(t':=2t+2-m\ge t\), an integer with \(t'\ge t\ge8m^2+1000\). Lemma
6.18(a) (note \(t\ge n=m+3\)) and the induction hypothesis for
\(\rho<\lambda\) at time \(t'\) give
\(E(\lambda,t)\ge E(\rho,t')\ge H_\rho(\lfloor t'/(8m)\rfloor)\). By
Lemma A.8(a), since \(\rho+\omega\) is a normal sum,
\(H_\lambda(y)=H_\rho(H_\omega(y))=H_\rho(2y+1)\). It remains to check
\(t'/(8m)\ge2y+1\):
\[\frac{t'}{8m}-(2y+1)\ \ge\ \frac{2t-m}{8m}-\frac{2t}{8(m+3)}-1\ =\ \frac{6t}{8m(m+3)}-\frac98\ \ge\ 0,\]
since \(t\ge8n^2=8(m+3)^2\ge\frac32m(m+3)\).

\emph{3b: \(\delta=2\).} If \(\rho=0\), then \(n=\|\omega^2\|=4\),
\(y\le t/32\), and by Lemma 6.18(c)
\[E(\omega^2,t)\ge2^{(t-3)/6}(t+2)\ \ge\ 2^{t/32+1}(t/32+1)\ \ge\ 2^{y+1}(y+1)-1=F_2(y)=H_{\omega^2}(y),\]
since \((t-3)/6\ge t/32+1\) for \(t\ge1000\); the last equality is Lemma
A.8(b). If \(\rho\neq0\), then every exponent of \(\rho\) is \(\ge2\),
\(\rho\) has no finite part, and \(m:=\|\rho\|=n-5\) (Lemma 6.5(iii)).
Here \(m\ge3\). Indeed, by Lemma 6.4(a) the first block of
\([\![\rho]\!]\) is \([\![\gamma]\!]+1\), where \(\gamma\ge2\) is the
leading exponent of \(\rho\). If \([\![\gamma]\!]\) is a single letter
\(x\), then \(x\ge1\) (since \(o((0))=1<\gamma\)), and the block
\((x+1)\) has size \(\ge3\). Otherwise the block has at least two
letters, each \(\ge1\), and size \(\ge4\). (The smallest case is
\(\|\omega^\omega\|=\mathrm{size}((2))=3\).) So \(n\ge8\),
\(y\le t/64\), and \(\sigma:=t-n\ge7t/8\) (as \(n\le t/8\)). Lemma
6.18(c) gives \(E(\lambda,t)\ge E(\rho,X')\) with
\[X':=m+2^{(\sigma+1)/6}(\sigma+6)\ \ge\ 2^{7t/48}\cdot\tfrac{7t}8 .\]
For \(t\ge1000\) we have \(2^{7t/48}\ge t\), so
\(X'\ge7t^2/8\ge t^2/8+1000\ge8m^2+1000\) (as \(m\le t/8\)). So the
induction hypothesis for \(\rho<\lambda\), at the integer time
\(\lfloor X'\rfloor\ge8m^2+1000\), gives
\(E(\rho,X')=E(\rho,\lfloor X'\rfloor)\ge H_\rho(\lfloor\lfloor X'\rfloor/(8m)\rfloor)=H_\rho(\lfloor X'/(8m)\rfloor)\).
Next, \(H_\lambda(y)=H_\rho(H_{\omega^2}(y))=H_\rho(F_2(y))\) by Lemma
A.8(a) (\(\rho+\omega^2\) is a normal sum) and Lemma A.8(b), and
\(F_2(y)=2^{y+1}(y+1)-1\le2^{t/64+1}(t+1)\). With \(m\le t\):
\[\frac{X'}{8m\,F_2(y)}\ \ge\ \frac{2^{7t/48}\cdot7t/8}{8t\cdot2^{t/64+1}(t+1)}\ =\ \frac{7\cdot2^{25t/192}}{128\,(t+1)}\ \ge\ 1\qquad(t\ge1000),\]
since \(\frac7{48}-\frac1{64}=\frac{25}{192}\). So
\(\lfloor X'/(8m)\rfloor\ge F_2(y)\) and
\(E(\lambda,t)\ge H_\rho(F_2(y))=H_\lambda(y)\).

\emph{3c: \(\delta\ge3\) or \(\delta\) a limit.} Let
\(\lambda':=\lambda[y]=\rho+(\omega^\delta)[y]\) (Definition A.1). If
\(\delta=e+1\) is a successor, then
\((\omega^\delta)[y]=\omega^{e}\cdot(y+1)\) with \(e\ge2\). If
\(\delta\) is a limit, then \((\omega^\delta)[y]=\omega^{e}\) with
\(e:=\delta[y]\), and \(e\ge y+1\ge2\) by Lemma A.9, applied to the
limit \(\delta\) and the finite ordinal \(y<\delta\), whose norm is
\(N(y)=y\). In both cases \(e<\delta\), which is at most every exponent
of \(\rho\). So the CNF of \(\lambda'\) is that of \(\rho\) followed by
copies of \(\omega^e\). Thus \(\lambda'\ge\omega\) has no finite part
and last exponent \(e\ge2\), and the CNF of \(\beta:=\lambda'+\omega^2\)
is that of \(\lambda'\) followed by \(\omega^2\). Also
\(\beta<\lambda\): \((\omega^\delta)[y]<\omega^\delta\) (Lemma A.2(a))
and \(\omega^2<\omega^\delta\), a sum of two ordinals below
\(\omega^\delta\) is below \(\omega^\delta\) ((F2), as in Lemma
4.0(iv)), and left addition of \(\rho\) is strictly increasing. By Lemma
6.5(v), and by Lemma 6.5(iii) for \(\beta\),
\[\|\lambda'\|\le(y+1)n\le t/8+n\le t/4,\qquad\|\beta\|=\|\lambda'\|+5\le t+1,\]
using \(yn\le t/8\) and \(n\le t/8\). By Lemma 6.17(a), and then Lemma
6.17(e) with \(\lambda',\omega^2\) in the roles of \(\rho,\zeta\) at
time \(t+1\):
\[E(\lambda,t)\ \ge\ E(\beta,t+1)\ \ge\ E(\lambda',T),\qquad T:=E(\omega^2,t_\zeta)+\|\lambda'\|+1,\quad t_\zeta:=t-\|\lambda'\|\ge3t/4 .\]
By Lemma 6.18(c) (\(t_\zeta\ge4\)),
\(T\ge E(\omega^2,t_\zeta)\ge2^{(t_\zeta-3)/6}(t_\zeta+2)\ge X:=2^{(3t/4-3)/6}(3t/4+2)\ge2^{t/8-1/2}\cdot3t/4\).
For \(t\ge1000\) we have \(2^{t/8-1/2}\ge t\), so
\(X\ge3t^2/4\ge t^2/2+1000\ge8\|\lambda'\|^2+1000\). Since
\(1\le\lambda'<\lambda\), the induction hypothesis for \(\lambda'\) at
the integer time \(T\) gives
\(E(\lambda',T)\ge H_{\lambda'}(\lfloor T/(8\|\lambda'\|)\rfloor)\).
Finally
\(8\|\lambda'\|\,y\le8\cdot\frac t4\cdot\frac t{8n}\le\frac{t^2}4\le X\le T\),
so \(\lfloor T/(8\|\lambda'\|)\rfloor\ge y\). Hence
\(E(\lambda,t)\ge H_{\lambda[y]}(y)=H_\lambda(y)\). \(\square\)

\emph{Remark (where the counter resets went).} In 3c the play pays
\(\|\lambda[y]\|-\|\lambda\|\le y\,\|\lambda\|\le t/8\) units of budget
for the index \(y\), a fixed fraction of its time \(t\). This is the
analogue of the reset of the counter of \(R\). Right after that move the
time is no longer large compared with \(\|\lambda[y]\|^2\), so the
induction hypothesis would not apply. The play regains time by spending
the cheap summand \(\omega^2\) first. That summand is worth
exponentially more time than its norm \(4\), so afterwards the play sits
at \(\lambda[y]\) with time \(T\ge3t^2/4\ge8\|\lambda[y]\|^2+1000\). In
the battle itself the corresponding effect is that short pieces of the
worm fight sub-battles that return very large counters (§6.10(c)). Here
it is a single explicit move per limit, because Theorem 6.14 lets a
lower bound use \emph{any} play, not only the battle itself.

\subsubsection{6.9 Single-letter battles, LEMMA G* and LEMMA
G}\label{single-letter-battles-lemma-g-and-lemma-g}

\textbf{Theorem 6.20 (single letters).} For all \(k\ge1\) and \(z\ge0\)
with \(2z+k+1\ge8(k+1)^2+1000\):
\[\Phi_{(k)}(z)\ \ge\ \tfrac12\,H_{\tau_{k+1}}\Big(\Big\lfloor\frac{2z+k+1}{8(k+1)}\Big\rfloor\Big).\]

\emph{Proof.} By Corollary 6.15, Lemma 6.17(c), and Theorem 6.19 with
\(\|\tau_{k+1}\|=k+1\) (Lemma 6.5(iv)):
\(2\Phi_{(k)}(z)=E(\tau_{k+1}+z,k+1+z)\ge E(\tau_{k+1},k+1+2z)\ge H_{\tau_{k+1}}(\lfloor(2z+k+1)/(8(k+1))\rfloor)\).
\(\square\)

\textbf{Corollary 6.21 (LEMMA G*).} For every \(m\ge1\), with
\(j:=\max(m,3)\), we have \(\Phi_{(j)}(z)\ge H_{\tau_m}(z)\) for all
sufficiently large \(z\).

\emph{Proof.} First let \(m\ge3\) and \(j=m\). Put
\(u:=\lfloor(2z+m+1)/(8(m+1))\rfloor\), and let \(z\) be so large that
\(2z+m+1\ge8(m+1)^2+1000\), \(u\ge3\) and \(2^u\ge z+1\); the last holds
for large \(z\) because \(u\ge z/(4(m+1))-1\). We use Corollary A.11
three times:

\begin{itemize}
\tightlist
\item
  \(\tau_m\cdot3<\tau_{m+1}\) and \(N(\tau_m\cdot3)=3\le u\) give
  \(H_{\tau_{m+1}}(u)\ge H_{\tau_m\cdot3}(u)=H_{\tau_m}(H_{\tau_m}(H_{\tau_m}(u)))\).
  The last equality is Lemma A.8(a), applied twice, since
  \(\tau_m\cdot2+\tau_m\) and \(\tau_m+\tau_m\) are normal sums.
\item
  \(\omega^2<\tau_m\) and \(N(\omega^2)=2\le u\) give
  \(H_{\tau_m}(u)\ge H_{\omega^2}(u)=F_2(u)\ge2^u\ge z+1\) (Lemma
  A.8(b)).
\item
  \(\omega<\tau_m\) and \(N(\omega)=1\) give
  \(H_{\tau_m}(w)\ge H_\omega(w)=2w+1\) for \(w\ge1\).
\end{itemize}

Hence, by Theorem 6.20 and Lemma A.6 (monotonicity of \(H_{\tau_m}\)),
\[\Phi_{(m)}(z)\ \ge\ \tfrac12H_{\tau_{m+1}}(u)\ \ge\ \tfrac12H_{\tau_m}\big(H_{\tau_m}(z+1)\big)\ \ge\ \tfrac12\big(2H_{\tau_m}(z+1)+1\big)\ >\ H_{\tau_m}(z+1)\ >\ H_{\tau_m}(z).\]
For \(m\in\{1,2\}\) take \(j=3\). For large \(z\) we get
\(\Phi_{(3)}(z)\ge H_{\tau_3}(z)\ge H_{\tau_m}(z)\), by the case \(m=3\)
and Corollary A.11 (\(\tau_m<\tau_3\), \(N(\tau_m)\le1\le z\)).
\(\square\)

\textbf{Corollary 6.22 (LEMMA G).} For every \(\beta<\varepsilon_0\)
there is \(K\) with \(\Psi(k)\ge H_\beta(k+1)\) for all \(k\ge K\).
Moreover, \(\Psi(k)\ge H_{\tau_{\lfloor k/2\rfloor}}(k)\) for all
sufficiently large \(k\).

\emph{Proof.} The first statement follows from Corollary 6.21 and
Proposition 6.1. For the second, let \(k\) be large and
\(j:=\lfloor k/2\rfloor\ge3\). By Corollary 5.3(c),
\(\Psi(k)\ge\Phi_{(j)}(Z)\) with \(Z:=2^{k-j+1}-2\ge2^{k/2}\). For large
\(k\), \(2Z+j+1\ge8(j+1)^2+1000\), and
\(u:=\lfloor(2Z+j+1)/(8(j+1))\rfloor\ge k+1\). Theorem 6.20 then gives
\(\Psi(k)\ge\frac12H_{\tau_{j+1}}(u)\ge\frac12H_{\tau_{j+1}}(k+1)\).
Next,
\(H_{\tau_{j+1}}(k+1)\ge H_{\tau_j\cdot2}(k+1)=H_{\tau_j}(H_{\tau_j}(k+1))\ge2H_{\tau_j}(k+1)+1\).
Here the first step is Corollary A.11 (\(\tau_j\cdot2<\tau_{j+1}\), and
\(N(\tau_j\cdot2)=2\le k+1\)), the equality is Lemma A.8(a) for the
normal sum \(\tau_j+\tau_j\), and the last step is
\(H_{\tau_j}(w)\ge H_\omega(w)=2w+1\) for \(w\ge1\) (Corollary A.11, as
in the proof of Corollary 6.21). So
\(\Psi(k)\ge\frac12\big(2H_{\tau_j}(k+1)+1\big)>H_{\tau_j}(k+1)\ge H_{\tau_j}(k)\).
\(\square\)

The second statement is the hypothesis of Proposition 6.2 with
\(f(k)=\lfloor k/2\rfloor\), so it also gives LEMMA G directly. Since
\(\mathrm{ord}((k))=\tau_{k+1}\), a battle from \((k)\) keeps, at
counter \(0\), about half of its tower of omegas. By Theorem 6.20, at a
large counter it keeps all of it.

\subsubsection{6.10 Remarks: why a direct simulation fails, and how this
section avoids
it}\label{remarks-why-a-direct-simulation-fails-and-how-this-section-avoids-it}

Three features of \(R\) block a step-by-step comparison of a battle with
a Buchholz--Wainer descent, of the kind that works for the Kirby--Paris
hydra battle.

\begin{itemize}
\tightlist
\item
  \emph{(a) The step is not a Buchholz--Wainer step.} For stripped
  \(Y\), the expansion \(Y[j]\) (Lemma 3.1(e)) is candidate number
  \(jW(Y)-1\). Here \(W(Y)=\mathrm{size}(B(Y))\) is the \emph{width} of
  the periodic part. So with counter \(z\) the process reaches only
  about \(2z/W(Y)\) copies of \(B(Y)\), and when \(W(Y)>2z+2\) it takes
  a partial copy. That copy can lie below \(\mathrm{ord}(Y)[1]\). For
  example, from \(\langle(7),2\rangle\) (ordinal \(\tau_8+2\)) the step
  goes to \(C_5((7))=(6,5)\), and
  \(\tau_8[0]<\mathrm{ord}((6,5))<\tau_8[1]\) (computed with
  \texttt{ordw.py}, §9).
\item
  \emph{(b) The counter is reset.} The next counter is the number of
  trailing zeros of the chosen candidate, unrelated to \(z\). So the
  process offers no invariant of the form ``counter \(\ge\) (a function
  of the Buchholz--Wainer argument)''.
\item
  \emph{(c) The counter is rebuilt by sub-battles.} After a wide step,
  the partial copy fights a sub-battle of its own, which returns a
  counter far larger than the width. For instance
  \(\Phi_{P1}(z)=\Phi_P\big(1+\Phi_{T_{2z+1}(P)}(0)\big)\) (Lemma 3.3
  and Corollary 4.6).
\end{itemize}

This section never follows the battle step by step.

\begin{itemize}
\tightlist
\item
  Proposition 6.12 shows that the candidate \(C_{2z+1}(Y)\) is the best
  ordinal the size budget allows. Theorem 6.14 then compares the battle
  with \emph{every} budgeted descent at once.
\item
  The lower bound follows a Buchholz--Wainer descent with index
  \(y=\lfloor t/(8\|\lambda\|)\rfloor\) (Theorem 6.19). The width shows
  up only as the division by \(\|\lambda\|\), through Lemma 6.5(v).
\item
  The budget is the total size \(t\), which is never reset; it grows by
  \(z+1\ge1\) per step (Lemma 3.1(c)).
\item
  The rebuilding by sub-battles corresponds to the regeneration move in
  case 3c of Theorem 6.19, which spends a cheap summand \(\omega^2\)
  first.
\end{itemize}

The one-step comparison \(\Phi_Y(z)\ge H_{\mathrm{ord}(Y)[0]}(z)\), for
all stripped \(Y\) and all \(z\), holds in all small cases computed
(§9), but it is neither proved nor needed. Theorem 6.19 needs a large
time \(t\ge8\|\alpha\|^2+1000\), and Corollary 6.22 shows that from
counter \(0\) a single-letter battle keeps at least
\(\lfloor k/2\rfloor\) of its \(k+1\) tower levels.

Racheline's informal description of the hierarchy computed by \(M_{51}\)
(\(h_{\lim}(n)=h_{\lim[n]}(c_2)\), ``comparable to
\(f_{\varepsilon_0}\)'') is not used anywhere in this document. It
cannot be taken literally, since the process does not apply \(\lim[n]\)
with \(n\) the counter (remark (a)). Its conclusion, growth at every
level below \(\varepsilon_0\), is confirmed by Theorem 6.20.

\subsubsection{6.11 Numerical checks of this section (not part of any
proof)}\label{numerical-checks-of-this-section-not-part-of-any-proof}

Scripts and outputs are in the folder \texttt{lemmaG\_work/} of
\texttt{checks51.tar.gz} (see also §9). They use \texttt{ordw.py},
\texttt{r51.py} and \texttt{hardy.py} from \texttt{u51\_lemmaG/}.
``Tight'' means a worm of minimal size for its ordinal.

\begin{itemize}
\tightlist
\item
  \texttt{nfchecks.py} (\texttt{nfchecks.out}). Definition 6.3 agrees
  with tightness on all 16384 worms of size \(\le14\). Lemma 6.6 holds:
  7641 checks. Lemma 6.11 holds: 4645 checks. No failures.
\item
  \texttt{lexorder.py} (\texttt{lexorder.out}), all worms of size
  \(\le16\). Each ordinal has exactly one tight worm. Tight worms are
  closed under prefixes. On tight worms the ordinal order is the
  lexicographic order: 3415 adjacent pairs checked. No failures.
\item
  \texttt{claimA2.py} (\texttt{claimA2\_S19.out}) and
  \texttt{claimAj.py} (\texttt{claimAj.out}). Proposition 6.12 holds on
  every tight stripped worm of size \(\le18\) and every candidate of
  size \(\le19\): 11359 checks. All candidates are tight. The analogous
  greedy statement with the norms \(\nu_j\) (\(j\le3\)) in place of size
  also holds: 6070 checks. It is not used in the proofs. No failures.
\item
  \texttt{normcheck.py} (\texttt{normcheck.out}). Lemma 6.4(a),(b) and
  the fundamental-sequence norm bound Lemma 6.5(v) (for \(y\le4\),
  \(j\le2\)) hold on 1762 ordinals. No failures.
\item
  \texttt{battle\_nf.py} (\texttt{battle\_nf.out}). Lemma 6.9(c),(d)
  along actual runs of \texttt{ref51.step}: the run of \(R\) from
  \([1,0]\) (until the list is longer than 300), the runs from
  \(\langle(k),z\rangle\) for \(k\le6\), \(z\le7\), and 600 runs from
  random NF worms with random counters. In total 39358 steps are
  checked, including 63 beeps with their restarts. Every list is
  \([1,0]+X\) with \(X\) NF. At each non-beep step the size grows as in
  Lemma 3.1(c) and the ordinal drops. No failures.
\item
  \texttt{brute\_E2.py} (\texttt{brute\_E2.out}). Theorem 6.14 by
  exhaustive search, for 26 small NF states, among them
  \(\langle(1),z\rangle\) for \(z\le11\), \(\langle(1,1),z\rangle\) for
  \(z\le4\), \(\langle(2),0\rangle\) and \(\langle(1,1,1),0\rangle\).
  Put \(N:=2\Phi_Y(z)+1\). The script computes exactly, by dynamic
  programming over \emph{all} ordinals below \(o(Y)+z\) of norm
  \(\le N\) (up to 74994 of them), the largest end time \(E_N\) of a
  play that uses only such ordinals and ends by time \(N\). If
  \(E_N\le N-1\), then \(E=E_N\). (A play ending at \(T\le N\) is
  counted; a play ending later can be cut at time \(N-1\) and sent to
  \(0\), which would give \(E_N\ge N\).) In every case
  \(E_N=2\Phi_Y(z)\), with \(\Phi\) from \texttt{phis.py}. So the
  identity \(E(o(Y)+z,\mathrm{size}(Y)+z)=2\Phi_Y(z)\) is verified
  exactly for these states. The older \texttt{brute\_E.py}
  (\texttt{brute\_E.out}) enumerated only ordinals of norm \(\le24\), so
  for its larger states it checked only the attainment half.
\item
  \texttt{monocheck.py} (\texttt{monocheck.out}). Corollary 6.16 holds
  on all 649 comparable pairs of computable states.
\end{itemize}

The values of \(\Phi\) are far too large for Theorems 6.19--6.20 to be
tested directly. The checks above test the combinatorial lemmas on which
they rest.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{7. Theorem 2: unprovability for
\(R\)}{7. Theorem 2: unprovability for R}}\label{theorem-2-unprovability-for-r}

The classification theorem enters as follows. Theorem A.13 (Wainer 1970;
Buchholz--Wainer 1987, Theorem 5) says that every function provably
computable in PA, in the sense of Definition A.12, is majorised by
\(F_{\alpha+1}=H_{\omega^{\alpha+1}}\) for some \(\alpha<\varepsilon_0\)
(Lemma A.8(b)). Lemma A.14 turns a \(\Pi_2\) theorem
\(\forall x\,\exists y\,\theta(x,y)\) of first-order PA with
\(\theta\in\Delta_0\) into such a function, \(x\mapsto\) least \(y\)
with \(\theta(x,y)\). In Lemma A.14, Buchholz--Wainer's axiom group (f)
is read as the defining equations of each elementary \emph{definition},
so bounded sums and products come with their recursion equations (see
the proof of Lemma A.14).

\textbf{Theorem 2.}

\begin{itemize}
\tightlist
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    For every function \(f\) provably computable in PA: \(f(j)<k_{j+1}\)
    for all large \(j\), and \(f(i)<\tau_q(i)\) for all large \(i\) and
    \(q\in\{30,31\}\) (the beep times of \(M_{51}\), §2.2).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    PA \(\nvdash\mathsf{Inf}_R\).
  \end{enumerate}
\end{itemize}

\emph{Proof.} (a) Take \(\alpha<\varepsilon_0\) with
\(f(x)\le H_{\omega^{\alpha+1}}(x)\) for all large \(x\), and put
\(\beta=\omega^{\alpha+1}\). LEMMA G (Corollary 6.22) for \(\beta+1\)
gives \(K\) with \(\Psi(k)\ge H_{\beta+1}(k+1)=H_\beta(k+2)\) for
\(k\ge K\). Since \(k_j\ge j\) (Corollary 5.3(d)), for \(j\ge K\):
\[k_{j+1}=1+\Psi(k_j)>H_\beta(k_j+2)\ge H_\beta(j+2)>H_\beta(j+1)>H_\beta(j)\ge f(j),\]
using Lemma A.6. And by Corollary 2.3,
\(\tau_q(j+2)>k_{j+1}>H_\beta(j+2)\ge f(j+2)\) for large \(j\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  Suppose PA \(\vdash\mathsf{Inf}_R\), i.e.~PA
  \(\vdash\forall j\,\exists w\,\theta_R(j,w)\) with
  \(\theta_R\in\Delta_0\) (§2.4). By Lemma A.14, \(g(j):=\) least \(w\)
  with \(\theta_R(j,w)\) is provably computable in PA. By (R1),
  \(g(j)\ge k_j+1>k_j\) for \(j\ge2\). So \(g(j+1)>k_{j+1}\) for all
  \(j\ge1\). This contradicts (a) applied to \(f(j):=g(j+1)\), which is
  provably computable, being \(g\) composed with the successor function.
  \(\square\)
\end{enumerate}

\emph{Remarks.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For each fixed \(j\), PA proves ``\(R\) has a \(j\)-th beep'', since
  it is a true \(\Sigma_1\) sentence.
\item
  For each fixed height \(h\), the battles from worms with letters
  \(\le h\) involve only ordinals \(<\tau_{h+2}\) (Lemma 4.0(v)). So PA
  proves that they terminate, since PA proves transfinite induction
  below each fixed \(\alpha<\varepsilon_0\) (a classical theorem of
  Gentzen; this remark is not used in any proof). The unprovability
  comes entirely from the unbounded starting letters \(k_j\).
\item
  Theorem 1 does not depend on §6.
\item
  From §6, the proof of Theorem 2 uses only Corollary 6.22 (LEMMA G).
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{8. Theorem 3: the machine
\(M_{51}\)}{8. Theorem 3: the machine M\_\{51\}}}\label{theorem-3-the-machine-m_51}

\textbf{Theorem 3.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\neg\mathsf{QH}\) is true: \(M_{51}\) (started in state 30 on the
  blank tape) enters state 50 infinitely often.
\item
  PA \(\nvdash\mathsf{QH}\).
\item
  PA \(\nvdash\neg\mathsf{QH}\). So whether \(M_{51}\) quasihalts is
  independent of PA.
\end{enumerate}

The only input about \(M_{51}\) is the machine-checked statement
\texttt{M51\_run30} of §2.3 (with \texttt{Steps\_run}), through (Sim1),
(Sim2) and Corollary 2.3. Only its truth is used. The same holds for the
start-31 run, with \texttt{M51\_run\_fun} in place of
\texttt{M51\_run30}.

\emph{Proof.} (1) Theorem 1 and (Sim2). (2) PA is sound and
\(\mathsf{QH}\) is false by (1); only soundness for \(\Sigma_2\)
sentences is used. (3) Suppose PA \(\vdash\neg\mathsf{QH}\). By Lemma
2.4, PA \(\vdash\forall k\,\exists w\,\theta_M(k,w)\) with the
\(\Delta_0\) formula
\(\theta_M(k,w):\equiv(k=0\wedge w=0)\vee\mathrm{Run}_M(k,w)\). By Lemma
A.14, \(g_M(k):=\) least \(w\) with \(\theta_M(k,w)\) is provably
computable in PA. By (R2), \(g_M(k)\ge\tau_{30}(k)\) for \(k\ge1\). By
Theorem 2(a) applied to \(g_M\), \(g_M(i)<\tau_{30}(i)\) for all large
\(i\), a contradiction. \(\square\)

\textbf{Corollary 8.1 (Beeping Busy Beaver).} Formalize
``\(\mathrm{BBB}(n)\le N\)'' following Aaronson ({[}Aa{]} §5.10): every
\(n\)-state, 2-symbol machine that beeps only finitely often does not
beep after step \(N\). Then for every \(n\ge51\) and every
\(N\in\mathbb N\), PA \(\nvdash\) ``\(\mathrm{BBB}(n)\le N\)''.

\emph{Proof.} Let \(M_n\) be \(M_{51}\) with \(n-51\) unreachable states
added. PA proves, by induction on \(t\), that a run code of \(M_n\) of
length \(t\) exists iff one of \(M_{51}\) of length \(t\) exists, and
that the two then describe the same configurations (the added states are
never entered). This needs no assumption that either machine runs
forever. Hence PA proves
\(\mathsf{QH}_{M_n}\leftrightarrow\mathsf{QH}\). Suppose PA \(\vdash\)
``\(\mathrm{BBB}(n)\le N\)''. Then PA \(\vdash\mathsf{QH}_{M_n}\to\)
``\(M_n\) does not beep after step \(N\)''. But ``\(M_n\) beeps at some
step \(>N\)'' is a true \(\Sigma_1\) sentence, by Theorem 3(1), so PA
proves it (\(\Sigma_1\) completeness of PA: every true \(\Sigma_1\)
sentence is provable). Hence PA \(\vdash\neg\mathsf{QH}_{M_n}\), so PA
\(\vdash\neg\mathsf{QH}\), contradicting Theorem 3(3).

Aaronson counts a beep on \emph{exiting} the beep state; §2.4 counts
entries. This makes no difference: PA proves that a machine has finitely
many exits from state 50 iff it has finitely many entries. Each exit is
preceded by an entry, and each entry is followed by an exit unless the
machine halts there, which happens at most once (and \(M_{51}\) never
halts). \(\square\)

\emph{Remark (halting versus quasihalting).} Theorem 3 is an
independence result for a \(\Sigma_2\) property, quasihalting. It does
\textbf{not} give a machine whose ordinary \emph{halting} is independent
of PA. Halting is \(\Sigma_1\), and PA proves every true \(\Sigma_1\)
sentence, so an independent halting question must concern a machine that
in fact runs forever, with a true but unprovable \(\Pi_1\) sentence ``it
never halts''. The \(\Pi_2\) sentence \(\mathsf{Inf}_R\) is not of that
form.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{9. Numerical checks (not part of any
proof)}\label{numerical-checks-not-part-of-any-proof}

All scripts are in \texttt{checks51.tar.gz}. Those for §§3--5 are in its
folder \texttt{u51\_lemmaG/}. Those for §6 are in \texttt{lemmaG\_work/}
and are listed in §6.11. They were run with \texttt{nice} and memory
limits. Outputs are saved next to them (\texttt{*.out}).

\begin{itemize}
\tightlist
\item
  \texttt{r51.py}. The arithmetic candidate formula agrees with
  \texttt{ref51.cand} on 3000 random cases. The recursive evaluation of
  \(\Phi\) (composition law, last-block expansion) agrees with direct
  simulation of \texttt{ref51.step} on 214 random small cases. Also
  \(\Phi_{(1)}(z)=2z+3\) for \(z\le5\), \(\Psi(1)=3\) and
  \(\Psi(2)=11\).
\item
  \texttt{check\_basic.py}, on worms with letters \(\le5\) and length
  \(\le7\) and candidates \(n\le24\). Lemma 4.4 (both \(\mathrm{ord}\)
  and \(o\) decrease): 14600 checks. Lemma 4.2: 584. Lemma 3.1(b),(c):
  14600 each. Lemma 3.4: 6840 lifted candidates. Lemma 5.1: 151. (M):
  122. (D): 126. (I): 969. No failures.
\item
  \texttt{mono.py}. Further monotonicity checks, including two that are
  \textbf{not} used or proved here: letterwise monotonicity (raising any
  letter does not decrease \(\Phi\); 291 checks) and prefix monotonicity
  (195 checks). No failures.
\item
  \texttt{ordw.py}, a direct implementation of §4.1. It gives
  \(\mathrm{ord}((k))=\tau_{k+1}\) for \(k\le4\),
  \(\mathrm{ord}((k-1)^{j+1})=\tau_{k+1}[j]\) for \(2\le k\le6\) and
  \(j\le3\), and \(\tau_k[0]<\mathrm{ord}((k-2,v))<\tau_k[1]\) for
  \(1\le v\le k-3\) and \(k\le8\). The last two illustrate remark (a) of
  §6.10.
\item
  \texttt{bek\_vs\_bw.py}. It compares the Beklemishev expansion with
  the Buchholz--Wainer fundamental sequence:
  \(\mathrm{ord}(Y[j])\ge\mathrm{ord}(Y)[j]\) for \(j\le3\) on 1255
  stripped worms (letters \(\le5\), length \(\le7\)). That is 5020
  checks, 1339 with equality, and no failure. This is not proved here
  and not used.
\item
  Small values. \(\Phi_{(1,1)}(z)=11,19,35,59,91,155\) for
  \(z=0,\dots,5\), and \(\Phi_{(1,1,1)}(0)=91\),
  \(\Phi_{(1,1,1)}(1)=4091\). Compare
  \(H_{\omega^2}(z)=2^{z+1}(z+1)-1=1,7,23,63,159,383\). The naive bound
  \(\Phi_Y(z)\ge H_{\mathrm{ord}(Y)}(z)\) fails at \(Y=(1,1)\),
  \(z=3,4,5\), because of the width effect of §6.10(a). This is
  consistent with Theorem 6.19, which needs a time
  \(t\ge8\|\alpha\|^2+1000\) and divides the argument by
  \(8\|\alpha\|\).
\item
  \texttt{conj\_c0.py}. \texttt{hardy.py} implements the capped
  Buchholz--Wainer \(H\) and \(F\), sanity-checked against the
  definition. On all 198 pairs \((Y,z)\) from a test family where both
  sides are below \(10^{40}\), the one-step comparison
  \(\Phi_Y(z)\ge H_{\mathrm{ord}(Y)[0]}(z)\) holds, and so does the
  stronger \(\Phi_Y(z)\ge H_{\mathrm{ord}(Y)[1]}(z)\). The
  fixed-argument bounds \(\Phi_Y(z)\ge H_{\mathrm{ord}(Y)}(1)\) and
  \(\Phi_Y(z)\ge H_{\mathrm{ord}(Y)}(2)\) fail (e.g.~\(Y=(1,1,1)\),
  \(z=0\): \(91<2047\)). None of these comparisons is used.
\item
  \texttt{check\_height1.py}. It checks exact iteration laws for the
  worms \(1^M\) (\(M\le6\)) from an earlier approach to §6. They are not
  used here.
\item
  The checks of §6 (\texttt{lemmaG\_work/}, details in §6.11):

  \begin{itemize}
  \tightlist
  \item
    normal form equals minimal size on all 16384 worms of size
    \(\le14\);
  \item
    Lemmas 6.6, 6.7 and 6.11;
  \item
    the greedy property, Proposition 6.12 (11359 checks);
  \item
    the norm formulas and the fundamental-sequence norm bound, Lemma
    6.5(v);
  \item
    normal forms along 39358 steps of actual runs, including 63 restarts
    after beeps (Lemma 6.9);
  \item
    the identity \(E=2\Phi\) of Theorem 6.14, verified exactly by
    exhaustive search on 26 states;
  \item
    Corollary 6.16.
  \end{itemize}

  No failures.
\item
  Rocq: \texttt{rocqchk} was re-run (§2.3), and \texttt{Machine51.v} was
  regenerated byte-identically from \texttt{beeper51.txt}.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{10. Gaps and assumptions}\label{gaps-and-assumptions}

\subsubsection{10.1 Dependencies}\label{dependencies}

\begin{itemize}
\tightlist
\item
  \textbf{Appendix A}, all proved there except the cited classification
  theorem:

  \begin{itemize}
  \tightlist
  \item
    the standard ordinal facts (F1)--(F6);
  \item
    the Buchholz--Wainer fundamental sequences (Definition A.1, Lemma
    A.2);
  \item
    the Hardy and fast-growing functions, with Lemma A.6, Corollary A.7
    and Lemma A.8;
  \item
    the gap lemma A.9, the norm lemma A.10 and Corollary A.11;
  \item
    the classification theorem A.13, which is Buchholz--Wainer 1987,
    Theorem 5 (cited, and checked against the source in §A.8);
  \item
    Lemma A.14, reading Buchholz--Wainer's axiom group (f) as the
    defining equations of each elementary \emph{definition}.
  \end{itemize}
\item
  \textbf{Standard ordinal arithmetic and logic, in the metatheory.}

  \begin{itemize}
  \tightlist
  \item
    The identity \(\omega^a+\omega^b=\omega^b\) for \(a<b\) (§6.2).
  \item
    Transfinite induction and recursion below \(\varepsilon_0\) (§§4 and
    6).
  \item
    König's lemma (Definition 6.13).
  \end{itemize}
\item
  \textbf{The Rocq development} \texttt{rocq51.tar.gz} (machine-checked,
  \texttt{Axioms:\ \textless{}none\textgreater{}}, re-checked with
  \texttt{rocqchk}). Only the \emph{truth} of \texttt{M51\_run30} and
  \texttt{M51\_run\_fun} is used, with \texttt{Steps\_run}. The trusted
  base is the Rocq kernel plus the definitions listed in §2.3:

  \begin{itemize}
  \tightlist
  \item
    \texttt{TM.v}: \texttt{step}, \texttt{Steps}, \texttt{run},
    \texttt{bp};
  \item
    \texttt{Machine51.v}: \texttt{delta}, \texttt{isbeep}, generated
    from \texttt{beeper51.txt};
  \item
    \texttt{Proc.v}: \texttt{tz}, \texttt{cand}, \texttt{step},
    \texttt{Sseq}, \texttt{nbeep\_before}, \texttt{enc}, \texttt{Dconf},
    \texttt{C31};
  \item
    \texttt{Main.v}: \texttt{nbeeps\_run}, \texttt{C30},
    \texttt{tail30};
  \item
    \texttt{Cycle.v}: \texttt{DconfJ}.
  \end{itemize}

  These definitions were read, and the process was compared with
  \texttt{ref51.py} line by line.
\end{itemize}

\subsubsection{10.2 Status}\label{status}

\begin{itemize}
\tightlist
\item
  \textbf{No open gap.} Theorem 1, Theorem 2 (both parts), Theorem 3
  (all three parts) and Corollary 8.1 are proved. They depend on nothing
  beyond 10.1. The growth input is LEMMA G, proved as Corollary 6.22, by
  way of Theorem 6.20 and LEMMA G* (Corollary 6.21).
\item
  The growth facts proved:

  \begin{itemize}
  \tightlist
  \item
    \(\Psi(k)\ge2^{k+1}-1\) and \(k_{j+1}\ge2^{k_j+1}\) (Corollary
    5.3(d));
  \item
    the time bound \(\tau_q(j+2)\ge2k_{j+1}+2\) (Corollary 2.3);
  \item
    \(\Phi_{(k)}(z)\ge\frac12H_{\tau_{k+1}}(\lfloor(2z+k+1)/(8(k+1))\rfloor)\)
    for \(2z+k+1\ge8(k+1)^2+1000\) (Theorem 6.20);
  \item
    \(\Psi(k)\ge H_{\tau_{\lfloor k/2\rfloor}}(k)\) for large \(k\)
    (Corollary 6.22).
  \end{itemize}

  The constants \(8\) and \(1000\) of Theorem 6.19 are not optimized. No
  upper bounds on \(\Psi\) are claimed.
\item
  Statements in §9 marked ``not used'' are not proved here. These are
  letterwise and prefix monotonicity, the comparison
  \(\mathrm{ord}(Y[j])\ge\mathrm{ord}(Y)[j]\), and the one-step
  comparison \(\Phi_Y(z)\ge H_{\mathrm{ord}(Y)[0]}(z)\). Nothing depends
  on them.
\end{itemize}

\subsubsection{10.3 Steps given at the usual level of
detail}\label{steps-given-at-the-usual-level-of-detail}

\begin{itemize}
\tightlist
\item
  The arithmetization of §2.4 and the proof of Lemma 2.4 in PA are given
  in outline, as is usual.

  \begin{itemize}
  \tightlist
  \item
    \(\mathrm{Run}_R\) and \(\mathrm{Run}_M\) are \(\Delta_0\) formulas,
    with running counts and the auxiliary data of each step stored in
    the witness.
  \item
    The proof of Lemma 2.4 uses agreement of run codes by induction,
    truncation by the \(\beta\)-function lemma, and the bounded
    least-number principle.
  \end{itemize}

  Only the direction (\(\Rightarrow\)) of the quasihalting equivalence
  is used. It needs neither the existence of long runs nor non-halting
  inside PA. (Non-halting is in any case trivial: all 102 transitions
  are defined.)
\item
  The ones-count Lemma 2.1 is argued from the quoted definition of
  \texttt{step} in \texttt{TM.v}, not machine-checked.
\item
  The proofs of §6 are complete. They are ordinary mathematics in the
  metatheory: transfinite inductions below \(\varepsilon_0\), and
  König's lemma for the finiteness of \(E\). Their correctness is not
  formalized in PA, and it need not be.
\end{itemize}

\subsubsection{10.4 Conventions}\label{conventions}

\begin{itemize}
\tightlist
\item
  A \emph{beep} of \(M_{51}\) is an entry into state 50; the Rocq count
  \texttt{nbeeps\_run} counts steps taken from state 50. For a run that
  starts in state 30 or 31 these count the same visits (§2.3).
\item
  The start-30 run (the actual machine) and the start-31 run (used
  inside the Rocq proof) have the same beep counts at every displayed
  list \texttt{Sseq\ j} (\texttt{M51\_run30}, \texttt{M51\_run\_fun}).
  Theorems 1 and 3 are stated for start 30. They hold for start 31 as
  well.
\item
  \(\mathrm{ord}\) is the ordinal of §4.1. Several worms share an
  ordinal (for example
  \(\mathrm{ord}((2,3))=\mathrm{ord}((3))=\tau_4\)), and \(\Phi\) is not
  a function of the ordinal alone. On normal-form worms, \(\Phi_X(z)\)
  is determined by the pair \((o(X)+z,\ \mathrm{size}(X)+z)\) (Theorem
  6.14), monotonically (Corollary 6.16).
\end{itemize}

\subsubsection{10.5 Claims made during the work,
checked}\label{claims-made-during-the-work-checked}

\begin{itemize}
\tightlist
\item
  The original specification of the process:

  \begin{itemize}
  \tightlist
  \item
    the composition law, the atomic case and the worm ordinal are proved
    (Corollary 4.6, Lemma 4.4);
  \item
    ``the battle from \([1,0,k]\) has ordinal \(\omega_k\)'' is
    \(\mathrm{ord}((k))=\tau_{k+1}\) (Lemma 4.0(v)), and every step
    lowers it (Theorem 1);
  \item
    the identities \(\Phi_{(1)}(z)=2z+3\) and \(\Phi_{(2)}(0)=11\) hold.
  \end{itemize}
\item
  Working conjectures from the start of the work:

  \begin{itemize}
  \tightlist
  \item
    The composition law is proved.
  \item
    The case-A/case-B candidate structure and the lifts are Lemmas 3.1,
    3.3 and 3.4.
  \item
    The failure of the naive bound at \(\omega^2\) is confirmed (§9).
  \item
    Battles restart with counter \(0\). This is true at every step, not
    only at beeps; it is the reset discussed in §6.10.
  \item
    ``The right statement loses bounded tower levels.'' At a large
    counter no tower level is lost: \(\Phi_{(k)}\) dominates
    \(H_{\tau_{k+1}}\) at a linearly slowed argument (Theorem 6.20).
    From counter \(0\), Corollary 6.22 keeps at least
    \(\lfloor k/2\rfloor\) of the \(k+1\) levels. Whether levels are
    really lost at counter \(0\) is not decided here, and it does not
    matter: LEMMA G* allows any loss.
  \item
    \emph{Reduction to Beklemishev's worm principle or to Kirby--Paris.}
    The expansions \(Y[j]\) of Beklemishev's worm calculus are among the
    candidates (Lemma 3.1(e)). But \(R\) takes candidate \(2z+1\), which
    usually lies between two expansions, and its counter is reset.
    Beklemishev's unprovability proof of the worm principle (via
    reflection) is about the battle whose copy parameter is the step
    number, and it gives no growth bound for \(R\). No reduction was
    found in either direction. §6 uses a different mechanism: on normal
    forms, \(R\) is a greedy descent under a size budget (Proposition
    6.12, Theorem 6.14).
  \end{itemize}
\item
  Racheline's informal analysis is not used (§6.10).
\end{itemize}

\subsubsection{10.6 Flaws}\label{flaws}

No flaw was found in the process or the machine. The specification's
claims hold as stated.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Appendix A. Background: ordinals, Hardy functions, and the
classification
theorem}\label{appendix-a.-background-ordinals-hardy-functions-and-the-classification-theorem}

This appendix collects the standard material that §§4--8 use. Everything
is proved here except the classification theorem (Theorem A.13), which
is quoted from Buchholz--Wainer 1987 ({[}BW{]}, Theorem 5); §A.8 records
what that source and the corroborating source {[}Ca{]} actually say. The
labels (F1)--(F6) and the numbers ``A.\(n\)'' refer to this appendix.

\subsubsection{\texorpdfstring{A.1 Ordinals below \(\varepsilon_0\):
notation and standard
facts}{A.1 Ordinals below \textbackslash varepsilon\_0: notation and standard facts}}\label{a.1-ordinals-below-varepsilon_0-notation-and-standard-facts}

All ordinals below are \(<\varepsilon_0\). The facts in this section are
standard (ordinal arithmetic, as in any set theory or proof theory text)
and are used without proof except where a short proof is given.

\textbf{(F1) Cantor normal form.} Every \(\alpha<\varepsilon_0\) has a
unique representation
\[\alpha=\omega^{\alpha_1}+\omega^{\alpha_2}+\dots+\omega^{\alpha_r},\qquad \alpha_1\ge\alpha_2\ge\dots\ge\alpha_r,\quad r\ge0,\]
with \(r=0\) iff \(\alpha=0\). Each exponent satisfies
\(\alpha_i<\alpha\), because \(\alpha_1<\omega^{\alpha_1}\) below
\(\varepsilon_0\). So definitions and proofs may recurse on exponents.
We call \(\omega^{\alpha_r}\) the \textbf{last term} and \(\alpha_r\)
the \textbf{last exponent}. The ordinal \(\alpha\) is a
\textbf{successor} if \(r\ge1\) and \(\alpha_r=0\), and a \textbf{limit}
if \(r\ge1\) and \(\alpha_r>0\).

\textbf{(F2) Comparison.} \(\alpha<\beta\) iff the exponent sequence of
\(\alpha\) is lexicographically smaller than that of \(\beta\):
exponents are compared recursively, and a proper initial segment counts
as smaller. Also \(x\mapsto\omega^x\) is strictly increasing, and
\(\omega^{\gamma}\cdot k<\omega^{\gamma+1}\) for every finite \(k\).

\textbf{(F3) Normal sums.} Call \(\rho+\sigma\) \textbf{normal} if
\(\rho=0\), or \(\sigma=0\), or the last exponent of \(\rho\) is \(\ge\)
the first exponent of \(\sigma\). The CNF of a normal sum is the
concatenation of the two CNFs.

\textbf{(F4) Natural sum.} \(\alpha\oplus\beta\) is the ordinal whose
CNF exponents are the multiset union of those of \(\alpha\) and
\(\beta\), sorted in non-increasing order. It is commutative and
associative, \(0\) is neutral, and it is \textbf{strictly increasing in
each argument}.

\emph{Proof of the monotonicity.} For an ordinal \(\gamma\) and an
exponent value \(v\), let \(\mu_\gamma(v)\) be the number of CNF terms
of \(\gamma\) equal to \(\omega^v\). By (F2), \(\beta<\beta'\) iff, at
the largest \(v\) with \(\mu_\beta(v)\ne\mu_{\beta'}(v)\), we have
\(\mu_\beta(v)<\mu_{\beta'}(v)\). Since
\(\mu_{\alpha\oplus\beta}=\mu_\alpha+\mu_\beta\), the multiplicities of
\(\alpha\oplus\beta\) and \(\alpha\oplus\beta'\) differ at exactly the
same values \(v\) and in the same direction. \(\square\)

If \(\alpha_1\ge\dots\ge\alpha_m\), then
\(\omega^{\alpha_1}\oplus\dots\oplus\omega^{\alpha_m}=\omega^{\alpha_1}+\dots+\omega^{\alpha_m}\),
the ordinary sum.

\textbf{(F5) Norm.} Group equal exponents:
\(\alpha=\omega^{\beta_1}k_1+\dots+\omega^{\beta_s}k_s\) with
\(\beta_1>\dots>\beta_s\) and \(k_i\ge1\). Put \(N(0)=0\) and
\(N(\alpha)=\max(k_1,\dots,k_s,N(\beta_1),\dots,N(\beta_s))\), ``the
largest integer mentioned in the Cantor normal form'' (Caicedo 2007,
Def. 2.3). Then \(N(\beta+1)\le N(\beta)+1\), and every exponent and
every CNF tail of \(\alpha\) has norm \(\le N(\alpha)\).

\textbf{(F6) Towers and cofinality.} Put \(\tau_0=0\) and
\(\tau_{s+1}=\omega^{\tau_s}\), so \(\tau_1=1\), \(\tau_2=\omega\),
\(\tau_3=\omega^\omega\), and so on. Then \(\tau_s<\tau_{s+1}\) and
\(\varepsilon_0=\sup_s\tau_s\). Define the height \(\mathrm{ht}(0)=0\)
and \(\mathrm{ht}(\alpha)=1+\mathrm{ht}(\alpha_1)\), where \(\alpha_1\)
is the leading exponent. Then \(\alpha<\tau_{\mathrm{ht}(\alpha)+1}\).

\emph{Proof.} By induction on height. The case \(0<\tau_1\) is clear.
For \(\alpha>0\), \(\mathrm{ht}(\alpha_1)=\mathrm{ht}(\alpha)-1\), so
\(\alpha_1<\tau_{\mathrm{ht}(\alpha)}\) by induction. Hence
\(\alpha<\omega^{\alpha_1+1}\le\omega^{\tau_{\mathrm{ht}(\alpha)}}=\tau_{\mathrm{ht}(\alpha)+1}\).
\(\square\)

So \textbf{every \(\beta<\varepsilon_0\) lies below \(\tau_s\) for all
sufficiently large \(s\).}

\subsubsection{A.2 Fundamental sequences, in the Buchholz--Wainer
convention}\label{a.2-fundamental-sequences-in-the-buchholzwainer-convention}

\textbf{Definition A.1.} For \(\alpha<\varepsilon_0\) and
\(n\in\mathbb N\), define \(\alpha[n]\) from the CNF of \(\alpha\).
Write \(\alpha=\rho+\omega^{\delta}\), where \(\omega^\delta\) is the
last CNF term and \(\rho\) the sum of the earlier terms.
\[\alpha[n]=\begin{cases}0 & \alpha=0,\\ \rho & \delta=0\ \ (\alpha\text{ a successor}),\\ \rho+\omega^{\gamma}\cdot(n+1) & \delta=\gamma+1,\\ \rho+\omega^{\delta[n]} & \delta\text{ a limit}.\end{cases}\]
This is the convention of Buchholz--Wainer (1987, p.~180). They write
\(\alpha=\omega^{\beta_k}+\dots+\omega^{\beta_1}+\omega^{\beta_0}\) and,
for limit \(\alpha\), set
\(\alpha_n=\omega^{\beta_k}+\dots+\omega^{\beta_1}+\omega^{\gamma}(n+1)\)
if \(\beta_0=\gamma+1\), and
\(\alpha_n=\omega^{\beta_k}+\dots+\omega^{\beta_1}+\omega^{(\beta_0)_n}\)
if \(\beta_0\) is a limit. Their example (p.~181): \emph{``ω is assigned
the fundamental sequence 1 \textless{} 2 \textless{} 3 \textless{}
\ldots{}''}, so \(\omega[n]=n+1\). BW define \(\alpha_n\) only for
limits. Extending it by \((\rho+1)[n]=\rho\) and \(0[n]=0\) is how BW's
descent relation (Definition 1, ``\(\gamma_{i+1}=\gamma_i-1\) if
\(\gamma_i\) is a successor'') and their Hardy recursion treat
successors. \textbf{This is the only convention used in this document.}

\textbf{Lemma A.2.} Let \(\alpha,\sigma,\mu<\varepsilon_0\) and
\(n\in\mathbb N\).

\begin{itemize}
\tightlist
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    If \(\alpha>0\) then \(\alpha[n]<\alpha\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    If \(\sigma>0\) and \(\sigma[n]>0\), the leading exponent of
    \(\sigma[n]\) is at most the leading exponent of \(\sigma\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    If \(\mu+\sigma\) is normal (F3) and \(\sigma>0\), then
    \((\mu+\sigma)[n]=\mu+\sigma[n]\), and \(\mu+\sigma[n]\) is again
    normal.
  \end{enumerate}
\end{itemize}

\emph{Proof.} (a) Induction on \(\alpha\). For a successor,
\(\rho<\rho+1\). If \(\delta=\gamma+1\), then
\(\omega^\gamma\cdot(n+1)<\omega^{\gamma+1}\) (F2), and left addition by
\(\rho\) is strictly increasing. If \(\delta\) is a limit, then
\(\delta<\omega^\delta\le\alpha\), so the induction hypothesis gives
\(\delta[n]<\delta\), hence \(\omega^{\delta[n]}<\omega^\delta\). (b) If
\(\sigma\) has at least two CNF terms, \(\sigma[n]\) changes only the
last one, so the leading term is kept. If \(\sigma=\omega^\delta\) is a
single term, \(\sigma[n]\) is \(0\), or \(\omega^\gamma\cdot(n+1)\) with
\(\gamma<\delta\), or \(\omega^{\delta[n]}\) with \(\delta[n]<\delta\)
by (a). (c) Write \(\sigma=\sigma'+\omega^\delta\) (last term). By (F3)
the CNF of \(\mu+\sigma\) is that of \(\mu\) followed by that of
\(\sigma\). So its last term is \(\omega^\delta\) and the rest is
\(\mu+\sigma'\). Apply the definition to \(\mu+\sigma\) and to
\(\sigma\), in the same one of the three nonzero cases: the result is
\(\mu+\sigma'+(\text{same replacement})=\mu+\sigma[n]\). Normality of
\(\mu+\sigma[n]\) follows from (b). \(\square\)

\subsubsection{A.3 Hardy and fast-growing functions (Buchholz--Wainer
1987,
p.~181)}\label{a.3-hardy-and-fast-growing-functions-buchholzwainer-1987-p.-181}

\[H_0(x)=x,\qquad H_{\alpha+1}(x)=H_\alpha(x+1),\qquad H_\lambda(x)=H_{\lambda[x]}(x)\ \ (\lambda\text{ a limit}).\]
\[F_0(x)=x+1,\qquad F_{\alpha+1}(x)=F_\alpha^{\,x+1}(x),\qquad F_\lambda(x)=F_{\lambda[x]}(x)\ \ (\lambda\text{ a limit}).\]
Here \(F_\alpha^{\,x+1}\) is the \((x+1)\)-fold iterate. These are
verbatim BW's definitions with their fundamental sequences
\(\lambda_n=\lambda[n]\). They are well defined by transfinite
recursion, since \(\lambda[x]<\lambda\) (Lemma A.2(a)). Examples:
\(H_k(x)=x+k\) for finite \(k\), \(H_\omega(x)=H_{x+1}(x)=2x+1=F_1(x)\),
and \(F_2(x)=2^{x+1}(x+1)-1\).

\textbf{Reachability.} For \(y\in\mathbb N\) write
\(\alpha\Rightarrow_y\beta\) if there is a chain
\(\alpha=\gamma_0,\gamma_1,\dots,\gamma_r=\beta\) (\(r\ge0\)) with
\(\gamma_i>0\) and \(\gamma_{i+1}=\gamma_i[y]\) for all \(i<r\). The
chain strictly decreases (Lemma A.2(a)), and \(\Rightarrow_y\) is
reflexive and transitive. For \(\beta<\alpha\) this is BW's relation
\(\beta<_y\alpha\) (BW Definition 1: \(\gamma_{i+1}=\gamma_i-1\) at
successors and \((\gamma_i)_y\) at limits). Note that
\(\alpha\Rightarrow_y0\) for every \(\alpha\) and \(y\).

\subsubsection{A.4 Two ordinal lemmas}\label{a.4-two-ordinal-lemmas}

\textbf{Lemma A.3 (passing through a prefix).} If \(\mu+\sigma\) is a
normal sum, then \(\mu+\sigma\Rightarrow_q\mu\) for every \(q\).

\emph{Proof.} Let \(\sigma_0=\sigma\) and \(\sigma_{i+1}=\sigma_i[q]\)
while \(\sigma_i>0\). This sequence strictly decreases, so some
\(\sigma_r=0\). By Lemma A.2(c), applied repeatedly (each
\(\mu+\sigma_i\) is again normal), the chain
\(\mu+\sigma_0,\ \mu+\sigma_1,\dots,\mu+\sigma_r=\mu\) is a
\(\Rightarrow_q\)-chain. \(\square\)

\textbf{Lemma A.4 (exponent lifting).} If \(\rho+\omega^\beta\) is
normal and \(\beta\Rightarrow_q\beta'\), then
\(\rho+\omega^{\beta}\Rightarrow_q\rho+\omega^{\beta'}\).

\emph{Proof.} It suffices to treat one step, \(\beta'=\beta[q]\) with
\(\beta>0\). Every ordinal in the chain is \(\le\beta\), so each
\(\rho+\omega^{\beta_i}\) stays normal; then compose the steps. If
\(\beta\) is a limit, Definition A.1 gives
\((\rho+\omega^\beta)[q]=\rho+\omega^{\beta[q]}\) in one step. If
\(\beta=\gamma+1\), then \(\beta[q]=\gamma\), and the first step gives
\((\rho+\omega^{\gamma+1})[q]=\rho+\omega^\gamma\cdot(q+1)\). For
\(j=q,q-1,\dots,1\) the sum
\(\rho+\omega^\gamma\cdot(j+1)=(\rho+\omega^\gamma\cdot j)+\omega^\gamma\)
is normal, so Lemma A.3 gives
\(\rho+\omega^\gamma\cdot(j+1)\Rightarrow_q\rho+\omega^\gamma\cdot j\).
Chaining these ends at \(\rho+\omega^\gamma=\rho+\omega^{\beta[q]}\).
\(\square\)

\textbf{Lemma A.5 (consecutive terms of a fundamental sequence).} For
every limit \(\lambda\) and all \(n,q\in\mathbb N\):
\(\lambda[n+1]\Rightarrow_q\lambda[n]\).

\emph{Proof.} Induction on \(\lambda\). Write
\(\lambda=\rho+\omega^\delta\) with \(\delta>0\) (last term).

\begin{itemize}
\tightlist
\item
  \(\delta=\gamma+1\). Then
  \(\lambda[n+1]=\rho+\omega^\gamma\cdot(n+2)=\big(\rho+\omega^\gamma\cdot(n+1)\big)+\omega^\gamma\),
  a normal sum. By Lemma A.3 it reaches
  \(\rho+\omega^\gamma\cdot(n+1)=\lambda[n]\).
\item
  \(\delta\) a limit. Then \(\lambda[n+1]=\rho+\omega^{\delta[n+1]}\)
  and \(\lambda[n]=\rho+\omega^{\delta[n]}\), and both sums are normal,
  since \(\delta[n],\delta[n+1]<\delta\). As \(\delta<\lambda\), the
  induction hypothesis gives \(\delta[n+1]\Rightarrow_q\delta[n]\);
  apply Lemma A.4. \(\square\)
\end{itemize}

\subsubsection{A.5 Monotonicity of Hardy
functions}\label{a.5-monotonicity-of-hardy-functions}

\textbf{Lemma A.6 (strict monotonicity).} For every
\(\alpha<\varepsilon_0\) and every \(x\): \(H_\alpha(x)<H_\alpha(x+1)\).
(This is BW Theorem 1(i), \emph{``H\_α is strictly increasing''}; we
prove it here in the convention used.)

\emph{Proof.} Induction on \(\alpha\). Assume the claim for all
\(\gamma<\alpha\). We first record:

\begin{quote}
\((\ast)\) If \(\gamma_0,\gamma_1,\dots,\gamma_r\) is a
\(\Rightarrow_y\)-chain with \(\gamma_0<\alpha\), then
\(H_{\gamma_r}(y)\le H_{\gamma_0}(y)\).
\end{quote}

Each step satisfies \(H_{\gamma_{i+1}}(y)\le H_{\gamma_i}(y)\). If
\(\gamma_i=\delta+1\) is a successor, then
\(\gamma_{i+1}=\delta<\alpha\), so
\(H_{\gamma_{i+1}}(y)=H_\delta(y)<H_\delta(y+1)=H_{\gamma_i}(y)\) by the
induction hypothesis. If \(\gamma_i\) is a limit, then
\(H_{\gamma_{i+1}}(y)=H_{\gamma_i[y]}(y)=H_{\gamma_i}(y)\) by
definition.

Now the three cases. For \(\alpha=0\): \(x<x+1\). For
\(\alpha=\beta+1\):
\(H_\alpha(x)=H_\beta(x+1)<H_\beta(x+2)=H_\alpha(x+1)\). For a limit
\(\alpha=\lambda\):
\[H_\lambda(x)=H_{\lambda[x]}(x)<H_{\lambda[x]}(x+1)\le H_{\lambda[x+1]}(x+1)=H_\lambda(x+1).\]
The strict inequality is the induction hypothesis for
\(\lambda[x]<\lambda\). The weak inequality is \((\ast)\) with
\(y=x+1\), applied to the chain
\(\lambda[x+1]\Rightarrow_{x+1}\lambda[x]\) from Lemma A.5; it starts at
\(\lambda[x+1]<\lambda\). \(\square\)

\textbf{Corollary A.7 (Hardy functions decrease along descents).} If
\(\alpha\Rightarrow_y\beta\), then \(H_\beta(y)\le H_\alpha(y)\).

\emph{Proof.} The argument for \((\ast)\), now using Lemma A.6 for all
ordinals. \(\square\)

\subsubsection{A.6 Relation to the fast-growing
hierarchy}\label{a.6-relation-to-the-fast-growing-hierarchy}

\textbf{Lemma A.8.} (a) If \(\alpha+\gamma\) is a normal sum, then
\(H_{\alpha+\gamma}(x)=H_\alpha(H_\gamma(x))\). (b)
\(H_{\omega^\alpha}=F_\alpha\) for every \(\alpha<\varepsilon_0\).

BW state both on p.~181: \emph{``H\_\{α+γ\} = H\_α ∘ H\_γ''}, for
\(\gamma<\omega^{\beta_0+1}\) where \(\beta_0\) is the last exponent of
\(\alpha\) (exactly normality), \emph{``and hence for every α
\textless{} ε₀, H\_\{ω\^{}α\} = F\_α''}.

\emph{Proof.} (a) Induction on \(\gamma\). The case \(\gamma=0\) is
trivial. Successor, \(\gamma=\delta+1\): the sum \(\alpha+\delta\) is
again normal, since \(\delta\) and \(\delta+1\) have the same leading
exponent when \(\delta>0\). So
\(H_{\alpha+\delta+1}(x)=H_{\alpha+\delta}(x+1)=H_\alpha(H_\delta(x+1))=H_\alpha(H_{\delta+1}(x))\).
Limit: by Lemma A.2(c), \((\alpha+\gamma)[x]=\alpha+\gamma[x]\), again
normal, so
\(H_{\alpha+\gamma}(x)=H_{\alpha+\gamma[x]}(x)=H_\alpha(H_{\gamma[x]}(x))=H_\alpha(H_\gamma(x))\).
(b) Induction on \(\alpha\). \(H_{\omega^0}(x)=H_1(x)=x+1=F_0(x)\). For
\(\alpha=\beta+1\): \(\omega^{\beta+1}[x]=\omega^\beta\cdot(x+1)\),
which is a normal sum of \(x+1\) copies of \(\omega^\beta\), so by (a)
\(H_{\omega^{\beta+1}}(x)=H_{\omega^\beta}^{\,x+1}(x)=F_\beta^{\,x+1}(x)=F_{\beta+1}(x)\).
For a limit \(\alpha\): \(\omega^\alpha[x]=\omega^{\alpha[x]}\), so
\(H_{\omega^\alpha}(x)=H_{\omega^{\alpha[x]}}(x)=F_{\alpha[x]}(x)=F_\alpha(x)\).
\(\square\)

\subsubsection{A.7 The norm lemma, the classification theorem, and the
bridge from first-order
PA}\label{a.7-the-norm-lemma-the-classification-theorem-and-the-bridge-from-first-order-pa}

Recall \(N(\cdot)\) from (F5).

\textbf{Lemma A.9 (gap lemma).} If \(\lambda\) is a limit,
\(\beta<\lambda\) and \(N(\beta)\le n\), then \(\beta<\lambda[n]\).

\emph{Proof.} Induction on \(\lambda\). Write
\(\lambda=\rho+\omega^\delta\), \(\delta>0\) (last term), so
\(\lambda[n]=\rho+(\omega^\delta)[n]\) by Lemma A.2(c), with
\((\omega^\delta)[n]\) defined by Definition A.1 for the single term
\(\omega^\delta\). If \(\beta<\rho\), then \(\beta<\rho\le\lambda[n]\).
Otherwise \(\rho\le\beta<\rho+\omega^\delta\). Compare CNFs (F2): the
CNF of \(\beta\) must begin with the CNF of \(\rho\). At a first
difference inside \(\rho\)'s terms, \(\beta\) would be either \(<\rho\)
or \(>\lambda\). So \(\beta=\rho+\beta'\), where \(\beta'\) is the
remaining CNF tail. Then \(\beta'<\omega^\delta\), so every exponent of
\(\beta'\) is \(<\delta\), and \(N(\beta')\le N(\beta)\le n\). Left
addition is strictly increasing, so it suffices to show
\(\beta'<(\omega^\delta)[n]\).

\begin{itemize}
\tightlist
\item
  \(\delta=\gamma+1\): \((\omega^\delta)[n]=\omega^\gamma\cdot(n+1)\).
  All exponents of \(\beta'\) are \(\le\gamma\), and the coefficient of
  \(\omega^\gamma\) in \(\beta'\) is some \(j\le N(\beta')\le n\)
  (possibly \(j=0\)). So \(\beta'=\omega^\gamma\cdot j+\beta''\) with
  \(\beta''<\omega^\gamma\), and
  \(\beta'<\omega^\gamma\cdot(j+1)\le\omega^\gamma\cdot(n+1)\).
\item
  \(\delta\) a limit: \((\omega^\delta)[n]=\omega^{\delta[n]}\). If
  \(\beta'=0\) we are done. Otherwise its leading exponent \(\beta'_1\)
  satisfies \(\beta'_1<\delta\) and \(N(\beta'_1)\le n\). The induction
  hypothesis for the limit \(\delta<\lambda\) gives
  \(\beta'_1<\delta[n]\). Hence
  \(\beta'<\omega^{\beta'_1+1}\le\omega^{\delta[n]}\). \(\square\)
\end{itemize}

(This is where BW's convention \(\omega[n]=n+1\) matters: \(\beta=n\)
has \(N(\beta)=n\) and \(n<\omega[n]\). In the convention
\(\{\omega\}(n)=n\) the inequality would only be \(\le\).)

\textbf{Lemma A.10 (norm lemma).} If \(\beta<\alpha<\varepsilon_0\) and
\(N(\beta)\le n\), then \(\alpha\Rightarrow_n\beta\). \textbf{The
threshold \(N(\beta)\) does not depend on \(\alpha\).}

\emph{Proof.} Induction on \(\alpha\). If \(\alpha=\gamma+1\), then
\(\alpha[n]=\gamma\ge\beta\). Either \(\gamma=\beta\) (one step), or
\(\beta<\gamma\) and the induction hypothesis gives
\(\gamma\Rightarrow_n\beta\). If \(\alpha\) is a limit, Lemma A.9 gives
\(\beta<\alpha[n]<\alpha\); the induction hypothesis gives
\(\alpha[n]\Rightarrow_n\beta\), so \(\alpha\Rightarrow_n\beta\).
(\(\alpha=0\) cannot occur.) \(\square\)

\textbf{Corollary A.11.} If \(\beta<\alpha\) and \(y\ge N(\beta)\), then
\(H_\beta(y)\le H_\alpha(y)\).

\emph{Proof.} Lemma A.10 with \(n=y\), then Corollary A.7. \(\square\)

Ketonen--Solovay, Kirby--Paris and Caicedo use similar
``norm''/``\(\to_n\)'' lemmas (Caicedo Lemma 2.7 and §3; BW Lemma 1,
second part). BW's version gives, for each fixed \(\lambda\),
\emph{some} threshold \(k\) with \(\beta<_n\lambda\) for all \(n\ge k\),
and that threshold may depend on \(\lambda\). In §6 the ordinals being
compared change from battle to battle, so we need the uniform threshold
\(N(\beta)\) of Lemma A.10.

\textbf{Definition A.12 (BW 1987, Definition 3).} A function
\(F:\mathbb N^k\to\mathbb N\) is \textbf{provably computable in PA} if
there are elementary functions \(V,T\) such that (i) for all arguments
\emph{``F(n₁,\ldots,n\_k) = V(least m such that T(n₁,\ldots,n\_k,m) =
0)''}, and (ii) the sentence
\(\forall x_1\cdots\forall x_k\,\exists y\,(T(x_1,\dots,x_k,y)=0)\) is a
theorem of PA. (The elementary functions are the Kalmár-elementary ones,
BW Definition 2.)

\textbf{Theorem A.13 (Wainer 1970; proof in Buchholz--Wainer 1987,
Theorem 5).} \emph{``Every function provably computable in PA is
elementary in some F\_α for α \textless{} ε₀, and is therefore majorised
by F\_\{α+1\}.''}

We use only the weakest reading of ``majorised'': there is \(x_0\) with
\(F(x)\le F_{\alpha+1}(x)\) for all \(x\ge x_0\). By Lemma A.8(b),
\(F_{\alpha+1}=H_{\omega^{\alpha+1}}\). So \textbf{every function
provably computable in PA is eventually bounded by some \(H_\beta\) with
\(\beta<\varepsilon_0\).}

\emph{Independent confirmation in another convention.} Caicedo (2007,
Theorem 1.9, credited to Wainer 1970) states: \emph{``any recursive f
provably total in PA is eventually dominated by some f\_α, α \textless{}
ε₀''}. Caicedo's \(f_\alpha\) satisfies
\(H_{\omega^\alpha}(n)=f_\alpha(n+1)-1\) (his Theorem 1.14(1)). His
\(H_\alpha\) coincides with BW's: his Def. 1.13 sets
\(H_\lambda(n)=H_{d(\lambda,n+1)}(n)\), where \(d\) is the Kirby--Paris
operation, which at argument \(n+1\) replaces a last term
\(\omega^{\gamma+1}\) by \(n+1\) copies of \(\omega^\gamma\) ({[}KP{]}
p.~289); so \(d(\lambda,n+1)=\lambda[n]\), by induction on \(\lambda\)
through the cases of Definition A.1. This confirmation is not used in
any proof. Hence
\(f_\alpha(m)=H_{\omega^\alpha}(m-1)+1\le H_{\omega^\alpha}(m)\) for
\(m\ge1\) by Lemma A.6, and the conclusion is the same.

\emph{On the formal system.} BW formalize PA in a Tait-style calculus
whose language has a function symbol for every elementary function
(prime formulas \(f(t_1,\dots,t_n)=t_{n+1}\)). Lemma A.14 shows that a
\(\Pi_2\) theorem of ordinary first-order PA (language \(0,S,+,\times\))
yields a function that is provably computable in BW's sense, and that is
all the proofs of Theorems 2 and 3 need.

\textbf{Lemma A.14 (from first-order PA to Buchholz--Wainer's
formalization).} Let \(\theta(x,y)\) be a \(\Delta_0\) formula of the
language \(\{0,S,+,\times\}\), and let \(\chi_\theta(x,y)=0\) if
\(\theta(x,y)\) holds and \(\chi_\theta(x,y)=1\) otherwise. If PA
\(\vdash\forall x\,\exists y\,\theta(x,y)\), then for every elementary
function \(V\), the function
\(x\mapsto V(\text{least }y\text{ with }\theta(x,y))\) is provably
computable in PA in the sense of Definition A.12, with
\(T=\chi_\theta\).

\emph{Proof.} Write PA\(_{\rm BW}\) for BW's formal system ({[}BW{]}
§2). It is a Tait-style calculus with cut. Its prime formulas are
\(f(t_1,\dots,t_n)=t_{n+1}\) and their negations, for every elementary
\(f\), with terms built from variables, \(0\) and \(S\). Its axioms are
the equality axioms (=), the successor axioms (S), the axioms (f)
(\emph{``defining equations for each elementary function f''}), and
induction axioms for every formula.

\emph{Reading of (f).} BW do not list the equations in (f) explicitly.
We read (f) the natural way: there is one function symbol for each
elementary \emph{definition} in the sense of BW Definition 2 (a term
built from the initial functions by composition, bounded sums and
bounded products), and (f) contains the recursion equations of that
definition. In particular the symbol for \(\chi_\theta\) below comes
with the recursion equations of the bounded sums and products from which
it is built. Under a purely extensional reading (one symbol per
function, with some unspecified defining equations) step 3 could fail,
since two definitions of the same function may agree only by a true
\(\Pi_1\) fact that PA does not prove. We adopt the natural reading. It
is harmless for Theorem 5, because in BW's proof the (f)-axioms enter
only through their numerical instances: in the proof of their Embedding
Lemma 2, part (ii), BW write \emph{``The result follows immediately when
Γ is an elementary axiom because, on substitution of numerals for the
free variables, we obtain a true cepf''} ({[}BW{]} p.~188; ``cepf'' is
BW's abbreviation for \emph{closed elementary prime formula}, p.~187).
So any true defining equations may be used.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(\chi_\theta\) is elementary.} This goes by induction on
  \(\theta\), writing \(\dot-\) for modified subtraction:

  \begin{itemize}
  \tightlist
  \item
    an atomic formula \(t_1=t_2\) (the \(t_i\) are polynomials, hence
    elementary) has
    \(\chi=1\dot-\big(1\dot-((t_1\dot-t_2)+(t_2\dot-t_1))\big)\);
  \item
    \(\chi_{\neg\varphi}=1\dot-\chi_\varphi\),
    \(\chi_{\varphi\wedge\psi}=1\dot-(1\dot-(\chi_\varphi+\chi_\psi))\),
    and \(\chi_{\varphi\vee\psi}=\chi_\varphi\cdot\chi_\psi\);
  \item
    \(\chi_{\exists z\le t\,\varphi}=\prod_{z\le t}\chi_\varphi\) and
    \(\chi_{\forall z\le t\,\varphi}=1\dot-\big(1\dot-\sum_{z\le t}\chi_\varphi\big)\).
  \end{itemize}

  Only addition, modified subtraction, bounded sums and products, and
  composition are used. These are the closure operations of BW
  Definition 2.
\item
  \emph{PA\(_{\rm BW}\) proves every theorem of PA, after unnesting.}
  Both \(+\) and \(\times\) are elementary. For \(\times\) take the
  definition \(x\cdot y=\sum_{i<y}x\), whose defining equations are
  \(x\cdot0=0\) and \(x\cdot Sy=x\cdot y+x\). A formula of PA becomes a
  formula of PA\(_{\rm BW}\) once nested terms are eliminated in the
  usual way; for example, \((x+y)\cdot z=w\) becomes
  \(\exists u\,(x+y=u\wedge u\cdot z=w)\). Under this translation every
  axiom of PA is a theorem of PA\(_{\rm BW}\):

  \begin{itemize}
  \tightlist
  \item
    the successor axioms are the axioms (S);
  \item
    the recursion equations of \(+\) and \(\times\) are defining
    equations (f) (BW, p.~183, list those for addition, including
    functionality);
  \item
    each induction axiom of PA becomes an instance of BW's induction
    scheme 3), which covers every formula.
  \end{itemize}

  The logical part is covered because the Tait calculus with cut derives
  every valid first-order sequent (completeness of the Tait calculus; BW
  base their treatment on Tait 1968), and modus ponens is simulated by
  cut. Hence the translation of every theorem of PA is a theorem of
  PA\(_{\rm BW}\).
\item
  \emph{PA\(_{\rm BW}\vdash\forall x\,\forall y\,\big(\theta^\circ(x,y)\leftrightarrow\chi_\theta(x,y)=0\big)\),
  where \(\theta^\circ\) is the unnested \(\theta\).} The proof is by
  induction on the construction of \(\theta\). The atomic and
  propositional cases follow from the defining equations of \(+\),
  \(\cdot\) and \(\dot-\) by inductions inside PA\(_{\rm BW}\). For a
  bounded existential quantifier, prove
  \(\forall b\,\big((\exists z\le b\,\varphi)\leftrightarrow\prod_{z\le b}\chi_\varphi=0\big)\)
  by induction on \(b\), using two facts:

  \begin{itemize}
  \tightlist
  \item
    the defining equations \(\prod_{z\le0}\chi_\varphi=\chi_\varphi(0)\)
    and
    \(\prod_{z\le b+1}\chi_\varphi=\big(\prod_{z\le b}\chi_\varphi\big)\cdot\chi_\varphi(b+1)\);
  \item
    \(u\cdot v=0\leftrightarrow(u=0\vee v=0)\), which is provable by
    induction.
  \end{itemize}

  The bounded universal case is the same, with sums.
\end{enumerate}

Now suppose PA \(\vdash\forall x\,\exists y\,\theta\). Step 2 gives
PA\(_{\rm BW}\vdash\forall x\,\exists y\,\theta^\circ\). Step 3 then
gives PA\(_{\rm BW}\vdash\forall x\,\exists y\,(\chi_\theta(x,y)=0)\),
which is condition (ii) of Definition A.12 with \(T=\chi_\theta\).
Condition (i) holds by the definition of the function. \(\square\)

Steps 2 and 3 are routine formalization. They are given at the usual
textbook level of detail, not symbol by symbol (§10.3).

\subsubsection{A.8 Sources: what they say, and how their conventions
match}\label{a.8-sources-what-they-say-and-how-their-conventions-match}

Each source below was opened and checked, as stated. Quotations are
short excerpts.

\textbf{{[}BW{]} W. Buchholz and S. Wainer, ``Provably computable
functions and the fast growing hierarchy'', in: S. G. Simpson (ed.),
\emph{Logic and Combinatorics}, Contemporary Mathematics 65, AMS, 1987,
pp.~179--198.} Read from a scan on LMU's open-access server
(epub.ub.uni-muenchen.de/3843); pp.~179--182 and 193--197 were checked
against the page images.

\begin{itemize}
\tightlist
\item
  Fundamental sequences, p.~180: for
  \(\alpha=\omega^{\beta_k}+\dots+\omega^{\beta_0}\) a limit,
  \(\alpha_n\) replaces the last term by \(\omega^\gamma(n+1)\) if
  \(\beta_0=\gamma+1\), and by \(\omega^{(\beta_0)_n}\) if \(\beta_0\)
  is a limit. Example, p.~181: \emph{``ω is assigned the fundamental
  sequence 1 \textless{} 2 \textless{} 3 \textless{} \ldots{}''}. This
  is Definition A.1.
\item
  Hierarchies, p.~181: \(F_0(n)=n+1\),
  \(F_{\alpha+1}(n)=F_\alpha^{n+1}(n)\),
  \(F_\alpha(n)=F_{\alpha_n}(n)\); \(H_0(n)=n\), \emph{``H\_\{α+1\}(n) =
  H\_α(n + 1)''}, \(H_\alpha(n)=H_{\alpha_n}(n)\) for limits. Also
  \emph{``H\_\{α+γ\} = H\_α ∘ H\_γ''} (for normal sums) and
  \emph{``H\_\{ω\^{}α\} = F\_α''}. These are the definitions of §A.3 and
  Lemma A.8.
\item
  Theorem 1(i), p.~182: \emph{``H\_α is strictly increasing''}. Lemma
  A.6 reproves it.
\item
  Definition 3, pp.~183--184 (provably computable):
  \(F(\vec n)=V(\text{least }m\text{ with }T(\vec n,m)=0)\) with \(V,T\)
  elementary and \(\forall\vec x\,\exists y\,(T(\vec x,y)=0)\) a theorem
  of PA. This is Definition A.12.
\item
  Theorem 5, p.~193: \emph{``Every function provably computable in PA is
  elementary in some F\_α''} (for \(\alpha<\varepsilon_0\)), \emph{``and
  is therefore majorised by F\_\{α+1\}''}. This is Theorem A.13, the key
  external input.
\item
  Theorem 6 and its proof, pp.~196--197: Cichon's proof of Goodstein
  independence. It argues exactly as §7 does: the Goodstein function
  \emph{``would be provably computable in PA''}, which contradicts
  Theorem 5.
\item
  History, p.~179: result I \emph{``goes back to Kreisel {[}1952{]}''}.
  BW credit Schwichtenberg 1971 and Wainer 1970/72 with the
  characterization by the fast-growing hierarchy below
  \(\varepsilon_0\).
\item
  \textbf{Convention match.} Exact. {[}BW{]} is the only convention used
  in this document.
\end{itemize}

\textbf{{[}Ca{]} A. E. Caicedo, ``Goodstein's function'', Revista
Colombiana de Matemáticas 41(2) (2007) 381--391.} Read from the
journal's PDF (revistas.unal.edu.co).

\begin{itemize}
\tightlist
\item
  Theorem 1.9, credited to Wainer {[}16{]} = Wainer 1970: \emph{``any
  recursive f provably total in PA is eventually dominated by some f\_α,
  α \textless{} ε₀''}.
\item
  Definition 1.13: \(H_\alpha(n)=H_{d(\alpha,n+1)}(n)\) for limit
  \(\alpha\), where \(d\) is the KP/KS fundamental sequence. So his
  \(H_\alpha\) equals the {[}BW{]} \(H_\alpha\). Theorem 1.14(1):
  \(H_{\omega^\alpha}(n)=f_\alpha(n+1)-1\).
\item
  Definition 2.3: \(N(\alpha)\) is \emph{``the largest integer mentioned
  in the Cantor normal form''}. This is (F5).
\item
  \textbf{Use.} An independent confirmation of Theorem A.13 in a second
  convention (§A.7), and the source of the norm \(N\).
\end{itemize}

\textbf{{[}Aa{]} S. Aaronson, ``The Busy Beaver Frontier'', ECCC
TR20-115 (2020), §5.10.} Read from the PDF on the author's site.

\begin{itemize}
\tightlist
\item
  A beeping machine \emph{``emits a `beep' as it exits a certain
  designated state''}. Deciding whether \(M\) beeps finitely often
  \emph{``is complete for Σ2''}. The bbchallenge wiki (BBB page):
  \emph{``A TM quasihalts if it beeps only a finite number of times.''}
\item
  \textbf{Use.} Definitions in §§1--2, and Corollary 8.1.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{Appendix B. The machine
\(M_{51}\)}{Appendix B. The machine M\_\{51\}}}\label{appendix-b.-the-machine-m_51}

51 states, 2 symbols (0 is blank), start state 30, beep state 50. Each
entry is the symbol written, the head move (L or R) and the next state.
This is Racheline's 51-state table with one change: state 50 reading 1,
a halt in the original, is \texttt{0L48}. Every one of the 102 entries
is defined, so the machine never halts. (File \texttt{beeper51.txt}; the
Rocq file \texttt{Machine51.v} is generated from it, §2.2.)

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
state & read 0 & read 1 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & \texttt{1L0} & \texttt{0L1} \\
1 & \texttt{1L0} & \texttt{1R2} \\
2 & \texttt{1L2} & \texttt{0L4} \\
3 & \texttt{0L10} & \texttt{1L4} \\
4 & \texttt{0L3} & \texttt{0L5} \\
5 & \texttt{1L4} & \texttt{1R6} \\
6 & \texttt{1L7} & \texttt{0L15} \\
7 & \texttt{0L8} & \texttt{1L7} \\
8 & \texttt{0L9} & \texttt{1L7} \\
9 & \texttt{1R11} & \texttt{1L9} \\
10 & \texttt{0L20} & \texttt{0L17} \\
11 & \texttt{0R12} & \texttt{1R11} \\
12 & \texttt{0R13} & \texttt{1R13} \\
13 & \texttt{1L14} & \texttt{1R12} \\
14 & \texttt{0L6} & \texttt{1L10} \\
15 & \texttt{0L16} & \texttt{1L16} \\
16 & \texttt{1L20} & \texttt{1L15} \\
17 & \texttt{0L18} & \texttt{1L18} \\
18 & \texttt{1R19} & \texttt{1L17} \\
19 & \texttt{1L19} & \texttt{1L20} \\
20 & \texttt{0L50} & \texttt{0L21} \\
21 & \texttt{0R43} & \texttt{0L9} \\
22 & \texttt{0R22} & \texttt{1R23} \\
23 & \texttt{1R26} & \texttt{0L24} \\
24 & \texttt{1L25} & \texttt{0L24} \\
25 & \texttt{1R25} & \texttt{1R22} \\
26 & \texttt{0R50} & \texttt{0R27} \\
27 & \texttt{1R26} & \texttt{1L35} \\
28 & \texttt{0R29} & \texttt{0R30} \\
29 & \texttt{0L4} & \texttt{1R28} \\
30 & \texttt{1L31} & \texttt{1L0} \\
31 & \texttt{0L32} & \texttt{1L33} \\
32 & \texttt{0L33} & \texttt{1L31} \\
33 & \texttt{0L34} & \texttt{0L35} \\
34 & \texttt{0L37} & \texttt{1L33} \\
35 & \texttt{1R36} & \texttt{1R38} \\
36 & \texttt{0R37} & \texttt{1R28} \\
37 & \texttt{0L29} & \texttt{1R36} \\
38 & \texttt{1R38} & \texttt{1R39} \\
39 & \texttt{0R38} & \texttt{1R40} \\
40 & \texttt{0R41} & \texttt{1L42} \\
41 & \texttt{1L49} & \texttt{1R40} \\
42 & \texttt{1R36} & \texttt{0L42} \\
43 & \texttt{0R44} & \texttt{1R44} \\
44 & \texttt{1L45} & \texttt{1R43} \\
45 & \texttt{0L46} & \texttt{1L46} \\
46 & \texttt{0R22} & \texttt{1L45} \\
47 & \texttt{1L41} & \texttt{1L47} \\
48 & \texttt{0L47} & \texttt{0L49} \\
49 & \texttt{1L22} & \texttt{1L48} \\
50 & \texttt{0L48} & \texttt{0L48} \\
\end{longtable}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{References}\label{references}

\begin{itemize}
\tightlist
\item
  {[}Aa{]} S. Aaronson, \emph{The Busy Beaver Frontier}, ECCC Technical
  Report TR20-115, 2020.
  \url{https://www.scottaaronson.com/papers/bb.pdf}
\item
  {[}BW{]} W. Buchholz, S. Wainer, \emph{Provably computable functions
  and the fast growing hierarchy}, in: S. G. Simpson (ed.), Logic and
  Combinatorics, Contemp. Math. 65, AMS, 1987, 179--198.
  \url{https://epub.ub.uni-muenchen.de/3843/1/3843.pdf}
\item
  {[}Ca{]} A. E. Caicedo, \emph{Goodstein's function}, Rev.~Colombiana
  Mat. 41(2) (2007) 381--391.
  \url{https://revistas.unal.edu.co/index.php/recolma/article/view/94926}
\item
  {[}Ci{]} E. A. Cichon, \emph{A short proof of two recently discovered
  independence results using recursion theoretic methods}, Proc. AMS 87
  (1983) 704--706.
  \url{https://doi.org/10.1090/S0002-9939-1983-0687646-0}
\item
  {[}KP{]} L. Kirby, J. Paris, \emph{Accessible independence results for
  Peano arithmetic}, Bull. London Math. Soc. 14 (1982) 285--293.
  \url{https://www.cs.tau.ac.il/~nachumd/term/Kirbyparis.pdf}
\item
  {[}KS{]} J. Ketonen, R. Solovay, \emph{Rapidly growing Ramsey
  functions}, Ann. of Math. 113 (1981) 267--314 (not consulted
  directly).
\item
  {[}Ta{]} W. W. Tait, \emph{Normal derivability in classical logic},
  in: J. Barwise (ed.), The Syntax and Semantics of Infinitary
  Languages, LNM 72, Springer, 1968, 204--236 (not consulted; cited via
  {[}BW{]}).
\item
  {[}W70{]} S. S. Wainer, \emph{A classification of the ordinal
  recursive functions}, Arch. Math. Logik Grundlagenforsch. 13 (1970)
  136--153 (not consulted directly; used only through {[}BW{]} Theorem
  5).
\item
  bbchallenge wiki, \emph{Beeping Busy Beaver}.
  \url{https://wiki.bbchallenge.org/wiki/BBB}
\end{itemize}

\end{document}